\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{17 December 2026}

\hypersetup{pdftitle={Zero-cycles, coniveau and torsion on quintic threefolds},pdfauthor={Santiago Pineda Montoya}}
\title[Zero-cycles and coniveau on quintics]{Zero-cycles, coniveau and torsion on quintic threefolds}
\begin{document}
\begin{abstract}
On the Fermat quintic threefold and its mirror we derive Voisin's two-cycle relation from a factorization through four curves and nilpotence for finite-dimensional motives. We also obtain the generalized Hodge conjecture for their mixed powers. For a smooth quintic the analogous quadratic identity holds on point classes. For every smooth complex Dwork fibre the correspondence of a connected moving family of lines accounts for the two hundred non-invariant middle dimensions. Away from the Fermat fibre we identify this summand with a twist of the first cohomology of a family of Jacobians by relative algebraic correspondences. At nonzero rational parameters we use a simultaneous arithmetic monodromy theorem to compute the odd algebraic intermediate Jacobians on mixed powers. Assuming in addition the period orbit bound of OpenAI, the generalized Hodge conjecture reduces to divisorial support of one rank-five summand per repeated parameter. The necessity of these supports is independent of both inputs. For mirrors the same tests suffice after adjoining any product of surfaces for which the generalized conjecture holds on the entire product. With original quintics we give a criterion on a residual product of K3 surfaces and CM elliptic curves. On the square of every smooth nonzero complex Dwork fibre we exclude support equations linear in either factor by an incidence calculation and an analysis of tangent hyperplanes. If the invariant part has full symplectic Hodge group or contains the symplectic group in connected arithmetic monodromy at one prime, a single derivative column detects support on a prescribed prime divisor. The passage from projected image to support on that same divisor uses multiplicity one. For isolated ordinary singularities both degrees must be at least three. In degree three we confine the relevant projections to a proper determinantal locus on every smooth fibre. We exclude divisors swept out by products of surfaces. A successful prime divisor contains only finitely many such products. For ordinary singularities a corank-one condition on the moving multiplicity constraints would propagate one solution to all smooth parameters. In any fixed bidegree the support locus is computable and either finite or the entire smooth base. Universal support is equivalent to one relative equation over the rationals. We describe torsion by restrictions to divisors. For any smooth projective integral complex variety we give a lower bound, at every prime and sufficiently deep finite level, for the image of restriction to the function field. Applied to the mirror with the arithmetic monodromy theorem, this yields finiteness at the primes left over by the residual argument. For integral classes we also determine the eventual slope of the logarithmic order of the restriction image in every degree.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Let $D_t$ be the threefold $\sum_{i=0}^4 x_i^5=5t\prod_{i=0}^4 x_i$ in $\PP^4$, with $t^5\ne1$. Write $W_t$ for the split smooth projective crepant mirror of the quotient by
$H=\ker(\mu_5^5\xrightarrow{\prod}\mu_5)/\mu_5$, where the denominator is diagonal. A correspondence acts from the first factor to the second by intersection and pushforward. Unless otherwise indicated we use rational Betti cohomology and rational Chow groups over $\C$.

Voisin's prediction for a threefold with one holomorphic three-form and no lower holomorphic forms concerns products of \emph{two} degree-zero cycles \cite{Vo}. Bini, Laterveer and Pacienza obtain a relation involving four zero-cycles for the Fermat quintic and its mirror \cite[Theorem~4.12 and Proposition~5.5]{BLP}. Here we use the CM type of the plane Fermat quintic to control the whole alternating square. This makes a four-dimensional source available for the cohomological projection on the square of the threefold. The difference in dimension is decisive for zero-cycles.

\subsection{Main results}
Write $F$ for the plane Fermat quintic and $B_0$ for a simple factor of $J(F)$. We use $N^c$ for geometric coniveau, $\widetilde N^c$ for niveau, and $M^c$ for the maximal rational sub-Hodge structure with both Hodge indices at least $c$. Thus the rational generalized Hodge conjecture is $N^c=M^c$
in every degree and step. Section~\ref{geo:sec} specifies the
source dimensions in the two geometric filtrations. For a pure
Hodge structure $U$, $\operatorname{Hg}(U)$ denotes the smallest
rational algebraic group containing its Hodge circle. On a direct
sum we take the envelope of the simultaneous circle. A Tate twist
$(j)$ lowers both Hodge indices by $j$.

\begin{introtheorem}[The Fermat fibre]\label{VI:A}
Let $X\in\{D_0,W_0\}$ over $\C$ and let $\CH_0(X)^0$ be the kernel of the degree map on integral zero-cycles modulo rational equivalence. The exterior product satisfies
\[
 a\times b=-b\times a\quad\text{in }\CH_0(X\times X)
 \qquad\text{for all }a,b\in\CH_0(X)^0 .
\]
For arbitrary $m,n,r,s\ge0$ put $Y=D_0^m\times W_0^n\times F^r\times B_0^s$.
For every $0\le 2c\le j\le 2\dim Y$ one has
\[
 \widetilde N^c H^j(Y,\Q)=N^cH^j(Y,\Q)=M^cH^j(Y,\Q).
\]
In particular, for every $0\le i\le\dim Y$ the image of the cycle class map
$\CH^i(Y)_\Q\to H^{2i}(Y,\Q)$ is $H^{2i}(Y,\Q)\cap H^{i,i}(Y)$.
\hyperref[VI:ferm]{Proof in Section~\ref{VI:ferm}.}
\end{introtheorem}

For a moving fibre we separate the four invariant dimensions from the other two hundred. The quotient graph determines the former even at the level of lattices. For the latter, comparing Frobenius traces identifies a candidate abelian variety. To turn that identification into algebraic correspondences we first exhibit a retraction onto the cohomology of a curve of lines. We give the details because an identity of local factors alone would leave precisely this geometric step undecided.

\begin{prop}[The quotient graph]\label{VI:G}
Let $t\in\C$ satisfy $t^5\ne1$. Let $q$ be the closure in $D_t\times W_t$ of the graph of the rational quotient map, and write $q^*$ for the action of its transpose. Put
\[
 V_t=H^3(W_t,\Q),\qquad P=\frac1{125}\sum_{h\in H}h^*,
 \qquad M_t=\ker(P\mid H^3(D_t,\Q)).
\]
The two rational middle-cohomology maps satisfy
\[
 q_*q^*=125\,\operatorname{id}_{V_t},\qquad q^*q_*=125P,\qquad
 H^3(D_t,\Q)=q^*V_t\ \perp\ M_t ,
\]
where $q^*V_t=H^3(D_t,\Q)^H$, $\dim V_t=4$ and $\dim M_t=200$.
Both threefolds have torsion-free integral cohomology, $H^1=H^5=0$ and algebraic even rational cohomology. Moreover $b_2(W_t)=101$ and
\[
 \operatorname{coker}\big(q_*:H^3(D_t,\Z)\to H^3(W_t,\Z)\big)
 \simeq(\Z/5)^2 .
\]
The four nonzero Smith entries of this integral map are $1,1,5,5$.
\hyperref[VI:graphproof]{Proof in Section~\ref{VI:ferm}.}
\end{prop}

\begin{prop}[The curve correspondences]\label{VI:C}
Let $B^\circ=\operatorname{Spec}\Q[t,1/(t(t^5-1))]$ and put $s=t^5$. For $v\in\{3,4\}$ let $C_{v,t}$ be the smooth projective model of the cyclic cover
\[
 y^5=x^2(1-x)^v(1-x/s)^{5-v},\qquad
 A_t=J(C_{3,t})^{10}\times J(C_{4,t})^{15}.
\]
Each $C_{v,t}$ has genus four and its Jacobian is geometrically isogenous to the square of an abelian surface with real multiplication by $\Q(\sqrt5)$. There exist relative correspondences with rational coefficients over $B^\circ$ whose restrictions induce inverse maps
\[
 M_t(1)\ \underset{g_t}{\overset{f_t}{\rightleftarrows}}\ H^1(A_t),
 \qquad g_tf_t=\operatorname{id}_{M_t(1)},\quad
 f_tg_t=\operatorname{id}_{H^1(A_t)} .
\]
These identities hold in Betti cohomology of every complex fibre and in geometric \'etale cohomology for every coefficient prime. The correspondences specialize over $\Q$ at rational points. No inverse in the Chow ring is asserted.

For every $t\in\C$ with $t^5\ne1$, including $t=0$, take any connected fibre of the moving surface of lines over its Stein base. Let $\widetilde C_a$ be the normalizations of its reduced components and let $p_a:S_a\to\widetilde C_a$, $u_a:S_a\to D_t$ be the incidence projections. Then
\[
 \operatorname{im}\left(\bigoplus_a H^1(\widetilde C_a)(-1)
 \xrightarrow{\ \sum_a u_{a*}p_a^*\ }H^3(D_t)\right)=M_t .
\]
\hyperref[VI:curveproof]{Proof in Section~\ref{geo:sec}.}
\end{prop}

We use the following arithmetic statement as an external input
and keep the conclusions depending on it conditional on that statement. The weaker input of one coefficient prime already suffices for the assertions about geometric supports. Finiteness at a fixed exceptional prime uses the assertion at that very prime.

\begin{thm}[Pineda Montoya, {\cite[Theorem~A]{PM}}]\label{VI:arith}
Let $\varnothing\ne S\subset\Q\setminus\{0,1\}$ be finite, $\ell$ a prime and $k\subset\overline\Q$ any number field. Put $G_k=\operatorname{Gal}(\overline\Q/k)$ and $V_{t,\Q_\ell}=H^3_{\rm\acute et}(W_{t,\overline\Q},\Q_\ell)$. For the joint representation $\rho$ on $\bigoplus_{t\in S}V_{t,\Q_\ell}$, with $\nu_t$ the multiplier of the cup pairing, one has
\[
 \overline{\rho(G_k)}^{\,\rm Zar}
 =\left\{(g_t)\in\prod_{t\in S}\operatorname{GSp}(V_{t,\Q_\ell})
 \ \middle|\ \nu_t(g_t)=\nu_u(g_u)\text{ for all }t,u\in S\right\}.
\]
Its derived subgroup is $\prod_{t\in S}\Sp(V_{t,\Q_\ell})$.
\end{thm}

Arithmetic monodromy controls the images of geometric maps.
To treat arbitrary Hodge substructures we use the period orbit
bound for the direct sum of the mirror systems in
\cite[Theorem~7.3 and \S8.1]{OAI}. This recent preprint is a separate
external input. We specify its exact use in
Proposition~\ref{geo:period} and do not require a Hodge group
assumption on the product.

For every smooth parameter, including zero, set
\[
 K_t=\ker\big(\textstyle\bigwedge^2 V_t
           \xrightarrow{\ \cup\ }\Q(-3)\big)
   \subset H^6(W_t^2,\Q),\qquad K'_t=(q^*\boxtimes q^*)K_t .
\]
The exterior square uses ordinary alternating tensors. In degree
three the geometric exchange acts by minus the ordinary flip.
Write $J_a^{2q+1}$ for the image of algebraically trivial cycles
of codimension $q+1$ under the Abel--Jacobi map and $\sim_\Q$ for
isogeny over $\Q$.

\begin{introtheorem}[Mixed powers]\label{VI:B}
Let $\varnothing\ne S\subset\Q\setminus\{0,1\}$ be finite and choose integers $m_t,n_t\ge0$. Put
\[
 Z=\prod_{t\in S}(D_t^{m_t}\times W_t^{n_t}),\qquad r_t=m_t+n_t .
\]
Assume the symplectic projection of Theorem~\ref{VI:arith}
at one prime. For each $t\in S$ the distinguished models of the
algebraic intermediate Jacobians satisfy
\[
 J_a^3(W_t)=0,\qquad J_a^3(D_t)\sim_{\Q} A_t,\qquad
 \dim J_a^3(D_t)=100 .
\]
For every $q\ge0$ the rational weight-one structure of $J_a^{2q+1}(Z)$ is $N^qH^{2q+1}(Z)(q)$, described explicitly by \eqref{geo:odd}. In particular all odd algebraic intermediate Jacobians vanish if every $m_t=0$.

If the generalized Hodge conjecture holds for $Z$, then
\[
 K_t\ \subset\ N^1H^6(W_t^2,\Q)\qquad(t\in S,\ r_t\ge2).
\]
This implication needs no monodromy hypothesis. Conversely these
inclusions suffice if the joint Hodge group on the occurring
mirror spaces and abelian parts is the product in
Proposition~\ref{geo:period}. For the latter group equality we use
Theorem~\ref{VI:arith} at $\ell=2$ and the additional period orbit
hypothesis of \cite{OAI}.
\hyperref[geo:levels]{Proof by Theorem~\ref{geo:levels}}, Proposition~\ref{geo:period}, Corollary~\ref{geo:ghc} and \hyperref[geo:aj]{Theorem~\ref{geo:aj}}.
\end{introtheorem}

\begin{introtheorem}[Torsion]\label{VI:D}
Fix a finite nonempty $S\subset\Q\setminus\{0,1\}$ and let $Z$ vary over the products in Theorem~\ref{VI:B}. Use integral cycles and put
\[
 \operatorname{Griff}^2(Z_\C)=
 \CH^2(Z_\C)_{\rm hom}/\CH^2(Z_\C)_{\rm alg}.
\]
For every $t\in S$ the group $\CH^2(W_{t,\C})_{\rm tors}$ is finite. Write $c_t$ for its order. There is a finite set $\Sigma(S)$ of primes, independent of all the multiplicities, such that
\[
 \operatorname{Griff}^2(Z_\C)[p^\infty]=0\qquad(p\notin\Sigma(S)).
\]
The full torsion subgroup is finite and its order $g(Z)$ satisfies
\[
 g(Z)\mid 25^{\sum_t m_t}\prod_{t\in S} c_t^{r_t},
 \qquad v_p(g(Z))=\sum_{t\in S}r_t v_p(c_t)\quad(p\ne5).
\]
These conclusions use the arithmetic input of Theorem~\ref{VI:arith} without the period orbit bound.
\hyperref[VI:alternative]{Proof of the alternative}, \hyperref[geo:cofinite]{the uniform assertion} and \hyperref[geo:finite]{the last implication}.
\end{introtheorem}

An equation for the remaining support, if one exists, must involve
both sets of variables nonlinearly at every smooth nonzero parameter.
An equation of
bidegree $(a,b)$ means a nonzero section of $\mathcal O_{D_t^2}(a,b)$.
Its zero set supports $K'_t$ if every vector restricts to zero on
the complement. A finite test in bounded degree is possible
without a bound on the degrees of resolutions.

\begin{introtheorem}[Degrees of a support]\label{VI:bound}
For every smooth complex parameter $t\ne0$, each equation
of bidegree $(a,b)$ supporting $K'_t$ satisfies
$\min(a,b)\ge2$. For $t\in\Q\setminus\{0,1\}$ use
Theorem~\ref{VI:arith} at one prime. If the projection of the degree-four Gysin image from the
resolution of an irreducible divisor of bidegree $(a,b)$ onto
$K'_t$ is nonzero, then
\[
                        \min(a,b)\ge2 .
\]
Independently of arithmetic monodromy and periods, on
$U=\mathbb A^1_\C\setminus\mu_5$ the locus admitting an equation
of any prescribed positive bidegree supporting $K'_t$ is either
all of $U$ or a finite subset of $U(\overline\Q)$. These alternatives
are decidable at every fixed bidegree. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $K_t\subset N^1H^6(W_t^2)$ for every $t\in U(\C)$.
\item For some $d\ge1$, infinitely many distinct $t\in U(\C)$
admit a supporting equation of bidegree $(d,d)$ for $K'_t$.
\item A single polynomial in $\Q[t,x_0,\ldots,x_4,y_0,\ldots,y_4]$,
bihomogeneous in $x,y$, restricts on every $D_t^2$ over $U$ to
a nonzero section supporting $K'_t$.
\end{enumerate}
\hyperref[geo:linear]{Degree obstruction in Corollary~\ref{geo:both}},
\hyperref[geo:bound]{finite test in Theorem~\ref{geo:computable}} and
\hyperref[proof:VIbound]{proof of the equivalences}.
\end{introtheorem}
If universal support fails, the minimum common degree tends to
infinity along any sequence of distinct successful parameters.
The theorem gives no stopping rule for a negative answer without
a degree bound.

\begin{introtheorem}[A test on the equation]\label{intro:adj}
Fix $t\in\C$ with $t^5\ne1$. For $V=H^3(D_t,\Q)^H$
assume $\mathrm{Hg}(V)=\Sp(V)$, or assume $t$ algebraic with
connected arithmetic monodromy containing $\Sp(V_{\Q_\ell})$
at one prime. Let $Y$ be a prime divisor on $D_t^2$ defined by
a polynomial $S$ of bidegree $(a,b)$. Let $Z$ be the subscheme
cut out by its adjoint ideal, defined in Section~\ref{sup:section}.
Write $F$ for the equation of $D_t$ and $m$ for the product of its
five coordinates. Let $E_Z$ restrict global sections of
$\mathcal O_{D_t^2}(a,b)$ to $Z$. Then
\[
 \left.K'_t\right|_{D_t^2\setminus Y}=0
 \quad\Longleftrightarrow\quad
 \operatorname{rank}[E_Z\mid\sigma_x]=\operatorname{rank}E_Z+1 ,
 \qquad
 \sigma_x=\left.\frac{m(x)S_{x_i}}{F_{x_i}(x)}\right|_Z
\]
on the charts where the denominator is invertible. Divisorial
support exists if and only if some prime divisor passes this test.
If all singularities of such a divisor are isolated ordinary points,
then $\min(a,b)\ge3$.
\end{introtheorem}
Theorem~\ref{sup:adjoint} proves the pullback formula. Theorem~\ref{sup:dwork} and Corollary~\ref{sup:mirror} identify the relevant projection, and Corollary~\ref{sup:jets} gives the ordinary-point bound. When one degree is three, Theorem~\ref{sup:cubictest} confines the corresponding projections of the ordinary points of multiplicity at least six to a proper locus on every smooth fibre. Under a coprimality condition the tangent directions in Corollary~\ref{sup:cubiclines} yield actual lines on the quintic. Failure of unrestricted interpolation by itself gives no information about the specified extra column. Proposition~\ref{sup:inf} shows that a deformation preserving the high multiplicities of a successful ordinary divisor has equal first-order parameter changes. For smooth families of sources Theorem~\ref{sup:rigid} forces equality of the two parameter maps as germs, also for period lines over higher-dimensional bases. The existence of a divisor passing this test is left open at a general nonzero parameter.

\begin{introtheorem}[Families of surfaces and propagation]\label{intro:curve}
Under either group condition of Theorem~\ref{intro:adj}, a prime divisor
passing the rank test contains only finitely many products of integral
surfaces. Write $a,b$ for the two degrees of a supporting equation
$F$ and $M_F$ for its coefficient matrix in bases of the two spaces
of sections. Then
\[
 \operatorname{rank}M_F\ge3,\qquad
 (H\times H)\cdot\langle F\rangle=\langle F\rangle
     \quad\Longrightarrow\quad \min(a,b)\ge5 .
\] For a prime solution with only isolated ordinary points
the derivative $L_{\rm mov}$ of the full multiplicity conditions
in the equation and marked centres has positive corank. Corank one
would imply divisorial support on the original and mirror squares
at every smooth parameter.
\end{introtheorem}
The exclusions in Corollaries~\ref{sup:finite} and~\ref{sup:tensor}
work in arbitrary degrees and allow nonisolated singularities.
Theorem~\ref{sup:move} gives a conditional route from a single
successful equation to uniform support. The derivative there uses
more jets than the rank test detecting the projected Gysin image.

Write $\mathrm{GHC}(Y)$ for the rational generalized Hodge conjecture
on a smooth projective complex variety $Y$. For a projective K3
surface $R$, write $T(R)$ for the orthogonal complement of rational
divisor classes in $H^2(R)$, with Witt index $i_W$ over $\Q$.

\begin{introtheorem}[Additional factors]\label{intro:residual}
Take $Z$ with the nonzero rational labels and multiplicities of
Theorem~\ref{VI:B}. Assume that the joint Hodge group of the occurring
mirror spaces is $\prod_{t:r_t>0}\Sp(V_t)$. If all $m_t=0$ and
$Y$ is any product of smooth projective curves, surfaces and abelian
varieties, then
\[
 \mathrm{GHC}(Z\times Y)\iff
 \mathrm{GHC}(Y)\ \text{and}\ 
 K_t\subset N^1H^6(W_t^2)\quad\text{for all }r_t\ge2 .
\]
For arbitrary $m_t$, let $P$ be any product of non-CM elliptic
curves and $Y$ any product of projective K3 surfaces, all but at
most one of whose positions satisfy
\[
  \dim T(R)=5\quad\text{or}\quad
  \bigl(\dim T(R)=6,\ \operatorname{End}_{\rm HS}T(R)=\Q,
                 \ i_W(T(R))=2\bigr).
\]
Using the K3 result of \cite[Corollary~E]{Series11}, one has
\[
 \mathrm{GHC}(Z\times P\times Y)\iff
 K_t\subset N^1H^6(W_t^2)\quad\text{for all }r_t\ge2 .
\]
\end{introtheorem}
The mirror group assumption follows from the inputs of
Proposition~\ref{geo:period}. The proof in
\hyperref[geo:extra]{Section~\ref*{geo:extra}} also gives a residual
criterion for arbitrary K3 products. When all $r_t\le1$ the
support tests are empty. The rank of $T(R)$ is independent of
the fixed dimension five of the mirror summand $K_t$.

\subsection*{Related results}
The integral incidence calculation for a moving curve of lines appears in \cite[Theorems~A and B, Corollary~C]{Series01}. The reduction of generalized Hodge questions in arbitrary tensor lengths to support tests is developed in \cite[Theorems~A and C]{Series09}, and a criterion with a fixed auxiliary sharing constituents is given in \cite[Theorem~C]{Series11}. These criteria motivate the support question on the square considered here. The existence of the required divisor at a moving parameter is a separate geometric problem.

\section{Proof strategy and dependencies}
The main assertions use different inputs. On the Fermat fibre, domination by products of curves supplies finite-dimensionality, and the CM characters determine the dimension of the source through which the alternating square factors. On the moving fibres, the cylinder of lines isolates the non-invariant part before monodromy is used to control support. The torsion argument compares finite-coefficient restriction at the generic point with the two integral lattices attached to the quotient graph. The diagrams below separate the geometric, arithmetic and period inputs.
\begin{figure}[H]\centering
\begin{tikzpicture}
\node[outside] (a) at (0,0) {Fermat domination\\\cite{SK}};
\node[inside] (b) at (5,0) {CM weights\\Lemma~\ref{VI:cm}};
\node[outside] (c) at (10,0) {Nilpotence\\\cite{Kimura}};
\node[inside] (d) at (2.5,-1.9) {Curve factorization\\Lemma~\ref{VI:factor}};
\node[result] (e) at (7.5,-1.9) {Fermat\\Theorem~\ref{VI:A}};
\node[outside] (f) at (0,-4) {Small diagonal\\\cite{Vo12,Fu}};
\node[inside] (g) at (5,-4) {Point relations\\Proposition~\ref{VI:Q}};
\node[assume] (h) at (10,-4) {Two-cycle identity\\at a given label};
\node[outside] (i) at (5,-5.9) {Decomposition\\\cite{BS}};
\node[inside] (j) at (10,-5.9) {Divisor support\\Proposition~\ref{VI:voisin}};
\foreach \s/\t in {a/d,b/d,d/e,c/e,f/g,h/j,i/j} \draw[arr] (\s)--(\t);
\end{tikzpicture}
\figlegend
\caption{The point relation alone supplies no arrow to the two-cycle identity. The upper branch uses finite-dimensionality and Roitman torsion for the integral conclusion of Theorem~\ref{VI:A}.}
\end{figure}
\begin{figure}[H]\centering
\begin{tikzpicture}
\node[inside] (a) at (0,0) {Graphs \ref{VI:G}, \ref{VI:C}\\Monodromy \cite[Th.~A]{PM}};
\node[outside] (b) at (5,0) {Supports, groups\\\cite{VialN,BO,ST,MZ,Weyl}};
\node[outside] (c) at (10,0) {Abel--Jacobi\\\cite{ACMV,Falt}};
\node[inside] (d) at (0,-2) {Toric rank, stability\\\ref{geo:toric}, \ref{geo:stable}};
\node[inside] (e) at (5,-2) {Filtration\\\ref{geo:levels}, \ref{geo:ghc}, \ref{geo:singular}};
\node[result] (f) at (10,-2) {Theorem~\ref{VI:B}\\via \ref{geo:aj}};
\node[outside] (g) at (0,-4) {Torsion comparison\\\cite{Mur,PR,MS,BE}};
\node[inside] (h) at (5,-4) {Transfer, restriction\\\ref{geo:transfer}, \ref{geo:fixed}, \ref{VI:alternative}, \ref{VI:topo}};
\node[outside] (i) at (10,-4) {Large primes\\\cite{BLGGT,Hui,FKW}};
\node[inside] (j) at (0,-6) {Comparison \ref{VI:BT}\\\cite{Sch,BMS}};
\node[inside] (k) at (5,-6) {Exceptional primes\\\ref{geo:deep}--\ref{VI:rank}};
\node[result] (l) at (10,-6) {Theorem~\ref{VI:D}\\via \ref{geo:cofinite}, \ref{geo:finite}};
\foreach \s/\t in {a/d,b/d,b/e,c/f,d/e,e/f,f/h,g/h,h/k,i/l,j/k,k/l} \draw[arr] (\s)--(\t);
\draw[arr] (h.south east)--(l.north west);
\end{tikzpicture}
\figlegend
\caption{Hodge fullness identifies the maximal Hodge filtration in Corollary~\ref{geo:ghc} and gives a Hodge summand on the boundary in Proposition~\ref{geo:singular}. Lemma~\ref{VI:single} gives independent one-factor bounds. The exceptional-prime argument is separate from Theorem~\ref{geo:cofinite}.}
\end{figure}

\begin{figure}[H]\centering
\begin{tikzpicture}
\node[assume] (h) at (0,0) {Period orbit\\\cite{OAI}};
\node[inside] (k) at (5,0) {Group splitting\\\ref{geo:period} with \cite{PM}};
\node[result] (m) at (10,0) {Hodge part of\\Theorem~\ref{VI:B}};
\node[outside] (a) at (0,-2) {Singularities\\\cite{Reid,Kaw,Kol,Elk}};
\node[inside] (b) at (5,-2) {Moving sections\\\ref{geo:hplane}};
\node[inside] (c) at (10,-2) {Incidence\\\ref{geo:coeff}, \ref{geo:both}};
\node[outside] (d) at (0,-4) {Triviality, comparison\\\cite{Coste,SGA}};
\node[inside] (e) at (5,-4) {Degree loci\\\ref{geo:computable}};
\node[result] (f) at (10,-4) {Support equations\\Theorem~\ref{VI:bound}};
\foreach \s/\t in {h/k,k/m,a/b,b/c,c/f,d/e,e/f} \draw[arr] (\s)--(\t);
\end{tikzpicture}
\figlegend
\caption{The upper branch also uses Corollary~\ref{geo:ghc}.
The incidence argument uses the projected image criterion of
Proposition~\ref{geo:singular}. The descent of the common equation
uses the spreading argument of Proposition~\ref{geo:specialize}.}
\end{figure}

\begin{figure}[H]\centering
\begin{tikzpicture}
\node[assume] (a) at (0,0) {Large group\\on $V$};
\node[inside] (b) at (5,2) {Adjoint column\\\ref{sup:adjoint}, \ref{sup:dwork}};
\node[outside] (el) at (0,2) {Adjunction\\\cite{supEL}};
\node[inside] (mul) at (5,0) {Multiplicity one\\\ref{VI:single}, \ref{sup:dwork}};
\node[result] (test) at (10,2) {Theorem~\ref{intro:adj}\\via \ref{sup:mirror}, \ref{sup:jets}};
\node[inside] (c) at (10,0) {Diagonal constraint\\\ref{sup:rigid}, \ref{sup:art}};
\node[outside] (d) at (0,-2) {Relative cup product\\\cite{supStacks}};
\node[inside] (e) at (5,-2) {Curve exclusion\\\ref{sup:top}, \ref{sup:curve}};
\node[inside] (f) at (10,-2) {Propagation\\\ref{sup:move} with \ref{geo:specialize}};
\node[result] (g) at (5,-4) {Theorem~\ref{intro:curve}\\via \ref{sup:finite}, \ref{sup:tensor}};
\foreach \s/\t in {el/b,a/b,a/mul,mul/test,b/test,test/c,a/e,d/e,c/f,e/g,f/g} \draw[arr] (\s)--(\t);
\end{tikzpicture}
\figlegend
\caption{Propagation requires a successful ordinary divisor and corank one.
The curve exclusion applies also to singularities of positive dimension.}
\end{figure}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=50mm,y=19mm]
\node[assume] (a) at (0,0) {Mirror group\\\ref{geo:period}};
\node[inside] (b) at (1,0) {Filtration\\\ref{geo:levels}};
\node[outside] (c) at (2,0) {K3 graph\\\cite[Th.~6.3]{Series08}};
\node[inside] (d) at (0,-1) {Mirrors\\\ref{geo:surface}};
\node[inside] (e) at (1,-1) {Support indices\\\ref{geo:separate}};
\node[inside] (f) at (2,-1) {Residual test\\\ref{geo:graph}};
\node[outside] (g) at (0,-2) {K3 input\\\cite[Cor.~E]{Series11}};
\node[result] (h) at (1,-2) {Theorem~\ref{intro:residual}\\\ref{geo:rank}};
\foreach \s/\t in {a/d,b/e,c/f,e/d,e/f,d/h,f/h,g/h} \draw[arr] (\s)--(\t);
\end{tikzpicture}
\caption{The mirror group is also assumed in Theorem~\ref{geo:graph}.
The argument uses the lower bound in Theorem~\ref{geo:levels} and
the transport principle in \cite[Lemma~8.1]{Series11}. The optional
converse in the graph test uses distinct geometric positions for its
chosen roots.}\figlegend
\end{figure}

\section{The Fermat fibre}\label{VI:ferm}

\subsection{The quotient and the curves}\label{VI:graphproof}
\begin{proof}[Proof of Proposition~\ref{VI:G}]\label{proof:loc1}\phantomsection\label{idx:st24}
We first compare the free orbits. The calculation on the boundary explains why a rational identification on an open set suffices in degree three. On the open where at least four coordinates are nonzero, the action is free. Indeed the four corresponding scalars must agree to stabilize a point, and the determinant condition then fixes the fifth. The complement on $D_t$ is a union of curves and points. On the quotient its strata have at most three nonzero coordinates. Taking fifth powers identifies each stratum with the complement of coordinate hyperplanes in the hyperplane $\sum u_i=0$ of the corresponding coordinate projective space. In fact an unused scalar absorbs the determinant condition. These strata are points and punctured rational curves.

More explicitly, if $J$ is the set of nonzero coordinates and $|J|\le3$, the action on their projective torus surjects onto $\mu_5^J/\mu_5$ by extending a tuple using one missing coordinate. The quotient map of the orbit is the fifth-power isogeny. There are no strata with $|J|=1$ on the hypersurface. At $|J|=2$ the resulting linear equation defines a point, and at $|J|=3$ it defines a projective line with three points removed.

The split resolution used here comes from subdividing the quotient fan, unchanged on the smooth strata just described by the free action. Over each smaller torus orbit, each toric stratum above it is a torus bundle, by the map of orbit lattices. The inclusion of the lattice spanned by a face, taken with saturation, gives a split surjection on quotient lattices. The strict transform over such a stratum is the pullback of $\sum u_i=0$. Indeed the invariant equation is a section on the quotient, its restriction contains no entire coordinate orbit, and its pullback has no exceptional divisor as a component. Thus the boundary of the free open in $W_t$ has cohomology of diagonal Hodge types, by the exact sequences for compact supports applied to the strata.

Here the hypothesis on the toric model is that the strict transform is smooth and the refinement is an isomorphism on the free locus. For a cone $\sigma'$ of the refinement whose relative interior maps into that of $\sigma$, the orbit map is the split torus projection associated to
$N/(N\cap\operatorname{span}\sigma')\to N/(N\cap\operatorname{span}\sigma)$
in the quotient toric lattice $N$. The degree-five invariant sections descend since the stabilizers have trivial fibre character on $\mathcal O(5)$. Their displayed combination restricts nontrivially to each orbit, so that the generic point of each exceptional toric divisor lies outside its zero scheme. The strata on the strict transform are consequently products with tori. Compactly supported cohomology of a torus or punctured projective line is mixed Tate by localization, as are the products by K\"unneth. In the finite stratification, successive subquotients and extensions preserve diagonal types by strictness of mixed Hodge structures \cite{Deligne}.

Write $U$ for this open in $W_t$, and $U'$ for its cover in $D_t$. Both maps
\[
 H_c^3(U)\to H^3(W_t),\qquad H_c^3(U')^H\to H^3(D_t)^H
\]
are onto. The restriction from the pure weight-three group to the boundary vanishes by weights on $W_t$ and by dimension on $D_t$. The two source groups are identified by pullback, with inverse trace divided by $125$. The graph maps on compactly supported classes are the pullback and trace on the opens followed by extension, since the graph over either open is precisely the cover. Surjectivity now gives both compositions on the invariant parts and the graph kills the complement by $H$-invariance. Likewise $H^1(W_t)=0$, by pullback to a resolution of the dominant rational map from $D_t$ and birational invariance of holomorphic forms. The same argument gives $h^{2,0}=0$, so Lefschetz $(1,1)$ and hard Lefschetz give algebraicity in even degrees. No integral assertion is used here.

For clarity, the obstruction in the compact-support exact sequence is a morphism to $H^3$ of the closed complement. On $W_t$ this group has no graded piece of weight three, since all its types are diagonal. On $D_t$ its vanishing follows from real dimension at most two. Invariants on the latter exact sequence are exact by averaging. If $p:U'\to U$ is the covering and $\epsilon,\epsilon'$ the two extension maps, restriction of the graph and proper pushforward give
\[
 q^*\epsilon=\epsilon' p^*,\qquad q_*\epsilon'=\epsilon p_!.
\]
Indeed a compact support on either side stays inside the graph of the covering on taking its inverse image, since the quotient map is finite and the toric morphism is an isomorphism there. Thus $p_!p^*=125$ and $p^*p_!=\sum_{h\in H} h^*$ give the claimed inverse formulas. These calculations take place on cohomology and do not identify Chow motives of the two resolutions.

\medskip
\noindent\emph{The toric lattice.}
In the torus coordinates $z_i=x_i^5/\prod x_j$ the quotient is given by $\prod z_i=1$, $\sum z_i=5t$. Indeed two lifts have the same coordinates exactly when, after a common rescaling, they differ by fifth roots of unity with product one. Conversely taking fifth roots leaves the product a fifth root of unity, removable by adjusting one choice. The character lattice is $\Z^5/\Z\mathbf1$ and its dual and the polar of the Newton simplex are
\[
 N=\{u\in\Z^5:\sum_i u_i=0\},\qquad
 \Delta^*=\{u\in N_{\mathbb R}:u_i\ge-1\}.
\]
The Newton vertices are the coordinate classes. The proper face equations are nondegenerate because the vertices of a proper face are affinely independent. A vanishing face polynomial and its logarithmic derivatives would give a nontrivial affine relation, with the nonzero monomial values as coefficients. In the full torus the critical point equations force all $z_i$ equal, hence $z_i=t$ and $t^5=1$. Thus the nondegeneracy hypothesis holds, also at zero. We use a projective crepant toric refinement with all boundary lattice points, as in Batyrev \cite[Corollary~4.5.1]{Bat}. The facet interiors are omitted from the divisor count. The origin and the points on vertices, edges and two-faces give respectively $1,5,10\cdot4,10\binom42$ points, by counting positive coordinates of $u+\mathbf 1$ with sum five. The correction term is zero since the dual edges in the Newton simplex are primitive. This yields $h^{1,1}=1+5+40+60-5=101$.

For the fundamental and Brauer groups we use Batyrev--Kreuzer \cite[Corollaries~1.9, 3.2 and Theorem~3.8]{BK}. For $u_b=b-\mathbf1$, the minimum face consists of the vertices indexed by vanishing $b_i$. Thus both $u_{5e_0}$ and $u_{4e_0+e_i}$, $1\le i\le4$, have minimum face of dimension at least two. The sublattice $N_\Delta^{(2)}$ generated by such rays contains their differences $e_i-e_0$, a basis. Consequently the larger lattice in the fundamental group formula is also $N$, and
\[
 \pi_1(W_t)=0,\qquad
 \operatorname{Br}(W_t)=\operatorname{Hom}
 \left(\bigwedge^2N/(N\wedge N_\Delta^{(2)}),\Q/\Z\right)=0 .
\]
Since $H^2(\mathcal O)=0$, the latter group is the torsion of $H^3(W_t,\Z)$. The universal coefficient sequence first gives freeness in degree two from $H_1=0$ and then in the remaining degrees by integral duality. For $D_t$ use weak Lefschetz in homology through degree two followed by the same argument.

\medskip
\noindent\emph{The middle lattice.}
Put $L=H^3(D_t,\Z)$, $T=H^3(W_t,\Z)$ and $P=125^{-1}\sum_{h\in H}h^*$. The two lattices are unimodular. Parallel transport to zero in the smooth pencil preserves both cup product and the finite symmetry group. We can therefore compute the form on the projected lattice $PL$ at Fermat. Note that $P$ is a rational orthogonal projector, since $h^*$ and $(h^{-1})^*$ are adjoint. Thus $PL$ denotes the image of the integral lattice under $P$, which may be larger than its intersection with the invariant space. For later dimension counts, the normal bundle sequence gives
\[
 c(TD_t)=\frac{(1+h)^5}{1+5h},\qquad
 \int_{D_t}c_3(TD_t)=-40\int_{D_t}h^3=-200 .
\]
Weak Lefschetz and duality give $4-b_3(D_t)=-200$. The four invariant characters computed below thus leave exactly $200$ complementary dimensions. For the diagonal group $G=\mu_5^5/\mu_5$ with coordinate generators $u_i$, Pham's formula in Looijenga \cite[Corollary~2.2 and the intersection formula]{Loo} gives $L=\Z[G]a$ and
\[
 (xa,ya)=\pm[1]\left(x\overline y\prod_{i=0}^4(1-u_i)\right).
\]
Here $[1]$ extracts the identity coefficient and the bar inverts group elements. Middle homology is primitive since its degree is odd, and we use duality to pass to cohomology. After projection, all $u_i$ have the same image $u$ of order five modulo $H$. Over $\C$ the pairing on the cyclic module is nondegenerate exactly on characters with every coordinate nontrivial, since its Fourier coefficients are the displayed products. On the invariant part these are the four nontrivial characters of $G/H$. Thus $1+u+\cdots+u^4$ kills $PL$ and $u^jPa$ for $0\le j\le3$ give a basis, by generation and rank. This also proves $b_3(W_t)=4$.

Averaging one argument collects the coefficients on a coset of $H$ and divides their sum by $125$. In $\Z[G/H]$ the polynomial becomes
$(1-u)^5=-5u+10u^2-10u^3+5u^4$.
Up to sign the Gram matrix on $PL$ is
\[
 \frac1{25}
 \begin{pmatrix}
 0&-1&2&-2\\1&0&-1&2\\-2&1&0&-1\\2&-2&1&0
 \end{pmatrix}.
\]
The integral matrix has Pfaffian $1-4+2=-1$. The already proved rational graph identities give $q^*q_*=125P$ on $H^3(D_t)$, hence
\[
 (q_*x,q_*y)_T=125(Px,Py)_L.
\]
Consequently $q_*L$ identifies with $PL$ with the form multiplied by $125$. Its Gram matrix is five times a unimodular matrix. Write $L'=q_*L$. The displayed Gram matrix gives $(L')^\vee=\tfrac15 L'$ using the induced alternating pairing on $T_\Q$. Since $T=T^\vee$, we obtain
\[
 L'\subset T\subset\tfrac15 L',\qquad
 [T:L']^2=\frac{|\det(\ ,\ )_{L'}|}{|\det(\ ,\ )_{T}|}=5^4 .
\]
Thus $T/L'$ has order $25$ and exponent dividing $5$. It has exactly two nontrivial elementary divisors, both equal to five. The onto map $L\to L'$ splits as a map of free abelian groups, so the nonzero Smith entries of $q_*$ are precisely those of the inclusion $L'\hookrightarrow T$. \label{idx:en24}\end{proof}

\subsection{From the plane curve to the threefold}
We now set $t=0$. The quotient calculation controls the middle cohomology, while a separate domination argument will permit nilpotence in the Chow ring of correspondences.

Denote by $F_m$ the Fermat hypersurface of degree five and dimension $m$. The Shioda--Katsura construction \cite{SK} uses the map
\[
 F_1\times F_{m-1}\dashrightarrow F_m,\qquad
 (x,y)\longmapsto
 [x_0y_m:x_1y_m:-x_2y_0:\cdots:-x_2y_{m-1}].
\]
The fifth powers sum to zero. On $x_2=y_m=1$ the target determines the common normalization up to the five choices of a fifth root, since $x_0^5+x_1^5=-1$. The base ideal is locally $(x_2,y_m)$, hence blowing up $F_0\times F_{m-2}$ resolves the map. For a generically finite morphism $g$ of degree $e$ between smooth projective varieties of equal dimension, $g_*g^*=e$ by the projection formula, also for correspondences by composition of graphs. Applying this at $m=2,3$ and using the blowup formula has the following two consequences.
\begin{enumerate}[label=(\roman*)]
\item $H^*(D_0)$ is a summand by algebraic maps of sums of twists of the cohomology of powers of $F=F_1$.
\item The rational Chow motive of $D_0$ is finite-dimensional in the sense of Kimura \cite{Kimura}. Curve motives have this property and it is preserved by summands, direct sums, Tate twists and tensor products.
\end{enumerate}
The first conclusion applies to $W_0$ by the quotient calculation and algebraic even projectors. For the second resolve $D_0\dashrightarrow W_0$ by blowups with smooth centers. In dimension three the nontrivial centers are points and curves. The blowup formula and the generically finite morphism to $W_0$ therefore prove finite-dimensionality for $W_0$ as well. This step requires no assertion that these additional curves are Fermat curves.

In this use of the blowup formula, a center $Z$ of codimension two in $B$ contributes exactly $h(Z)(-1)$ in addition to $h(B)$. More generally the additional summands are $h(Z)(-a)$, $1\le a<\operatorname{codim}_B Z$, from powers of the exceptional tautological class. This follows by applying the Chow blowup formula \cite[\S6.7]{Fulton} after product with an arbitrary smooth projective test variety. For the graph splitting the composite in the target square is $(g,g)_*[\operatorname{dom}g]=e[\Delta]$. One obtains it by composing the transpose graph with the graph over the common smooth domain, where the intersection imposes the two target coordinates independently. Thus the splitting used for finite-dimensionality holds in rational Chow motives, even though the calculation on the free quotient open provided only a cohomological splitting.

\subsection{Effective characters}
The diagonal characters on $H^1(F)$ are the triples of nonzero residues modulo five with sum zero. The holomorphic ones have positive representatives summing to five, by the adjunction description of differentials. They are permutations of $(1,1,3)$ and $(1,2,2)$. Each orbit under simultaneous multiplication by $(\Z/5)^*$ has size four and contains exactly two holomorphic characters. There are three orbits, giving rational summands by group idempotents. Each summand has rank one over $E=\Q(\zeta_5)$ and the two holomorphic embeddings select one from each complex conjugate pair. The four possible CM types are conjugate, since multiplying $\{1,2\}$ by the four units gives all of them.

Indeed the residue of a degree-two monomial with exponents $e_j$ has character $(e_0+1,e_1+1,e_2+1)$, including the character of the volume form. These six independent residues account for the genus $(5-1)(5-2)/2=6$. Their conjugates account for the remaining six dimensions. The orbit projectors are sums of the Fourier idempotents of the diagonal group, hence rational combinations of algebraic graphs. On each orbit the rational image of the group algebra is the degree-four field $E$, as a generator acts with all four primitive eigenvalues for a suitable choice of group element.

An $E$-linear identification after relabelling gives isomorphic rational Hodge structures. In the next calculation the four weights are distinct and form one Galois orbit, proving simplicity. The equivalence between weight-one polarizable Hodge structures and complex abelian varieties up to isogeny gives
\[
 J(F)\sim B_0^3,\qquad \dim B_0=2 .
\]

\begin{lem}[The effective weights]\label{VI:cm}
Let $L=H^1(B_0,\Q)$ and let $\mathcal T$ be the semisimple tensor category of rational Hodge structures generated by $L$ and $L^\vee$. For each $w\ge0$ and each simple $U\in\mathcal T$ of weight $w$ with $U^{p,q}=0$ for $\min(p,q)<0$, one has
\[
 \operatorname{Hom}_{\rm HS}(U,L^{\otimes w})\ne0.
\]
Here $L^{\otimes0}=\Q$. For every $n,r\ge0$ the rational Hodge classes in $H^{2r}(B_0^n,\Q)$ are spanned by cup products of $r$ divisor classes.
\end{lem}
\begin{proof}\label{proof:loc2}\phantomsection\label{idx:st1}
The Mumford--Tate torus lies in $\{x\in\operatorname{Res}_{E/\Q}\mathbf G_m:x\bar x\in\mathbf G_m\}$ by the polarization. The CM cocharacter and its conjugates have supports $\{1,2\},\{2,4\},\{4,3\},\{3,1\}$. They span a three-dimensional space, so the inclusion is equality. The character group is $\Z^4/\Z r$ for $r=(1,-1,-1,1)$. In particular the four coordinate characters are distinct. A simple rational representation corresponds to an orbit of characters.

Here $E$ acts by Hodge endomorphisms and its adjoint is complex conjugation for the induced polarization, since the diagonal group preserves it. Thus the Mumford--Tate group centralizes $E$ on its rank-one module and acts by similitudes. In coordinates indexed by $1,2,3,4$ the similitude equations reduce to $x_1x_4=x_2x_3$. The four indicator vectors above have the sole linear relation that the first plus the third equals the second plus the fourth, as seen by successively comparing coordinates $1,2,4$. They lie in the cocharacter space of the group defined over $\Q$ containing the Hodge cocharacter. Hence the connected torus has the asserted dimension. The relation vector $r$ is primitive, so the character quotient has no torsion. In particular any rational subrepresentation of $L$ becomes a sum of distinct weight lines stable as a set under the transitive Galois action, proving simplicity.

For $n=(n_1,\ldots,n_4)$ the possible first Hodge indices are
\[
 n_1+n_2,\quad n_2+n_4,\quad n_4+n_3,\quad n_3+n_1 .
\]
All are nonnegative precisely when
$-\min(n_1,n_4)\le\min(n_2,n_3)$. Choose an integer $k$ between these bounds. For the coordinate characters $\chi_j$ the new tuple gives
\[
 n'= (n_1+k,n_2-k,n_3-k,n_4+k)\in\Z_{\ge0}^4,\quad
 \prod_j\chi_j^{n'_j}=\prod_j\chi_j^{n_j},\qquad \sum_j n'_j=w .
\]
Indeed $\chi_1\chi_4=\chi_2\chi_3$ and the sum evaluates the character on scalar homotheties. A tensor with $n'_j$ copies of a nonzero vector of weight $\chi_j$ realizes the character over the splitting field. This is a character of $L^{\otimes w}$, proving the first assertion by descent and semisimplicity. The convention for $w=0$ is the tensor unit.

The four inequalities are just $n_u+n_v\ge0$ for all $u\in\{1,4\}$ and $v\in\{2,3\}$. This explains why effectiveness, despite possible duals and negative entries, suffices. A nonzero equivariant map from the given simple object to the tensor power exists over a splitting field by the occurrence of one weight. Since the linear equations for equivariance commute with extension of scalars, a nonzero map already exists over $\Q$, and is injective by simplicity.

On the Hodge group the four weights reduce to two independent characters and their inverses. An invariant monomial in the exterior algebra of copies of $L$ must pair each character with its inverse. It is a product of invariant degree-two tensors in that exterior algebra. Since invariants and the image of multiplication commute with scalar extension, the same spanning statement holds over $\Q$. Apply Lefschetz $(1,1)$. This also recovers the abelian-surface case of \cite{MZ}.
In coordinates the kernel of the similitude character is given by
$(z_1,z_2,z_2^{-1},z_1^{-1})$. It is connected, and is the Hodge group since the Mumford--Tate group is generated by the Hodge group and the scalar torus. For an exterior basis monomial let $m_i$ count, across all copies, the number of occurrences of weight $i$. Its restriction to this torus has character
\[
 z_1^{m_1-m_4}z_2^{m_2-m_3}.
\]
Weight zero is exactly the pair of equalities $m_1=m_4$, $m_2=m_3$. Pairing the actual positions and permuting the wedge factors gives the indicated product, with the sign of that permutation. For each $r$ the multiplication map from the $r$-th symmetric power of rational degree-two invariants to degree-$2r$ invariants has zero cokernel after splitting the torus. Faithfulness of extension of scalars gives the rational surjectivity used above.
\label{idx:en1}\end{proof}

\begin{lem}[Factorization with prescribed source dimension]\label{VI:factor}
Let $Y=D_0^m\times W_0^n\times F^r\times B_0^s$ over $\C$, with $m,n,r,s\ge0$, and set $d=\dim Y$. Every rational Hodge class on $Y$ is algebraic. Fix $0\le2c\le j\le2d$ and $w=j-2c$. For every rational Hodge endomorphism $T$ of $H^j(Y)$ with $(\operatorname{im}T)(c)$ effective there are finitely many pairs
\[
 \alpha_s\in\CH^{d-c}(Y\times F^w)_\Q,\qquad
 \beta_s\in\CH^{w+c}(F^w\times Y)_\Q
\]
such that $\sum_s\beta_s\circ\alpha_s$ acts as $T$ on $H^j(Y)$ and as zero on all $H^i(Y)$ with $i\ne j$. The intermediate space for each pair is $H^w(F^w)(-c)$, with $F^0=\operatorname{Spec}\C$.
\end{lem}
\begin{proof}\label{proof:loc3}\phantomsection\label{idx:st2}
Let $d=\dim Y$ and write $\mathcal T$ for the tensor category of rational Hodge structures generated by $L=H^1(B_0)$ and its dual.

\smallskip\noindent\emph{Step 1. All the cohomology lies in $\mathcal T$, by algebraic maps.} For the curve $F$ the Abel map induces $H^1(J(F))\simeq H^1(F)$. Its inverse is a Hodge class in $H^1(F)\otimes H^1(J(F))\subset H^2(F\times J(F))$, of type $(1,1)$ after dualizing $H^1(F)$, hence a divisor class by the Lefschetz theorem. The groups $H^0(F)$ and $H^2(F)$ are spanned by the fundamental class and a point. The isogeny $J(F)\sim B_0^3$ and its quasi-inverse are algebraic. By Section~\ref{VI:ferm}, $H^*(D_0)$ is a direct summand, by algebraic maps, of a sum of Tate twists of cohomology groups of powers of $F$, and the graph exhibits $H^3(W_0)$ as a direct summand of $H^3(D_0)$ by Proposition~\ref{VI:G}. The even summands of $W_0$ must be treated separately. In fact
\[
 H^{\rm even}(W_0)\simeq\Q\oplus\Q(-1)^{101}
 \oplus\Q(-2)^{101}\oplus\Q(-3).
\]
Choose dual algebraic bases for complementary even degrees. Taking their classes and the duals as maps from and to Tate structures realizes this decomposition by correspondences. The middle projector on $D_0$ is obtained by subtracting those even projectors from the diagonal. This isolates the summand used by the graph without imposing any condition on its action in degree two. Taking tensor products, for every product $Y'$ of copies of $D_0,W_0,F,B_0$ there are algebraic correspondences
\[
 H^*(Y')\ \xrightarrow{\ \iota\ }\ \bigoplus_aH^*(B_0^{n_a})(-c_a)\ \xrightarrow{\ \rho\ }\ H^*(Y'),\qquad\rho\,\iota=\mathrm{id}.
\]

\smallskip\noindent\emph{Step 2. Hodge classes are algebraic.} Let $\xi\in H^{2r}(Y')$ be a Hodge class. Then $\iota(\xi)$ is a tuple of Hodge classes on powers of $B_0$, of codimensions $r-c_a$, a component being zero when $r-c_a$ is negative or exceeds $2n_a$. These are algebraic by Lemma~\ref{VI:cm}. Hence $\xi=\rho(\iota(\xi))$ is algebraic. This applies in particular to $Y'=Y\times F^w$ and $Y'=F^w\times Y$.

\smallskip\noindent\emph{Step 3. The factorization in cohomology.} Let $T$ be a rational Hodge endomorphism of $H^j(Y)$ whose image $I$ is such that $I(c)$ is effective, of weight $w=j-2c$. Write $T=i\,T_0$ with $T_0\colon H^j(Y)\to I$ and $i\colon I\hookrightarrow H^j(Y)$. By Step~1 the structure $I(c)$ belongs to $\mathcal T$. It is semisimple, and by Lemma~\ref{VI:cm} each of its simple summands embeds in $L^{\otimes w}$, which is a direct summand of $H^1(F)^{\otimes w}\subset H^w(F^w)$ by algebraic maps. Hence there are Hodge morphisms
\[
 u\colon I(c)\longrightarrow H^w(F^w)^{\oplus m},\qquad v\colon H^w(F^w)^{\oplus m}\longrightarrow I(c),\qquad vu=\mathrm{id}.
\]
Denote by $u_s,v_s$ their components, $1\le s\le m$. The two arrows
\[
 a_s=u_s(-c)\,T_0\colon H^j(Y)\longrightarrow H^w(F^w)(-c),\qquad
 b_s=i\,v_s(-c)\colon H^w(F^w)(-c)\longrightarrow H^j(Y)
\]
are morphisms of Hodge structures and $\sum_sb_sa_s=i\,vu\,T_0=T$.

\smallskip\noindent\emph{Step 4. Cycles.} By Poincar\'e duality on $Y$ and on $F^w$, the arrow $a_s$ is a Hodge class in the K\"unneth component
\[
 H^{2d-j}(Y)\otimes H^w(F^w)\subset H^{2(d-c)}(Y\times F^w),\qquad 2d-j+w=2(d-c),
\]
and $b_s$ is a Hodge class in
\[
 H^w(F^w)\otimes H^j(Y)\subset H^{2(w+c)}(F^w\times Y),\qquad w+j=2(w+c).
\]
By Step~2 they are the classes of cycles
\[
 \alpha_s\in\CH^{d-c}(Y\times F^w)_\Q,\qquad\beta_s\in\CH^{w+c}(F^w\times Y)_\Q .
\]
Since each class lies in a single K\"unneth component, $\alpha_{s*}$ vanishes on $H^i(Y)$ for $i\ne j$ and equals $a_s$ on $H^j(Y)$, and $\beta_{s*}$ vanishes outside $H^w(F^w)$ and equals $b_s$ there. Put
\[
 \Gamma=\sum_{s=1}^m\beta_s\circ\alpha_s
 =\sum_{s=1}^m(\operatorname{pr}_{13})_*\big(\operatorname{pr}_{12}^*\alpha_s\cdot\operatorname{pr}_{23}^*\beta_s\big)\in\CH^{d}(Y\times Y)_\Q,
 \qquad(d-c)+(w+c)-w=d,
\]
the triple product being $Y\times F^w\times Y$. Then $\Gamma_*=\sum_sb_sa_s=T$ on $H^j(Y)$ and $\Gamma_*=0$ on $H^i(Y)$ for $i\ne j$. For $w=0$ the variety $F^0$ is a point. No splitting of $I(c)$ at the level of Chow motives is used.
\label{idx:en2}\end{proof}

\begin{proof}[Proof of Theorem~\ref{VI:A}]\label{proof:loc4}\phantomsection\label{idx:st3}
Throughout, a correspondence $\Gamma\in\CH^*(Y_1\times Y_2)_\Q$ acts by $\Gamma_*z=\operatorname{pr}_{2*}(\operatorname{pr}_1^*z\cdot\Gamma)$, and $(\Gamma'\circ\Gamma)_*=\Gamma'_*\Gamma_*$.

\smallskip\noindent\emph{Step 1. The three filtrations agree.} Let $Y$ be a product of copies of $D_0,W_0,F,B_0$, of dimension $d$, and let $0\le2c\le j$. The subspace $M^cH^j(Y)$ is a rational sub-Hodge structure, so by polarizability there is a Hodge projector $T$ of $H^j(Y)$ with image $M^cH^j(Y)$. Its image twisted by $c$ is effective of weight $w=j-2c$. Lemma~\ref{VI:factor} gives cycles
\[
 \alpha_s\in\CH^{d-c}(Y\times F^w)_\Q,\qquad\beta_s\in\CH^{w+c}(F^w\times Y)_\Q\qquad(1\le s\le m)
\]
with $T=\sum_s\beta_{s*}\alpha_{s*}$ on $H^j(Y)$. Each $\beta_s$ is a correspondence of codimension $w+c$ from the smooth projective variety $F^w$ of dimension $w=j-2c$, so $\operatorname{im}\beta_{s*}\subset\widetilde N^cH^j(Y)$ by definition of the niveau filtration. Its support has dimension $d-c$ and projects to a closed subset of $Y$ of codimension at least $c$, off which the classes in its image vanish. With the Gysin description of Section~\ref{geo:sec}, where the twist raises both Hodge indices by $c$, this gives
\[
 M^cH^j(Y)=\operatorname{im}T\ \subset\ \widetilde N^cH^j(Y)\ \subset\ N^cH^j(Y)\ \subset\ M^cH^j(Y).
\]
The ordinary Hodge conjecture for $Y$ is the first assertion of Lemma~\ref{VI:factor}. Compare the strong generalized Hodge conjecture for powers of abelian surfaces in \cite[Corollary~3.13]{VialA}.

\smallskip\noindent\emph{Step 2. A Chow projector onto $H^3(X)$.} Let $X=D_0$ or $W_0$. The even cohomology of $X$ is algebraic (Proposition~\ref{VI:G}) and the intersection pairing between $H^{2a}(X)$ and $H^{6-2a}(X)$ is perfect. Hence for $0\le a\le3$ there are classes
\[
 e_{a,k}\in\CH^a(X)_\Q,\qquad f_{a,k}\in\CH^{3-a}(X)_\Q,\qquad\deg(e_{a,k}\cdot f_{a,l})=\delta_{kl},
\]
such that the $e_{a,k}$ map to a basis of $H^{2a}(X)$. For $a=3$ we take $e_{3,1}=o$, a closed point, and $f_{3,1}=[X]$. For $f\in\CH^{3-a}(X)_\Q$, $e\in\CH^a(X)_\Q$ and any cycle $z$,
\[
 (f\times e)_*z=\deg(z\cdot f)\,e,\qquad
 (f'\times e')\circ(f\times e)=\deg(e\cdot f')\,(f\times e'),
\]
where a degree is zero unless the codimensions add up to three. Put $\pi_{2a}=\sum_kf_{a,k}\times e_{a,k}\in\CH^3(X\times X)_\Q$. The composition rule gives
\[
 \pi_{2a}\circ\pi_{2b}=\delta_{ab}\,\pi_{2a},\qquad\text{so}\qquad
 \pi_3:=\Delta_X-\sum_{a=0}^3\pi_{2a}\quad\text{is an idempotent.}
\]
The composites are computed by pushing the middle product forward to a point. For indices $a,b$ this product has codimension $a+3-b$. When $a\ne b$ its pushforward lies in $\CH^{a-b}(\operatorname{Spec}\C)=0$. For $a=b$ the degree pairing gives the required Kronecker delta. In cohomology $\pi_{2a}$ is the K\"unneth projector onto $H^{2a}(X)$. Since $H^1(X)=H^5(X)=0$, the projector $\pi_3$ acts as the identity on $H^3(X)$ and as zero in all other degrees. On $\CH^3(X)_\Q$ only $\pi_6=[X]\times o$ acts, so
\[
 \pi_{3*}z=z-(\deg z)\,o\qquad(z\in\CH_0(X)_\Q).
\]

\smallskip\noindent\emph{Step 3. The projector $P$.} Let $Y=X^2$, of dimension $d=6$, and let $\tau$ be the interchange of the factors. Put
\[
 P=\tfrac12\,(\Delta_Y+\Gamma_\tau)\circ(\pi_3\boxtimes\pi_3)\in\CH^6(Y\times Y)_\Q .
\]
The idempotents $\tfrac12(\Delta_Y+\Gamma_\tau)$ and $\pi_3\boxtimes\pi_3$ commute, so $P$ is an idempotent. The external product satisfies $\tau^*(\alpha\boxtimes\beta)=(-1)^{\deg\alpha\deg\beta}\beta\boxtimes\alpha$, which is $-\beta\boxtimes\alpha$ on $H^3(X)\otimes H^3(X)$. Hence
\[
 P_*H^6(Y)=\{x\in H^3(X)\otimes H^3(X):\ x\ \text{alternating}\}=\textstyle\bigwedge^2H^3(X),\qquad P_*H^i(Y)=0\quad(i\ne6).
\]
On zero-cycles no sign occurs. For closed points $x,y\in X$, with $z_x=[x]-o$, Step~2 gives
\begin{equation*}\tag{$\ast$}\label{VI:Ppoints}
 2P_*[(x,y)]=z_x\times z_y+z_y\times z_x .
\end{equation*}

\smallskip\noindent\emph{Step 4. Factorization through four curves.} Since $h^{3,0}(X)=1$, we have $\bigwedge^2H^{3,0}(X)=0$, so $\bigwedge^2H^3(X)$ has no part of type $(6,0)$ or $(0,6)$ and its twist by $1$ is effective of weight $4$. Apply Lemma~\ref{VI:factor} to the Hodge endomorphism $P_*$ of $H^6(Y)$ with $(d,j,c,w)=(6,6,1,4)$. It gives
\[
 \alpha_s\in\CH^5(Y\times F^4)_\Q,\qquad\beta_s\in\CH^5(F^4\times Y)_\Q,\qquad
 G:=\sum_{s=1}^m\beta_s\circ\alpha_s\in\CH^{5+5-4}(Y\times Y)_\Q,
\]
such that $G_*=P_*$ on $H^6(Y)$ and $G_*=0$ on $H^i(Y)$ for $i\ne6$. By the K\"unneth formula and Poincar\'e duality a correspondence is determined in cohomology by its action, hence
\[
 [P]=[G]\quad\text{in }H^{12}(Y\times Y,\Q).
\]

\smallskip\noindent\emph{Step 5. $G$ kills zero-cycles.} For $z\in\CH_0(Y)_\Q=\CH^6(Y)_\Q$,
\[
 \alpha_{s*}z\in\CH^{6+5-6}(F^4)_\Q=\CH^5(F^4)_\Q=0,
\]
because $\dim F^4=4$. Therefore $G_*=0$ on $\CH_0(Y)_\Q$.

\smallskip\noindent\emph{Step 6. Nilpotence.} The motive of $Y=X^2$ is finite-dimensional, by Section~\ref{VI:ferm} and stability under tensor products. The correspondence $P-G$ is homologically trivial by Step~4 and thus numerically trivial. Explicitly, for every cycle $R\in\CH^6(Y\times Y)_\Q$ one has
\[
 \deg\big((P-G)\cdot R\big)
   =\int_{Y\times Y}([P]-[G])\smile[R]=0 .
\]
This is the numerical ideal to which the nilpotence theorem applies. By Kimura's nilpotence theorem \cite[Proposition~7.5]{Kimura} there is $n\ge1$ with
\[
 (P-G)^{\circ n}=0\quad\text{in }\CH^6(Y\times Y)_\Q .
\]
On $\CH_0(Y)_\Q$ we have $(P-G)_*=P_*$ by Step~5, and $P_*$ is idempotent. Hence
\[
 P_*=(P_*)^n=\big((P-G)^{\circ n}\big)_*=0\quad\text{on }\CH_0(Y)_\Q .
\]
The nilpotent correspondence is the difference $P-G$. No commutation of $P$ and $G$ in the Chow ring is needed, because both actions on zero-cycles are computed before taking powers.

\smallskip\noindent\emph{Step 7. The relation.} By \eqref{VI:Ppoints} and Step~6, $z_x\times z_y+z_y\times z_x=0$ in $\CH_0(X^2)_\Q$ for all closed points $x,y$. The classes $z_x$ generate the group of degree-zero cycles, so by bilinearity
\[
 a\times b+b\times a=0\quad\text{in }\CH_0(X^2)_\Q\qquad(\deg a=\deg b=0).
\]
For integral $a,b$ the element $a\times b+b\times a$ of $\CH_0(X^2)$ has degree zero and is torsion. Since $H^1(X^2)=0$, the Albanese variety of $X^2$ is trivial, and Roitman's theorem \cite{Roit} identifies the torsion of the degree-zero part of $\CH_0(X^2)$ with the torsion of $\operatorname{Alb}(X^2)=0$. Hence the relation holds integrally. This removes denominators from the identity without any integral idempotent. This proves Theorem~\ref{VI:A}.
\label{idx:en3}\end{proof}

The same proof works for a smooth projective complex threefold with $h^{3,0}=1$, trivial $H^1$, algebraic even cohomology and finite-dimensional motive whenever the alternating-square projector factors in cohomology as in Lemma~\ref{VI:factor} for $(6,6,1,4)$. This last condition implies support on a divisor, and the reverse implication is not used.

For the mirror at zero, scaling the first coordinate gives four eigencharacters with exponents $1,2,3,4$ on $V_0$. Indeed the invariant residue tuples are constant, as in Lemma~\ref{VI:single}. In the exterior square the pairs $(1,4)$ and $(2,3)$ span the two-dimensional invariant space, entirely of type $(3,3)$. Removing the pairing line leaves one Tate summand in $K_0$. The other four pairs form a single Galois orbit and after twisting once have types $(4,0),(3,1),(1,3),(0,4)$. Lemma~\ref{VI:factor} realizes this last piece on four copies of $F$. The construction does not specify equations for a supporting divisor.

\section{From point classes to divisor support}
Write $c=h^3/5$ for a smooth quintic $X\subset\PP^4$, with $h$ its hyperplane class. For points $x,y$ put $u_x=[x]-c$,
$Q(x)=u_x\times u_x$ and $S(x,y)=u_x\times u_y+u_y\times u_x$.

\begin{prop}[Point classes and proper line sections]\label{VI:Q}
Let $X\subset\PP^4_\C$ be any smooth quintic threefold. For every $x\in X(\C)$,
\[
 Q(x)=0\ \text{in }\CH_0(X^2)_\Q,\qquad
 (5[x]-h^3)\times(5[x]-h^3)=0\ \text{in }\CH_0(X^2).
\]
The identity $a\times b+b\times a=0$ for all $a,b\in\CH_0(X)^0_\Q$ is equivalent to $S(x,y)=0$ for all complex points $x,y$. One has $S(x,y)=0$ in either of the following cases.
\begin{enumerate}[label=(\roman*)]
\item At least one of $x,y$ lies on an integral curve whose points are rationally equivalent in $\CH_0(X)_\Q$, in particular on a rational curve.
\item Both points lie in the proper intersection $X\cap L$ with a line $L\not\subset X$, and at most three distinct points of this intersection lie outside all curves of the preceding kind.
\end{enumerate}
\end{prop}
\begin{proof}\label{proof:loc5}\phantomsection\label{idx:st4}
Here a constant-cycle curve means an integral curve all of whose complex points have the same class in $\CH_0(X)_\Q$. For a general quintic use Voisin's small diagonal decomposition \cite{Vo12} in the form \cite[Theorem~0.5]{Fu}. Writing $\Delta_{ij}$ for the inverse image of the diagonal on positions $i,j$ and $c_i$ for the pullback of $c$, the formula is
\[
 [\Delta_{123}]=\Delta_{12}c_3+\Delta_{13}c_2+\Delta_{23}c_1
       +P_6(h_1,h_2,h_3)+\frac{1}{5!}\Gamma,
 \qquad
 \operatorname{Supp}(\Gamma)\subset\bigcup_{L\subset X}L^3 ,
\]
where $L$ runs through lines and $P_6$ is homogeneous of degree six. View this as a correspondence from the first factor. For a general point $x$ there is no contribution from lines. Indeed the family of incident pairs of a quintic and a line has dimension at most that of the parameter space, since the six conditions of vanishing on a fixed line are independent and the Grassmannian has dimension six. The term $c\times\Delta_X$ gives zero by dimension. Only the monomial $h_2^3h_3^3$ in the polynomial contributes. We get
\[
 [x]\times[x]=[x]\times c+c\times[x]+\mu\,c\times c
\]
and degrees give $1=1+1+\mu$, hence $\mu=-1$. More precisely, if $\lambda$ is the coefficient of $h_2^3h_3^3$, then
\[
 (\operatorname{pr}_{23})_*
   \big(\operatorname{pr}_1^*[x]\cdot P_6(h_1,h_2,h_3)\big)
 =\lambda h^3\times h^3=25\lambda\, c\times c.
\]
All monomials with a positive power of $h_1$ vanish on the point and the two remaining exponents cannot exceed three. Thus $25\lambda=\mu$, so the identity is exactly $Q(x)=0$.

For specialization, the parameter space of smooth pointed quintics is open in a projective bundle over $\PP^4$, hence smooth and irreducible. The preceding equality holds at its geometric generic point, by the general decomposition and base change, or by embedding a field of definition into $\C$ at a very general point. A rational equivalence after scalar extension descends with rational coefficients by spreading its finite data and specializing to a closed point of finite degree, then taking the norm. Specialize along a flag of regular local parameters at any given closed point of the base. The successive discrete valuation specializations for the smooth projective family preserve the section, powers of the relative hyperplane class and their external products. Thus $Q(x)=0$ everywhere.

To make the field change precise, define the universal pointed space and both cycles over $\overline{\Q}$. An embedding of its function field into $\C$ can be chosen with image point in the locus where the general decomposition and the incidence exclusion hold, by avoiding also the countably many proper closed subsets defined over $\overline{\Q}$. A finite expression as a sum of principal divisors spreads after shrinking a finite-type model of the extension, and specialization at a closed point followed by pushforward multiplies the generic difference by the extension degree. This proves the rational identity over the function field before the change of constants. Extend to the complex parameter space. At a smooth point with regular system of parameters $t_1,\dots,t_r$, each quotient by an initial segment is regular local and integral. The localization at the next principal height-one prime is a DVR. The corresponding sequence of specializations goes from the generic point to the prescribed point and is compatible with intersection by the hyperplane line bundle and the flat section \cite[\S20.3]{Fulton}.

The $u_x$ generate degree-zero cycles and $S$ is obtained by evaluating a bilinear expression on these generators. Let $C\subset X$ be an integral constant-cycle curve of degree $d$ and $x\in C$. With $i:X\hookrightarrow\PP^4$ the inclusion, the self-intersection formula gives
\[
 d h^3=i^*i_*[C]=c_1(\mathcal O_X(5))\cdot[C]
    =5h\cdot[C]=5d[x].
\]
Indeed a general hyperplane meets $C$ in a degree-$d$ cycle of the common point class. Since $d>0$, this proves $u_x=0$. For a rational curve equality of the point classes follows by pushforward from the normalization $\PP^1$.

For a proper line section its weighted sum of point classes equals $h^3$ by intersecting the three hyperplanes cutting out the line. Remove all terms with $u_x=0$. The remaining relation has the form $\sum_{j=1}^s m_j u_{x_j}=0$ with $m_j>0$ and, in the asserted case, $s\le3$. For a selected pair $i,j$ the sum $m_i u_{x_i}+m_j u_{x_j}$ is zero or a multiple of one other generator. Its external square is therefore zero. Expansion gives
\[
 0=m_i^2Q(x_i)+m_j^2Q(x_j)+m_i m_j S(x_i,x_j)
   =m_i m_j S(x_i,x_j).
\]
This proves the claim, including nonreduced intersections. For unrestricted points the sum of two generators need not be proportional to a generator.

Finally $5[x]-h^3$ is integral of degree zero. Its external square maps to $25Q(x)=0$ rationally, hence is integral torsion. By weak Lefschetz $H^1(X^2)=0$, so Roitman's theorem again kills it. The same reasoning removes any residual torsion from the cleared mixed identities.
\label{idx:en4}\end{proof}

If $p_1,\ldots,p_5$ are a proper line section, counted with multiplicities, then $\sum_i u_{p_i}=0$. Bilinearity gives $\sum_{j\ne k}S(p_k,p_j)=0$, and squaring $u_{p_1}+u_{p_2}=-(u_{p_3}+u_{p_4}+u_{p_5})$ gives $S(p_1,p_2)=\sum_{3\le i<j\le5} S(p_i,p_j)$. These identities do not supply the unrestricted bilinear relation. Indeed $Q(x)=0$ is a statement about point generators, and to polarize it one would need the same vanishing on their sums. A relation for such sums is precisely the extra input in the next proposition.

\begin{prop}[The bilinear identity implies divisorial support]\label{VI:voisin}
Fix $t\in\C$ with $t^5\ne1$ and $X\in\{D_t,W_t\}$. Suppose
\[
 a\times b+b\times a=0\quad\text{in }\CH_0(X^2)_\Q
 \qquad(a,b\in\CH_0(X)^0_\Q).
\]
There is a divisor $E\subset X^2$ such that the restriction
\[
 \bigwedge\nolimits^2 H^3(X,\Q)\longrightarrow H^6(X^2\setminus E,\Q)
\]
is zero, where the source is the alternating subspace of the middle K\"unneth component. In either case $K_t\subset N^1H^6(W_t^2,\Q)$.
\end{prop}
\begin{proof}\label{proof:loc6}\phantomsection\label{idx:st5}
Set $Y=X^2$. Use the Chow projector $P$ of Section~\ref{VI:ferm} formed with the even projectors of the given fibre and a degree-one point $o$. For all complex points of $Y$ one has
\[
 2P_*[x,y]=([x]-o)\times([y]-o)+([y]-o)\times([x]-o)=0
\]
by hypothesis. Choose a countable algebraically closed field $k\subset\C$ defining $Y$, $P$ and $o$, and an embedding $K=k(Y)\hookrightarrow\C$ over $k$. This exists by choosing images for a transcendence basis in $\C$ and then extending to the finite algebraic extension. The generic restriction $P_\eta\in\CH^6(Y_K)_\Q$ maps to the evaluation at this complex pair, by the graph definition of the action.

Here is the descent in the Bloch--Srinivas argument \cite{BS}. Spread the rational equivalence of $(P_\eta)_\C$ with zero over a finite-type integral $K$-algebra in $\C$. After shrinking, all the finitely many cycles and rational functions in it specialize, by the same specialization argument as in Proposition~\ref{VI:Q}. At a closed smooth point the residue field $L$ is finite over $K$. Thus $(P_\eta)_L=0$. For $\pi:Y_L\to Y_K$, the identity $\pi_*\pi^*P_\eta=[L:K]P_\eta$ gives $P_\eta=0$ over $K$ with rational coefficients. The colimit and localization sequences now give
\[
 \begin{aligned}
 \varinjlim_{U\subset Y}\CH^6(U\times Y)_\Q
     &=\CH^6(Y_K)_\Q,\\
 \CH_6(E\times Y)_\Q&\longrightarrow\CH_6(Y\times Y)_\Q
       \longrightarrow\CH_6((Y\setminus E)\times Y)_\Q\to0 .
 \end{aligned}
\]
The colimit runs over dense opens defined over $k$. The first equality supplies one such open on which $P$ vanishes. Enlarge the complement to a divisor $E$, then the second row supplies the required representative. Extend scalars to $\C$.

The transpose now acts by classes supported on $E$, since its restriction on the target to $Y\setminus E$ is zero. In degree six $H^3(X)\otimes H^3(X)$ is orthogonal to the other K\"unneth summands, and the interchange is an involutive isometry. More explicitly, for the middle K\"unneth projection $e$ on $H^6(Y)$ the adjoint for cup product satisfies $e^\dagger=e$. Since $\tau^{-1}=\tau$ and $e$ commutes with $\tau^*$,
\[
 ({}^tP)_*=(P_*)^\dagger
 =e\,\tfrac{1+\tau^*}{2}
 =\tfrac{1+\tau^*}{2}\,e=P_* .
\]
This equality of cohomological actions puts the entire alternating image in the kernel of restriction to the single complement $Y\setminus E$. This proves the asserted support. If $X=D_t$, transport by $q_*\boxtimes q_*$, a correspondence of shift zero which preserves coniveau by the Gysin description in Section~\ref{geo:sec}. The composite with $q^*\boxtimes q^*$ multiplies $V_t^{\otimes2}$ by $125^2$, so its projection onto $\bigwedge^2 V_t$ is onto. For $X=W_t$ the inclusion of $K_t$ is immediate.
\label{idx:en5}\end{proof}

\section{Geometric coniveau and algebraic intermediate Jacobians}\label{geo:sec}

Let $Z=\prod_{t\in S}(D_t^{m_t}\times W_t^{n_t})$, where
$S\subset\Q\setminus\{0,1\}$ is finite. We use Theorem~\ref{VI:arith} at one prime in this section.
We compute actual supports without assuming Hodge fullness.
Cohomology is rational Betti cohomology unless otherwise stated.

\subsection{Why the complementary cohomology comes from curves}\label{VI:curveproof}

\begin{proof}[Proof of Proposition~\ref{VI:C}]\label{proof:loc7}\phantomsection\label{idx:st25}
Candelas, de la Ossa, van Geemen and van Straten \cite[\S1.5]{CdOGS} predict a four-dimensional kernel for the map from middle cohomology to the cohomology of a moving curve of lines. For the present application we require the rational image of the transpose cylinder. It does not require the integral index of that image. We first calculate a correspondence on the threefold that continues to make sense even when the parameter curve of lines acquires singularities.

\noindent\emph{Specialization of pairs of points on one line.}
Use the moving surface of the relative Hilbert scheme of lines and its Stein factorization over the parameter line, as in Musta\c{t}\u{a} \cite[Theorem~5.1 and Proposition~7.1]{Must}. Restrict to $t^5\ne1$, including zero. The surface is smooth and proper over the parameter line in the sense that the total space is smooth and the map is proper. The finite part of the factorization is a connected double cover, ramified at zero. Over this cover the morphism has connected fibres, of Pl\"ucker degree $250$ generically. It is flat, since a local parameter on the smooth base curve acts injectively on the local rings of the integral surface. The degree is therefore $250$ everywhere. The subgroup $H\rtimes A_5$ of the symmetry group fixes the two geometric generic connected components separately, since neither $H$ nor $A_5$ admits a nontrivial homomorphism to $S_2$. Its action on the finite Stein cover is therefore the identity on a dense open, hence everywhere by separatedness. It preserves every fibre over the cover, including the scheme multiplicities.

At zero every line is obtained by joining a vertex $x_i=r x_j$ on the $ij$-coordinate line, $r^5=-1$, to a point of the plane Fermat curve $F_{ij}$ in the complementary coordinates. Indeed on a line the five coordinates are binary linear forms. Fifth powers of at most five pairwise nonproportional forms are independent by the Vandermonde determinant, choosing finite slopes. Each nonzero proportionality class must cancel separately. There must be at least two such classes for a line, so one is a pair. A vanishing coordinate gives a point of the same construction. Each family lies in a linear Pl\"ucker plane by wedging with the fixed vertex, and has degree five. The fifty families are permuted transitively by $H\rtimes A_5$, since a diagonal change of the vertex can be compensated in a third coordinate. Let $Z_{ij,r}$ denote the corresponding plane quintic in the Grassmannian. Invariance forces a common multiplicity $c$ for all fifty possible components in the special cycle on the Stein base. The degree computation gives
\[
 250=\deg\!\left(c\sum_{i<j}\sum_{r^5=-1}[Z_{ij,r}]\right)
 =c\binom52\cdot5\cdot5,\qquad c=1 .
\]
This cycle belongs to a single fibre over the Stein base. Pullback of the parameter $t=0$ from the original line counts that fibre twice.

For a fibre one-cycle $\sum m_a[C_a]$ on the Grassmannian take the normalizations and the incidence surfaces with maps $p_a$ to the normalized curve and $u_a$ to the threefold. Write
\[
 \alpha_a=p_{a*}u_a^*,\quad \beta_a=u_{a*}p_a^*,\qquad
 T_t=\sum_a m_a\beta_a\alpha_a.
\]
The first map goes from $H^3$ to $H^1(-1)$. The operator $T_t$ is induced by the image in $D_t^2$ of the twofold fibre product of the universal line over the fibre one-cycle. Indeed on each normalization the two incidences impose a common parameter, and the two projections of the fibre product compute the displayed composite by flat base change. Normalization has generic degree one. On the total surface this construction takes a flat pullback by a bundle with fibre $\PP^1\times\PP^1$, then a proper pushforward. Both commute with taking the cycle of a fibre by the refined intersection formula \cite[\S\S6.2, 20.3]{Fulton}. Thus $T_t$ is the restriction of a single relative correspondence, and gives a flat endomorphism of the middle local system on the connected double cover. There is no smoothness requirement on the special parameter curve.

\smallskip
\noindent\emph{The five cones for each coordinate pair.}
Fix $i,j$ at zero and index the incidence maps by $r$. Two different cones are hyperplane sections meeting transversally along $F_{ij}$, away from their vertices. The two normal equations $x_i-rx_j$, $x_i-r'x_j$ are independent on the threefold since on the base the Fermat differential only involves complementary coordinates. The intersection section projects by the identity to both base curves. The transverse pullback formula gives $\alpha_r\beta_{r'}=1$ for $r\ne r'$.

For the self-pairing blow up the vertex. Its exceptional divisor $E$ contributes no degree-three cohomology by the blowup formula. The incidence surface becomes the smooth strict transform $S$ with class $\rho^*h-5E$, for the blowup $\rho$ and hyperplane $h$. In the chart $x_j=1$ the equation expresses $x_i-r$ as a unit times the sum of the other three fifth powers. Blowing up those three parameters records their direction in $F_{ij}$ and extracts the fifth power of a local exceptional equation. Each ruling meets $E$ once. Write $j:S\hookrightarrow\widehat D$ and let $L$ be a ruling. Since the exceptional summands on blowing up a point have even degree, $\rho^*\rho_*$ is the identity on $H^3(\widehat D)$. Thus for $z\in H^1(F_{ij})$ the self-intersection formula gives
\[
 \begin{aligned}
 \alpha_r\beta_r(z)
 &=p_*j^*\rho^*\rho_*j_*p^*z
   =p_*\big(c_1(N_{S/\widehat D})\smile p^*z\big)\\
 &=\big((\rho^*h-5E)\cdot L\big)z=(1-5)z=-4z .
 \end{aligned}
\]
Let $\beta$ sum the five maps and let $\alpha$ collect the five transposes. If $\mathbf 1=(1,1,1,1,1)^{\rm t}$, then
\[
 \alpha\beta=(\mathbf 1\mathbf 1^{\rm t}-5I_5)\otimes
 \operatorname{id}_{H^1(F_{ij})},\qquad
 \operatorname{rank}(\alpha\beta)=4\cdot(2\cdot6)=48 .
\]
The genus is $(5-1)(5-2)/2=6$. The matrix has kernel the diagonal and acts by $-5$ on the sum-zero part.

Simultaneous scaling of the $i,j$ coordinates preserves each ruling, so the image of $\beta$ lies in its fixed subspace. By the Fermat character calculation in Proposition~\ref{VI:G} the latter has dimension $4\cdot12=48$, since the two exponents must be opposite and the other three nonzero of sum zero. Therefore $\beta$ fills that space and its kernel is exactly the diagonal in the five sources. The transpose vanishes on the orthogonal complement of the fixed space, which is nondegenerate by averaging. On the fixed space $\beta\alpha\beta=-5\beta$, giving
\[
 T_0=-5\sum_{i<j}P_{ij}
\]
for the ten averaging projectors. A Fermat character with no opposite pair uses at most two residues, one from each pair of opposites. Two different values with multiplicities $a,5-a$ would have nonzero sum for $1\le a\le4$. Thus the kernel comprises exactly the four constant characters. On the other $200$ characters the eigenvalues are strictly negative. More precisely, there are $80$ characters with three opposite pairs and $120$ with two. To check this, a character involving all four residues would have nonzero sum after repeating one. With three residues exactly one opposite pair of values occurs. For multiplicities $(3,1,1)$ the repeated value $a$ has remaining pair $-a,-2a$ by the sum condition and distinctness. There are $4\cdot5\cdot4=80$ such characters. For $(2,2,1)$ the repeated values cannot be opposite since that would force the last to be zero. The single value is therefore opposite one repeated value, giving two opposite pairs of positions. The operator at the Fermat point is diagonal in these character spaces. In particular
\[
 \det(X-T_0)=X^4(X+15)^{80}(X+10)^{120},
 \qquad
 1-P=-\frac{T_0(T_0+25)}{150}.
\]
The second equality follows by evaluating both sides at each of the three eigenvalues. Over the smooth parameter locus, $P$ is a flat endomorphism and so is $T_t$ on the pullback to the connected Stein base. The polynomial identity persists under transport. Since $PT_0=0$ also transports, it follows in both directions that $\operatorname{im}T_t=\ker P=M_t$. In particular the operators coming from the two sheets agree. To see this last assertion without choosing a path through the base, the two pullbacks are flat endomorphisms on the same connected cover, interchanged by its involution. At the ramification point above zero they agree, so their difference vanishes identically.

\smallskip
\noindent\emph{Recovering the cylinder image from the composite.}
The inclusion $\operatorname{im}T_t\subset\sum_a\operatorname{im}\beta_a$ alone would allow extra classes on a special fibre. We verify equality on each fibre using polarizations. Write $U=\bigoplus_a H^1(\widetilde C_a)$, $V=H^3(D_t)(1)$, and $D=\operatorname{diag}(m_a)$ on $U$, all $m_a>0$. Regard $\beta:U\to V$ and $\alpha:V\to U$ as maps of weight-one Hodge structures. For $v\in H^3(D_t)$ and $u=(u_a)\in U$ the projection formula gives
\[
 \sum_a\int_{\widetilde C_a}(\alpha_a v)\smile u_a
 =\sum_a\int_{S_a}u_a^{\prime *}v\smile p_a^*u_a
 =\int_{D_t} v\smile\beta u ,
\]
where $S_a$ is the incidence surface and $u'_a:S_a\to D_t$ its evaluation map. The cup products polarize the two sides up to a fixed sign and the common Tate normalization. Indeed all $H^1$ of a curve is primitive and the middle cohomology of $D_t$ is primitive since $H^5(D_t)=0$. The Hodge--Riemann relations therefore give positive Hermitian forms after applying the Weil operators and the polarization signs. The operators commute with the maps of weight one. With the direct sum metric on $U$, the Hermitian adjoint of $\beta$ is $c\alpha$ for a common nonzero scalar $c$. Consequently
\[
 \langle\beta D\beta^\dagger v,v\rangle
 =\sum_a m_a\Vert(\beta^\dagger v)_a\Vert^2,
 \qquad
 \ker(\beta D\alpha)=\ker\beta^\dagger .
\]
Taking ranks and using the inclusion proves $\operatorname{im}\beta=\operatorname{im}T_t=M_t(1)$ in the twisted space. This proof applies to reducible fibres and uses no irreducibility assertion for $V_t$. It also gives $M_t\subset N^1H^3(D_t)$ on the whole smooth pencil, since each incidence surface maps into a subset of dimension at most two.

\smallskip
\noindent\emph{A direct summand over the ground field.}
At a rational parameter, or at the generic point over $\Q(t)$, take the whole moving fibre over the original parameter line with its scheme multiplicities, and the normalization $C$ of its reduction. The moving surface descends to $\Q$ as the unique two-dimensional component. Its fibre and the normalization of the reduction are defined over the corresponding ground field. Over $\C$ the cycle sums the two cycles over the Stein base, counting a ramification point twice. This follows by pulling back the divisor of a local parameter along the finite double cover. For $\alpha,\beta$ on this new source and the diagonal matrix $D$ of multiplicities, $\beta D\alpha$ is twice the transported operator just calculated. In particular it is invertible on $M_t$. Let $e$ be the complementary projector $1-P$ on degree three, defined over $\Q$ by the Galois-invariant average and the middle K\"unneth projector. The latter is the diagonal minus the four even projections from powers of $h$ and their duals. Put $T=\beta D\alpha$. Twice the transported operator has eigenvalues $-30,-20$ on $M_t$, so that
\[
 (T+30)(T+20)|_{M_t}=0,\qquad
 u(X)=-\frac{X+50}{600},\qquad u(T)T|_{M_t}=1 .
\]
The polynomial identity applies at the generic point by embedding $\Q(t)$ into $\C$ with transcendental image of $t$. The maps
\[
 i=\alpha e,\qquad r=u(\beta D\alpha)e\beta D,\qquad ri|_{M_t}=1
\]
are algebraic over $\Q$ or $\Q(t)$, respectively. The same identity holds in every \'etale realization by comparison. Twisting once identifies $M_t(1)$ with a summand of $H^1(C)$, hence of the first cohomology of the product of its Jacobians with descent. Indeed the degree-one identification uses an Abel map after choosing base points over a finite extension. Its action on $H^1$ is independent of translations, so averaging over the conjugate choices preserves it. The reverse arrow is a divisor class on the curve times the Jacobian by duality and Lefschetz $(1,1)$, or is obtained from the Poincar\'e bundle. For a geometrically disconnected curve the product is taken over the geometric components with its natural descent, equivalently by Weil restriction from fields of definition of components. This also proves semisimplicity of the Galois realization by Faltings \cite{Falt,FaltFG}, the second reference covering finitely generated extensions of $\Q$.

\smallskip
\noindent\emph{Recognizing the summand.}
First fix $t\in B^\circ(\Q)$. At good rational primes $q\equiv1\bmod 5$ with $s\ne0,1$ after reduction, write $Y_t=D_t/H$ for the finite quotient. By Goutet \cite[Theorem~4.12 and Example~6.1]{Gou},
\[
 \#D_t(\F_q)-\#Y_t(\F_q)
 =q\sum_{v=3,4} b_v\bigl(\# C_{v,t}(\F_q)-q-1\bigr),
 \qquad (b_3,b_4)=(10,15).
\]
Each affine count gains one point on completion because the exponent at infinity is $-7$ prime to five. Normalization over each finite branch point also leaves a unique rational point. For the finite quotient, higher direct images of the constant $\Q_\ell$-sheaf vanish and the invariant direct image is the constant sheaf, by transitivity on each geometric fibre. Thus $H^*(Y_t)$ is invariant cohomology. All even degrees of $D_t$ are invariant. Writing $\Phi_q$ for geometric Frobenius, the two point-count differences are
\[
 \begin{aligned}
 \#D_t(\F_q)-\#Y_t(\F_q)&=-\operatorname{tr}(\Phi_q\mid M_t),\\
 q\sum_v b_v\big(\#C_{v,t}(\F_q)-1-q\big)
 &=-q\operatorname{tr}(\Phi_q\mid H^1(A_t)).
 \end{aligned}
\]
The two minus signs come from degrees three and one. The Tate twist $(1)$ divides the first trace by $q$. This applies away from the finite bad set and the coefficient prime.

For every element outside $G_{\Q(\mu_5)}$ both traces vanish. On the left the element permutes the nontrivial characters of $H$ by a nonidentity scalar of $\F_5^\times$, with no fixed character. On the right it does the same to the nontrivial characters of the respective deck groups. The trivial eigenspace is zero since the base curve is $\PP^1$. Chebotarev density and the character criterion for semisimple representations now give an isomorphism over $\Q_\ell$. To see the field of coefficients directly, the intertwining conditions are linear and a nonzero determinant on their solution space over $\overline\Q_\ell$ remains a nonzero polynomial over $\Q_\ell$.

\smallskip
\noindent\emph{From rational fibres to one pair of relative correspondences.}
The preceding trace comparison at rational points suffices for a statement over the parameter curve. The four sections $0,1,s,\infty$ are disjoint over $B^\circ$. The smooth completions of the cyclic covers form smooth proper families there. Indeed the normalizations are \'etale away from the sections. At a section, after removing a fifth power and taking a fifth root of a unit \'etale locally, the equation is $w^5=z^a$ with $1\le a\le4$, whose normalization is $z=u^5$, $w=u^a$. Thus their relative Jacobians define the abelian scheme $\mathcal A\to B^\circ$. Let $\mathcal D$ denote the smooth projective Dwork family on the same base. The invariant average and its complement on $R^3$ are defined over $B^\circ$, since the average is Galois invariant.

Fix one prime $\ell$. The two lisse sheaves with fibres $M_t(1)$ and $H^1(A_t)$ give representations of $\Pi=\pi_1(B^\circ,\bar\eta)$, where $\bar\eta$ is a geometric generic point. Their traces agree on the image of every rational section of $\Pi\to G_\Q$ by the preceding argument. To see that they agree on all of $\Pi$, let $N$ be any open normal subgroup. Hilbert irreducibility \cite[Proposition~3.3.1 and Theorem~3.4.1]{SerreH} gives a rational $t$ with connected fibre in the connected Galois cover attached to $N$. The action of $\Pi/N$ on its fibre is regular, so transitivity means that the specialized Galois image surjects onto $\Pi/N$. Every coset of $N$ therefore meets the locus of equality of the two traces. As this locus is closed and $N$ is arbitrary, it is all of $\Pi$. Choices of paths to the fibres affect only conjugation.

Pull back to $G_{\Q(t)}$. We use the characteristic-zero isogeny and semisimplicity theorems for finitely generated fields in exactly the form recorded in \cite[proofs of Theorems~1.1 and~4.3]{ZarFG}. The endomorphism statement there implies the homomorphism statement by applying it to a product and multiplying on the two sides by the factor projectors. Duality gives the corresponding assertion on $H^1$. Both generic representations are semisimple by the retraction above and the semisimplicity theorem for abelian varieties over finitely generated fields \cite[\S3]{FaltFG}. Hence they are isomorphic by the character criterion. For clarity, let $J$ be the descended product of Jacobians of the normalized moving curve at the generic point, and let $i,r$ be the inclusion and retraction on $H^1(J)$ constructed above. For an intertwining isomorphism $h:M_\eta(1)\to H^1(A_\eta)$, the two maps
\[
 h r:H^1(J)\longrightarrow H^1(A_\eta),\qquad
 i h^{-1}:H^1(A_\eta)\longrightarrow H^1(J)
\]
are induced by $\Q_\ell$-linear combinations of homomorphisms in the opposite directions by the isogeny theorem \cite[\S3]{FaltFG}. Composing their graph correspondences with $i,r$ realizes $h,h^{-1}$ on the indicated summands. Use finitely many rational correspondences occurring in these combinations. The product of the two determinants, in fixed bases, is a nonzero polynomial in their coefficients over $\Q_\ell$. Since $\Q$ is infinite it has a nonzero value at a rational tuple. Indeed one can view the product as a polynomial in the last variable, specialize the other variables so that a chosen nonzero coefficient survives by induction, and avoid the finitely many roots in the last variable. This gives rational arrows $f,g$ over $\Q(t)$ invertible on the indicated groups. Insert the projector $e$ on the threefold side throughout. By Betti comparison after an embedding $\Q(t)\hookrightarrow\C$, the characteristic polynomial of $gf$ on $M_\eta(1)$ is rational with nonzero constant coefficient. Cayley--Hamilton now expresses $(gf)^{-1}g$ as a rational correspondence inverse to $f$ on cohomology. The same pair works for every coefficient prime by comparison.

The cohomological shift of the forward arrow is $-2$ and that of its inverse is $2$. In particular the two cycles at the generic point belong to
\[
 \CH^2(D_\eta\times A_\eta)_\Q,\qquad
 \CH^{101}(A_\eta\times D_\eta)_\Q
\]
respectively, since $\dim A_\eta=10\cdot4+15\cdot4=100$. These codimensions are unchanged on taking the closures in the two relative products of $\mathcal D$ and $\mathcal A$, term by term. Restrictions to fibres are refined pullbacks. The cycle class of each closure restricts to the class of that pullback by compatibility of cycle classes with regular embeddings \cite[\S\S6.2,19.2,20.3]{Fulton}. On a smooth proper family this global class defines a section of the relative cohomology sheaf, and pullback, cup product and proper pushforward give maps of local systems. Their composites are identities on the indicated summands at the geometric generic point, hence on every stalk by connectedness. Betti comparison gives the same conclusion on complex fibres. This argument does not require smoothness of the auxiliary family of lines over the whole base. It identifies the aggregate summand, without matching individual characters or asserting inverse identities modulo rational equivalence.

\smallskip
\noindent\emph{The two genus-two quotients.}
Finally, put $f_v(x)=x^2(1-x)^v(1-x/s)^{5-v}$ and $r_v(x)=-t^{v+2}(1-x)(1-x/s)/x$. Direct multiplication gives
\[
 f_v(x)f_v(s/x)=r_v(x)^5,\qquad r_v(s/x)=r_v(x).
\]
These rational formulas give an automorphism of the smooth complete curve because they are inverse to themselves on its function field. The involution $\iota(x,y)=(s/x,r_v(x)/y)$ fixes one sheet over each solution of $x^2=s$ and none elsewhere. Indeed it acts on those five sheets by inversion followed by translation. The four orders $2,v,5-v,-7$ give total ramification. If $g$ is the genus of $C_{v,t}$ and $g'$ that of the involution quotient, Riemann--Hurwitz gives
\[
 2g-2=5(-2)+4(5-1)=6,\qquad
 6=2(2g'-2)+2,\qquad g=4,\quad g'=2 .
\] Let $d(x,y)=(x,\zeta_5y)$ and put $D=d^*$. Then
\[
 \iota d\iota=d^{-1},\quad
 \iota^*(D-D^{-1})=-(D-D^{-1})\iota^*,\quad
 \ker(D-D^{-1})=0 .
\]
Indeed $D^2$ generates the same group as $D$, and the quotient is $\PP^1$, with zero $H^1$. Pullback from the quotient by $\iota$ identifies its first cohomology with the plus space by the trace identity $1+\iota^*$. The displayed operator carries the plus space isomorphically onto the minus space. Their sum therefore comes from two copies of the quotient Jacobian over $\Q(\mu_5)$. The operator $d^*+(d^{-1})^*$ on the plus space satisfies the irreducible polynomial $X^2+X-1$ and gives real multiplication. \label{idx:en25}\end{proof}

\subsection{A group preserving supports}

Write $N^cH^k$ for classes vanishing off a closed algebraic subset of
codimension at least $c$. Write $\widetilde N^cH^k$ for the sum of
images by algebraic correspondences from $H^{k-2c}(Y)(-c)$ with $Y$
smooth projective of dimension $k-2c$. This is
Vial's niveau filtration, \S1.1 \cite{VialN}.
It lies in $N$ since a correspondence of codimension $\dim Y+c$ has image
supported in codimension at least $c$. The same bound applies to
arbitrary smooth projective sources. Conversely $N$ is generated by
proper pushforwards from smooth projective sources of dimension
$\dim Z-c$ by
Deligne's theorem as stated by
Benoist--Ottem, Theorem~2.1 \cite{BO}. Their strong coniveau
uses proper maps. The index $\widetilde N$ here always denotes
Vial's middle-degree construction. For example, in degree six
and step one on a sixfold, the two source dimensions are five
and four respectively. Only the first description is identified
with support by Deligne's theorem. Consequently a correspondence shifting
degree by $2a$ shifts either filtration by at least $a$, by composition.
External products add lower bounds for both filtrations. To decrease a
niveau index by one, adjoin a projective plane to the source and contract
its middle hyperplane class with a hyperplane.

In detail, if a correspondence from a source of dimension $m=k-2c$ has codimension $m+c$, its pullback after adjoining $\PP^2$, intersected with the hyperplane of that plane, has codimension $m+2+(c-1)$. It takes $\alpha\boxtimes h$ to the old image of $\alpha$ because $\int_{\PP^2}h^2=1$. This verifies monotonicity for the precise middle-degree convention used here. For $N$, a Gysin generator composed with a correspondence of shift $a$ is supported on a cycle of dimension $\dim(\mathrm{target})-c-a$, giving the claimed functoriality even for negative shifts when $c+a\ge0$. For niveau the target middle degree for the source is
$(k+2a)-2(c+a)=k-2c$, so the same source and the composite
correspondence work. For products of two such sources the dimension
is the sum of the middle degrees, and the exterior product of
correspondences adds the shifts. These statements concern the steps
where the resulting indices are nonnegative. All comparisons between
geometric coniveau and the Gysin description here use rational coefficients.

For each original threefold use the splitting
\[
 H^3(D_t)=V_t\oplus M_t,\qquad V_t=H^3(W_t),\qquad M_t=H^1(A_t)(-1)
\]
of Propositions~\ref{VI:G} and~\ref{VI:C}, where
$A_t=J(C_{3,t})^{10}\times J(C_{4,t})^{15}$ up to isogeny. Put $A=\prod_{t:\,m_t>0}A_t$, with the empty product interpreted as the zero abelian variety. In taking the group acting on $H^1(A)$ one copy suffices for each parameter, since a repeated summand carries the diagonal action. For rational $t$ we
can simplify the group acting on these abelian factors.

\begin{lem}[The two cyclic covers at a collision]\label{geo:toric}
For every $t\in\Q\setminus\{0,1\}$ there is a prime $q\ne5$ and a finite extension $L/\Q_q$ such that both $J(C_{3,t})$ and $J(C_{4,t})$ have semistable reduction over $L$, with
\[
 \operatorname{rk}_{\rm tor}J(C_{3,t})
 =\operatorname{rk}_{\rm tor}J(C_{4,t})=4.
\]
The prime may depend on $t$. No simple geometric isogeny factor of any finite product of the $A_t$ at such rational parameters is of CM type.
\end{lem}
\begin{proof}\label{proof:loc8}\phantomsection\label{idx:st6}
Write $t=a/b$ in lowest terms with $b>0$. A prime distinct from five
dividing $\Phi_5(a,b)$ is a place at which $s=t^5$ is a unit and
$s-1$ has positive valuation. Such a prime exists for
$H=\max(|a|,b)\ge2$. For opposite signs use
$(|a|^5+b^5)/(|a|+b)\ge H^4/2$, and for like signs use $H^4$.
The valuation at five is at most one by reduction modulo five and
expansion in $a-b$. For $t=-1$ take the place over two.

Indeed $\Phi_5(a,b)$ is coprime to $ab$, and modulo five is $(a-b)^4$. If five divides $a-b$, put $d=a-b$ and expand
$\Phi_5(a,b)=5b^4+10b^3d+10b^2d^2+5bd^3+d^4$.
Only the first term can have valuation one. The lower bound for $H\ge2$ exceeds five, so some other prime divides the value. At $t=-1$ one has $s-1=-2$ directly. In every case the place only needs to be common to the two covers of this label.

Blow up the marked line in the ideal $(x-1,s-1)$. The two colliding branch points $1,s$ have exponents $v,5-v$, so the cover is unramified at the new node. More explicitly put $u=x-1$, $z=(s-1)/u$. In the chart $uz=s-1$ we have
\[
 (y/u)^5=(-1)^v x^2s^{v-5}(z-1)^{5-v}.
\]

The complementary chart $w=(x-1)/(s-1)$ has equation
\[
 (y/(s-1))^5=(-1)^v x^2s^{v-5} w^v(1-w)^{5-v}.
\]
It separates the marked sections $w=0,1$. At the old infinity the order of the original right hand side is $-7\equiv3\bmod 5$. On the original component the colliding pair disappears after division by $u^5$, and the remaining branch exponents are $2,3$. At the new node the displayed Kummer equation is finite \'etale because its right hand side is invertible and the residue characteristic is prime to five.
The right side is a unit at the node. After a finite extension the five points above it split, since the residue characteristic differs from five. Away from the node, at a branch section normalization of the tame cover is smooth, as adjoining a fifth root of a uniformizing parameter gives a local parameter upstairs. On each component of the base there are two nontrivial branch exponents prime to five, namely $2,3$ or $v,5-v$. Each normalized component upstairs is connected of genus zero by Riemann--Hurwitz. Resolving any thickness of a node only subdivides the corresponding edge. The dual graph thus has two vertices joined by five edges before subdivision, so its first Betti number is four. The generalized Jacobian of the special fibre is a torus of rank four, which gives totally toric semistable reduction for both Jacobians. Toric rank is additive
under products and invariant under isogeny in semistable reduction.
A positive-dimensional CM constituent has potentially good
reduction by
Serre--Tate, \S5 \cite{ST},
contradicting maximal toric rank.

More explicitly, in the strict henselization away from a node the unit in $Y^5=z^a\cdot\mathrm{unit}$ has a fifth root, and $\gcd(a,5)=1$ identifies the normalization with the chart $z=\xi^5$, $Y=\xi^a$ after removing the unit and possible fifth powers. These charts and the \'etale charts at nodes show that the described semistable model has no extra positive-genus components. Each connected degree-five component has $2g-2=-10+2(5-1)=-2$. Before regularization the two normalized components meet in five distinct unramified branches. Thus the dual graph has two vertices and five edges. If a local equation at a node is $uz=\pi^e$ up to a unit, regularizing replaces that edge by a chain with $e$ edges and $e-1$ new vertices. Consequently its first Betti number remains
\[
 b_1=\#\mathrm{edges}-\#\mathrm{vertices}+1=5-2+1=4 .
\]
The normalization exact sequence for units gives
\[
 1\to\mathbf G_m\to\mathbf G_m^{\,\#\mathrm{vertices}}
 \to\mathbf G_m^{\,\#\mathrm{edges}}\to\operatorname{Pic}^0
 \to\prod_i\operatorname{Pic}^0(\widetilde C_i)\to 0.
\]
Here the vertices index the normalized components $\widetilde C_i$, and the second torus map records ratios at the two branches of each node. The semistable Jacobian theorem identifies this connected Picard variety with the connected special fibre of the N\'eron model after regularization \cite[Chapter 9]{BLR}. Finite extension and subdivision preserve its toric rank. An isogeny and a quasi-inverse act on the tori with composites multiplication by an integer, hence preserve their ranks. A simple constituent of the entire product occurs in at least one of the individual Jacobians, by nonvanishing of a projection. Its potential good reduction would contradict total toric reduction at the place chosen for that Jacobian.
In particular the degeneration is simultaneous in $v=3,4$ because the local parameter $s-1$ and the five unramified branches at the node are common to the two calculations. Their unit factors need only split over a common finite extension. To quantify the last contradiction, if $J\sim B'\times C'$ and $B'$ is a positive-dimensional CM factor, then after that further extension
\[
 4=\operatorname{rk}_{\rm tor}J
 =\operatorname{rk}_{\rm tor}B'+\operatorname{rk}_{\rm tor}C'
 \le 0+(4-\dim B')<4 .
\]
Here $J$ is either genus-four Jacobian. The place is allowed to depend on the label.
\label{idx:en6}\end{proof}

Consider the rational group
\[
 B=\prod_{t:\ m_t+n_t>0}\Sp(V_t)\ \times\ \operatorname{Hg}(A)
\]
acting diagonally on like copies and trivially on the even cohomology
of single factors. The simultaneous Hodge circle lies in $B(\mathbb R)$,
even when it generates a smaller rational group.

\begin{lem}[Stability under the mirror and abelian groups]\label{geo:stable}
Let $Z$ be as in Theorem~\ref{VI:B} and let $B$ act as above. For all $0\le2c\le k\le2\dim Z$ the two subspaces
\[
 N^c H^k(Z,\Q),\qquad \widetilde N^c H^k(Z,\Q)
\]
are subrepresentations of $B$ in $H^k(Z,\Q)$. This assertion uses Theorem~\ref{VI:arith} at one prime and requires no equality between $B$ and the joint Hodge group.
\end{lem}
\begin{proof}\label{proof:loc9}\phantomsection\label{idx:st7}
Let $\mathcal N\subset H^k(Z)$ be a step of either filtration and let
\[
 \operatorname{Stab}(\mathcal N)=\{g\in\mathrm{GL}(H^k(Z)):\ \pi\circ g|_{\mathcal N}=0\},\qquad\pi\colon H^k(Z)\to H^k(Z)/\mathcal N,
\]
be its stabilizer, an algebraic group defined over $\Q$. The group $B$ acts on $H^k(Z)$ through the K\"unneth decomposition and the splittings $H^3(D_t)=V_t\oplus H^1(A_t)(-1)$, trivially on the even cohomology of the factors. We must show $B\subset\operatorname{Stab}(\mathcal N)$.

\smallskip\noindent\emph{Step 1. The mirror groups act independently of the abelian part.} Fix a prime $\ell$ and a number field $k_0$ over which the real multiplications and the geometric isogenies of Proposition~\ref{VI:C} are defined. Let $G$ be the identity component of the Zariski closure, over $\overline\Q_\ell$, of the image of $\operatorname{Gal}(\overline\Q/k_0)$ on
\[
 E=\bigoplus_tV_{t,\ell}\ \oplus\ H^1(A)_\ell\ \oplus\ \Q_\ell(-1),
\]
with Lie algebra $\mathfrak g$, and let $\pi_V\colon\mathfrak g\to\bigoplus_t\mathfrak{gl}(V_t)$ be the projection. After extension of scalars $H^1(A)_\ell$ is a direct sum of $G$-stable planes. Indeed $A$ is isogenous to a product of surfaces with multiplication by $E_0=\Q(\sqrt5)$, and each such surface has first Betti cohomology of dimension $4/[E_0:\Q]=2$ over $E_0$. After comparison and scalar extension the two embeddings of $E_0$ give two eigenplanes of $\sqrt5$. They are $G$-stable because the endomorphisms are defined over $k_0$. By Theorem~\ref{VI:arith},
\[
 \bigoplus_t\mathfrak{sp}(V_t)\subset\pi_V(\mathfrak g)\subset\bigoplus_t\big(\mathfrak{sp}(V_t)\oplus\overline\Q_\ell\big).
\]
Let $\mathfrak g=\mathfrak r\rtimes\mathfrak l$ be a Levi decomposition with $\mathfrak l=\bigoplus_a\mathfrak l_a$ a sum of simple ideals. The solvable ideal $\pi_V(\mathfrak r)$ is central in the reductive Lie algebra $\pi_V(\mathfrak g)$, so $\pi_V(\mathfrak l)=[\pi_V(\mathfrak g),\pi_V(\mathfrak g)]=\bigoplus_t\mathfrak{sp}(V_t)$. Each $\pi_V(\mathfrak l_a)$ is an ideal of this sum which is zero or simple, hence zero or one summand, and two distinct $\mathfrak l_a$ cannot map onto the same summand because they commute. Thus for each $t$ there is a unique simple ideal
\[
 \mathfrak s_t\subset\mathfrak l,\qquad\pi_V\colon\mathfrak s_t\xrightarrow{\ \sim\ }\mathfrak{sp}(V_t),\qquad\mathfrak s_t\ \text{acts by zero on }V_u\ (u\ne t).
\]
On a stable plane or on the Tate line $\mathfrak s_t$ acts through a homomorphism to $\mathfrak{gl}_2$ or $\mathfrak{gl}_1$, whose kernel is a nonzero ideal of a simple Lie algebra of dimension ten, hence all of $\mathfrak s_t$. Let $\Sigma$ be the block diagonal product of the corresponding symplectic groups in $\operatorname{GL}(E)$. We have just shown that $\operatorname{Lie}\Sigma\subset\mathfrak g$. In characteristic zero the closed subgroup $\Sigma\cap G$ is smooth and
\[
 \dim(\Sigma\cap G)
 =\dim(\operatorname{Lie}\Sigma\cap\mathfrak g)=\dim\Sigma .
\]
Connectedness of $\Sigma$ forces $\Sigma\cap G=\Sigma$. Therefore
\[
 \Sigma:=\prod_t\Sp(V_t)\ \subset\ G,\qquad\Sigma\ \text{acts trivially on }H^1(A)_\ell\ \text{and on }\Q_\ell(-1).
\]

\smallskip\noindent\emph{Step 2. $\mathcal N\otimes\Q_\ell$ is stable under $G$.} By definition, and by Deligne's theorem in the form \cite[Theorem~2.1]{BO} for $N^c$, the space $\mathcal N$ is a finite sum of images $\operatorname{im}(\gamma_{i*})$, where $\gamma_i$ is a proper pushforward or an algebraic correspondence from a smooth projective complex variety $Y_i$. Spread $Y_i$ and $\gamma_i$ over a smooth connected base $S_i$ of finite type over $\overline\Q$, with $Y_i$ smooth projective over $S_i$ and the cycles flat. The relative cycle class is a flat section, so $\gamma_{i*}$ is a morphism of local systems on $S_i$ with constant target $H^k(Z)$, and its image is the same at every point. Indeed parallel transport along a path $\lambda$ between complex points $s,s'$ gives
\[
 \gamma_{s',*}\circ T_\lambda=\gamma_{s,*},
 \qquad T_\lambda:H^*(Y_s)\xrightarrow{\sim}H^*(Y_{s'}).
\]
The target transport is the identity. This proves equality of the images, even for one specified correspondence. The same reasoning applies to images of kernels of commuting maps of local systems. At a point $s_i\in S_i(\overline\Q)$ the fibre and its cycles are defined over a number field $k_i\supset k_0$. By the comparison theorem $\operatorname{im}(\gamma_{i*})\otimes\Q_\ell$ is stable under $\operatorname{Gal}(\overline\Q/k_i)$. Hence $\mathcal N\otimes\Q_\ell$ is stable under an open subgroup of $\operatorname{Gal}(\overline\Q/k_0)$, and so under $G$, because a finite extension does not change the identity component of the Zariski closure. Here $k_0$ is enlarged so that bases of the algebraic even classes are defined over it. By the K\"unneth formula and Propositions~\ref{VI:G} and~\ref{VI:C}, $H^k(Z)_\ell$ is then a Galois-equivariant tensor construction on $E$, which is how $G$ acts on it.

\smallskip\noindent\emph{Step 3. $\prod_t\Sp(V_t)\subset\operatorname{Stab}(\mathcal N)$.} By Steps~1 and~2 the polynomial equations $\pi\circ g|_{\mathcal N}=0$, which have rational coefficients, vanish on $\Sigma(\overline\Q_\ell)$, acting on the mirror positions and trivially elsewhere. This is the group of $\overline\Q_\ell$-points of the rational algebraic group $\prod_t\Sp(V_t)$, so the equations vanish identically on it.

\smallskip\noindent\emph{Step 4. $\operatorname{Hg}(A)\subset\operatorname{Stab}(\mathcal N)$.} Both filtrations consist of rational sub-Hodge structures, so $\operatorname{Stab}(\mathcal N)(\mathbb R)$ contains the Hodge circle of $H^k(Z)$. Write it as $(s(z),h(z))$, where $s(z)\in\prod_t\Sp(V_t)(\mathbb R)$ acts on the mirror positions and $h(z)\in\operatorname{Hg}(A)(\mathbb R)$ on the abelian positions. By Step~3,
\[
 (s(z)^{-1},1)\cdot(s(z),h(z))=(1,h(z))\in\operatorname{Stab}(\mathcal N)(\mathbb R)\qquad(|z|=1).
\]
The intersection of $\operatorname{Stab}(\mathcal N)$ with the abelian factor is a rational algebraic subgroup containing the circle $h$, hence contains its rational algebraic envelope $\operatorname{Hg}(A)$. Together with Step~3 this gives $B\subset\operatorname{Stab}(\mathcal N)$. No joint Mumford--Tate conjecture is used, and the argument is unaffected by repeated copies of an irreducible constituent.
\label{idx:en7}\end{proof}

\subsection{The simultaneous Hodge group from the period orbit}

Here we specify the use of the preprint on periods. It is possible
to separate the Hodge group of the mirrors from that of the
abelian varieties without any assumption on isogenies among the
abelian factors. We give the argument for the full tensor category
by testing a single endomorphism of a weight-zero space.

\begin{prop}[Splitting off the mirror groups]\label{geo:period}
Take the nonzero rational labels occurring in $Z$, set
$V=\bigoplus_t V_t$ and $D=\prod_t\Sp(V_t)$, and use
Theorem~\ref{VI:arith} at $\ell=2$. Use also the period orbit
bound of \cite[Theorem~7.3 and \S8.1]{OAI} for $V$.
Then in the sense of rational algebraic envelopes of Hodge
circles,
\[
 \operatorname{Hg}(V)=D,\qquad
 \operatorname{Hg}\big(V\oplus H^1(A)\big)
            =D\times\operatorname{Hg}(A)=B .
\]
Only the first equality requires the period input. The implication
from the first to the second holds whenever the abelian part admits
the real multiplications of Proposition~\ref{VI:C}.
\end{prop}
\begin{proof}\label{proof:loc10}\phantomsection\label{idx:st101}
For the empty product all groups in the statement are trivial.
Otherwise $V$ is the third
cohomology of the disjoint union of the specified smooth projective
mirrors over $\Q$. In the terminology of \cite[\S8.1]{OAI}
this is a finite sum of cohomological systems at a number-field
point. Betti, de Rham and dyadic realizations are supplied by the
same smooth projective varieties. We use the full third cohomology
in each case, so no compatibility of a conjectural subobject or
of the Hodge projector constructed below is needed. Write $c:V_\C\to V_{\rm dR}\otimes\C$ for
Betti to de Rham comparison, using a rational Betti basis and an
algebraic de Rham basis. The cited period result gives a rational
group $G$ in these Betti coordinates whose base change to $\Q_2$
is connected algebraic monodromy. It gives the implication
\[
 f(c^{-1})=0 \quad\Longrightarrow\quad f(g c^{-1})=0
 \qquad (g\in G(\C),\quad f\in\overline\Q[X_{ij}]).
\]
In particular $D\subset G$. Indeed this inclusion holds over $\Q_2$
by Theorem~\ref{VI:arith}, since the Betti and dyadic cup forms
agree up to the marking of the target Tate line. Inclusion of the
rational groups follows by faithful scalar extension. We use the
orbit implication as an external input throughout this proof.

Let $J=\operatorname{Hg}(V)\subset D$. The inclusion follows from
preservation of each alternating form by the Hodge circle. Inside
$M=\operatorname{End}_\Q(V)$, the rational Lie algebra $\mathfrak j$
of $J$ is stable under the Hodge circle acting by conjugation.
Thus it is a sub-Hodge structure of weight zero. Polarizability of
$M$ gives a rational Hodge projector $p$ onto $\mathfrak j$ by
taking its polarization-orthogonal complement. Define
$T(V)=\operatorname{End}(M)$, again of weight zero, and write $T(c)$
for induced comparison. Then
\[
 T(c)p\in F^0 T(V_{\rm dR})_\C .
\]
The linear equations of this filtration step have algebraic
coefficients. The entries of $T(c)$ are rational expressions in
$c^{-1}$ with denominators powers of its determinant. Clear these
powers, use the orbit implication, and divide back, since the
translated matrix is invertible. We obtain
\[
        T(c)T(g^{-1})p\in F^0 T(V_{\rm dR})_\C\qquad(g\in D(\C)).
\]
For real $g$ this says that $T(g^{-1})p$ lies in the intersection
of $F^0$ and its complex conjugate in Betti coordinates. In weight
zero that intersection is precisely type $(0,0)$.

Write $h$ for the Hodge circle on $V$. It follows that $p$ is
fixed by every $g h(z)g^{-1}$ with $g\in D(\mathbb R)$ and $|z|=1$.
The Lie algebra of the Zariski closure of the generated subgroup
is invariant under $\operatorname{Ad}D(\mathbb R)$, hence is an
ideal of $\operatorname{Lie}(D_\mathbb R)$. The differential of $h$
has nonzero projection in every simple ideal, by the exponents
$3,1,-1,-3$ on every $V_t$. An ideal of a direct sum of simple
algebras is a sum of some of them, so this closure contains all
of the connected group $D_\mathbb R$. Thus $D$ fixes $p$, whence
$\mathfrak j=\operatorname{im}p$ is itself an ideal in
$\operatorname{Lie}D$. The same circle argument gives
$\mathfrak j=\operatorname{Lie}D$, and therefore $J=D$.

Finally the simultaneous group projects onto both $D$ and
$\operatorname{Hg}(A)$, by minimality of the rational envelope
and closedness of images of algebraic group morphisms. Over
$\C$ its action on $H^1(A)$ preserves the planes cut out on
each surface by the two embeddings of $\Q(\sqrt5)$. All the
isogeny projections and multiplication operators here are Hodge
maps. The argument of Step~1 of Lemma~\ref{geo:stable} applies
to this Lie algebra as well. Each mirror ideal of dimension ten
lifts to a simple ideal in a Levi subalgebra, whose map to every
$\mathfrak{gl}_2$ is zero. Consequently $D\times1$ lies in the
simultaneous group. Multiplying a lift of each abelian element by
the inverse of its first coordinate gives the other factor.
The equality descends from $\C$ to $\Q$. In particular an isogeny
between abelian factors at distinct labels imposes no relation
on the mirror factors.
\label{idx:en101}\end{proof}

\subsection{Computing the filtration down to its first unknown term}

Over $\C$ the simple groups on the abelian side are symplectic, and
the representations in $H^1$ are standard with multiplicities.
Indeed the non-CM simple factors have dimension at most two. The list in
Moonen--Zarhin, \S\S2.1--2.2
and Theorem~0.1 \cite{MZ}, gives $\Sp_2$, $\Sp_4$, two copies of $\Sp_2$ acting
on separate summands in the real multiplication case, or a single
$\Sp_2$ with repeated standard module in the quaternionic case. Distinct
simple isogeny classes give independent groups. Indeed, each pair has dimension at most four and no CM factor, so \cite[Theorem~0.1(iv)]{MZ} gives the full product for this pair. All the Lie algebras are semisimple. In a subdirect product of simple algebras an identification of any two simple factors in distinct coordinates would contradict the pairwise projections. Identifications within one coordinate are excluded by surjectivity to that coordinate. This proves independence for the full product.

The use of the centralizer description for a pair is justified by the absence of off-diagonal homomorphisms between nonisogenous simple varieties. The two central idempotents force a commuting symplectic transformation to preserve the two factors, so the centralizer is their product for a product polarization. Case (a) of \cite[Theorem~0.1]{MZ} requires a CM elliptic curve and a simple threefold. Cases (b)--(d) require a simple fourfold. None applies to the pair in question. Multiplicity of an isogeny factor does not create an independent Hodge circle. On repeated copies it is diagonal.
The formulas below require this symplectic description. They do not
extend formally to arbitrary collections of CM tori.

On a mirror group use highest weight $(a_t,b_t)$ in partition
coordinates $a_t\ge b_t\ge0$, so the two fundamental modules have weights
$(1,0)$ and $(1,1)$. On an abelian group indexed by $u$ use partition
$\lambda_u$. For an irreducible type $\rho$ of $B_{\C}$ occurring in
$H^k(Z,\C)$ put
\begin{equation}\label{geo:weights}
 w(\rho)=\sum_t(3a_t+b_t)+\sum_u|\lambda_u|,\qquad
 b(\rho)=\sum_t b_t,\qquad c(\rho)=\frac{k-w(\rho)}2 .
\end{equation}
Write $H_\rho$ for the full isotypic component in degree $k$, and
$L^cH^k$ for the sum of the $H_\rho$ with $c(\rho)\ge c$.
This sum is rational since the formula respects conjugation of the
abelian factors. Consider the support test
\begin{equation}\label{geo:test}
 K_t=\ker\left(\bigwedge\nolimits^2 V_t
              \xrightarrow{\ \cup\ }\Q(-3)\right)
       \ \subset\ N^1H^6(W_t^2).
\end{equation}
Here $\bigwedge^2$ is the ordinary alternating tensor subspace. In odd
degree its projector in $V_t\otimes V_t$ uses the \emph{plus} sign for
geometric interchange of the factors.

The Hodge types of $K_t$ are $(5,1),(4,2),(3,3),(2,4),(1,5)$, once each. Thus $K_t$ has Hodge coniveau one and $K_t(1)$ has Hodge coniveau zero. The complementary line is the algebraic inverse pairing. The quotient and its transpose identify the test with support of $\bigwedge^2 H^3(D_t)^H$, where the exterior square is taken \emph{after} invariants. A Gysin description initially allows a finite sum of sources of dimension five. We give a more precise criterion below.

For example, list the four first indices $3,2,1,0$ of $V_t$. Their unordered pair sums are $5,4,3,3,2,1$. The contraction has rank one on the two-dimensional middle term by nondegeneracy, giving the stated list. The inverse alternating tensor is algebraic because the diagonal minus the even projectors realizes the identity of $V_t$, and duality identifies it, up to sign, with this tensor. Its contraction is nonzero, so subtracting the projection onto its span is itself an algebraic operation.

\begin{thm}[Supports on mixed powers]\label{geo:levels}
Let $Z$ be as in Theorem~\ref{VI:B}. For each $0\le k\le2\dim Z$ and each irreducible type $\rho$ occurring in $H^k(Z,\C)$, the numbers of \eqref{geo:weights} satisfy $c(\rho)\ge b(\rho)\ge0$ and
\[
 H_\rho\subset\widetilde N^{\,c(\rho)-b(\rho)}H^k(Z,\C),
 \qquad H_\rho\cap N^{\,c(\rho)+1}H^k(Z,\C)=0 .
\]
For $0\le 2c\le k$, if either $k-2c\le3$ or $r_t=m_t+n_t\le1$ for every $t$, then
\[
 \widetilde N^c H^k(Z,\Q)=N^c H^k(Z,\Q)=L^c H^k(Z,\Q).
\]
For $\mathcal F=N$ or $\widetilde N$, let $I$ be any subset of
the repeated labels for which the test in \textup{(ii)} below holds.
Then the more precise bound is
\begin{equation}\label{geo:partial}
 H_\rho\subseteq
 \mathcal F^{\,c(\rho)-\sum_{t\notin I} b_t}H^k(Z,\C).
\end{equation}
For either filtration the following are equivalent for this fixed $Z$.
\begin{enumerate}[label=(\roman*)]
\item $\mathcal F^cH^k(Z,\Q)=L^cH^k(Z,\Q)$ for all $0\le2c\le k\le2\dim Z$.
\item $K_t\subset\mathcal F^1H^6(W_t^2,\Q)$ for every $t\in S$ with $r_t\ge2$.
\end{enumerate}
\end{thm}

\begin{proof}\label{proof:loc11}\phantomsection\label{idx:st8}
We first use only the geometric stability of Lemma~\ref{geo:stable}.
The Hodge circle on a mirror standard module has exponents $3,1,-1,-3$.
The highest exponent on $(a,b)$ is $3a+b$ by the dominant weight rule.
On an abelian standard module the positive exponents are all one and
the others are $-1$, giving $|\lambda|$. Exponents add in external
tensors. Thus the largest absolute Hodge difference $|p-q|$ in each
copy of $\rho$ is $w(\rho)$. Every nonzero $B_\C$-submodule of $H_\rho$
contains such an extreme vector. Coniveau $c$ forces $p,q\ge c$
by the pushforward description. Lemma~\ref{geo:stable} proves the upper
bound, even in the presence of multiplicities. For the equality statements one also needs to exclude diagonal subspaces across different types. Complete reducibility decomposes any stable subspace into its intersections with the full isotypic parts.

Explicitly, choose the dominant chamber with cocharacter $(3,1)$ for the mirror and $(1,\ldots,1)$ for an abelian factor. All other weights of an irreducible are obtained from the highest one by subtracting sums of positive roots. The cocharacters are nonnegative on these roots and the longest Weyl element negates the weights. This proves the maximum and minimum assertions. Since $p+q=k$, the smallest Hodge index is $(k-w(\rho))/2$, a nonnegative integer. In an isotypic component written as a simple module tensored with a multiplicity space, the circle acts trivially on the latter. Any nonzero choice of multiplicity space therefore contains both extreme indices.

For the lower bound fix a K\"unneth summand and split all degree-three
factors. Resolve the abelian multiplicities over $\C$. The projections
on standard copies and the maps between isomorphic copies lie in the
scalar extension of the algebra of abelian endomorphisms and homomorphisms
by the weight-one Hodge theorem. Thus the calculations of spans use
scalar extensions of algebraic correspondences, which suffices for
inclusions of rational subspaces. For $V_t$ use the quotient correspondence.

For a symplectic space $U$ the type $\lambda$ occurs in
$U^{\otimes|\lambda|}$ via the Cartan component of the product of exterior
powers indexed by its columns. Indeed the product of the highest vectors
$e_1\wedge\cdots\wedge e_j$ in the columns, in a symplectic basis with
the $e_i$ isotropic, is a nonzero highest vector. Fewer factors cannot
contain this weight by the weight list of $U$. The parity of the number
of factors is fixed by $-1$. Set $s=|\lambda|$. Every copy in
$U^{\otimes r}$ is the image of this fixed copy in $U^{\otimes s}$
under an intertwiner of the ambient tensor powers by complete reducibility.
The symplectic first fundamental theorem \cite{Weyl} expresses that intertwiner by
pairings of the $r+s$ positions. A contraction between input positions
kills the chosen copy, since it would map into length $s-2$. The remaining
maps permute the inputs and insert $(r-s)/2$ invariant pairs. Apply this
at each simple group.

More explicitly, choose a retraction of the short tensor power to the indicated Cartan copy and follow it by the chosen embedding into the longer tensor power. The resulting invariant after dualizing the input slots is a sum of pair diagrams. No assertion of linear independence is made, even in lengths exceeding the dimension. Each input--input evaluation vanishes on the copy by minimality of $s$. Thus each surviving term sends every input to one output, up to an overall scalar or sign, and fills the remaining outputs with inverse symplectic tensors. The empty partition uses $s=0$. The central element $-1$ acts by $(-1)^s$, so $r-s$ is even.

For a mirror position, writing $\pi_3^W$ for the diagonal of $W_t$ minus its even projectors, the inverse pairing is its class up to the sign from odd degree. In a pair of original positions the corresponding tensor is transported by $q^*\boxtimes q^*$. Its contraction on the invariant summand has the extra factor $125$ because
\[
 \langle q^*v,q^*v'\rangle_D
   =\langle v,q_*q^*v'\rangle_W=125\langle v,v'\rangle_W .
\]
The factor can be removed over $\Q$. For a mixed pair one applies $q^*$ only at the original position. Thus a mirror pair always uses an algebraic class of codimension three. An abelian pair is a divisor tensor transported
through two shifts by one, also giving codimension three on the product
of threefolds. The pair tensors are algebraic by the polarization and the
weight-one homomorphisms. Even single-factor terms are algebraic. The
unpaired abelian positions come from $H^1$ of curves with shift one, and
the unpaired mirror positions from $H^3(W_t)$ with no shift. Thus the
smooth projective source has dimension
\[
 3\sum_t(a_t+b_t)+\sum_u|\lambda_u|=w(\rho)+2b(\rho).
\]
Its middle cohomology maps with shift $c(\rho)-b(\rho)$, proving the
niveau bound. If $w(\rho)\le3$ then $b(\rho)=0$. The same holds in every
degree if there is at most one occurrence of each label.

To see that the shifts add to a nonnegative integer, let $e$ be the sum of half-degrees on the even positions, $P$ the total number of inserted pairs and $l=\sum_u|\lambda_u|$. Then
\[
 k=2e+6P+3\sum_t(a_t+b_t)+3l,\qquad
 c(\rho)-b(\rho)=e+3P+l.
\]
For an unpaired abelian position use a genus-four curve of Proposition~\ref{VI:C} and a projector or an isogeny on its Jacobian, with the degree-one identification supplied by the Abel map. Between chosen embeddings the maps on standard multiplicities are obtained after scalar extension from the Hodge commutant in weight one. Points and algebraic even classes have zero-dimensional sources. Taking products gives precisely the claimed smooth source dimension. It suffices to contain the images of the highest-weight copy under all these maps, since complete reducibility gives every copy in the tensor product by this procedure. All inclusions are checked after a faithful scalar extension. For a requested step $c$ with $k-2c\le3$, a type with $c(\rho)\ge c$ has $w(\rho)\le3$ and hence no column of height two in a mirror partition. Monotonicity gives its inclusion at step $c$. For at most one position of each label a mirror partition can only be zero or $(1,0)$.

For a mirror partition $(a_t,b_t)$ the chosen highest vector lies in
\[
 V_t^{\otimes(a_t-b_t)}\otimes K_t^{\otimes b_t},
\]
since $e_1,e_2$ span an isotropic plane. This space is invariant,
so it contains the entire Cartan copy. At each $t\in I$ use the
assumed inclusion on all $b_t$ alternating pairs. External products
then supply $\sum_{t\in I} b_t$ further steps. The surviving pairing
diagrams only permute positions and insert algebraic classes. In
particular no arbitrary Hodge retraction has to be realized by a
cycle. In the niveau calculation each replaced pair now has source
dimension four instead of six. The resulting source dimension is
\[
 w(\rho)+2b(\rho)-2\sum_{t\in I}b_t
    =k-2\left(c(\rho)-\sum_{t\notin I}b_t\right).
\]
For coniveau it suffices to take the product of the supports, then
use the indicated correspondences. This proves \eqref{geo:partial}.
Taking all repeated labels gives \textup{(ii)}$\Rightarrow$\textup{(i)},
because $b_t>0$ requires at least two occurrences.

For the reverse implication choose two positions of one repeated
label $t$. On a mirror position use $j_i=p_i=\mathrm{id}$, and on
an original position use $j_i=q^*$ and $p_i=q_*/125$. Insert the
unit class in every other position and retract by restriction at
chosen points there. This gives shift-zero algebraic maps
\[
 J:H^6(W_t^2)\longrightarrow H^6(Z),\qquad
 R:H^6(Z)\longrightarrow H^6(W_t^2),\qquad RJ=1 ,
\]
using $j_1\boxtimes j_2$ and $p_1\boxtimes p_2$ on the selected
positions. Indeed $p_i j_i=1$ by Proposition~\ref{VI:G} and
a point pulls back the unit to the unit. The type of $J(K_t)$
has $k=6$, $w=4$, $c=1$, so \textup{(i)} places it in
$\mathcal F^1H^6(Z)$. Applying $R$ proves \textup{(ii)} even
if both chosen positions are originals.

For example, on one label the purely mirror tensor of length $r=a+b+2j$ has the bounds
\[
 w=3a+b,\quad c=\frac{3r-3a-b}{2}=b+3j,\quad
 \widetilde N^{3j}\supset H_{(a,b)},\qquad
 N^{b+3j+1}\cap H_{(a,b)}=0
\]
inside this tensor. The $j$ inserted diagonals give the $3j$ unconditional steps. Each of the $b$ columns of length two contributes precisely one further step under the relevant support test. For $a=b=1$, $j=0$ one recovers the first missing step, on a five-dimensional representation in degree six. This also distinguishes the dimension of the representation from the dimension four required of a source for the niveau version.
\label{idx:en8}\end{proof}

\begin{cor}[Generalized Hodge conjecture]\label{geo:ghc}
For $Z$ as in Theorem~\ref{VI:B}, suppose the Hodge group on the direct sum of the distinct mirror factors and $H^1(A)$ equals $B$. This equality holds under the inputs of Proposition~\ref{geo:period}. Then
\[
 M^cH^k(Z,\Q)=L^cH^k(Z,\Q)\quad(0\le2c\le k\le2\dim Z).
\]
In particular $N^c=M^c$ whenever $k-2c\le3$ and in every degree if each label occurs at most once. For the fixed product $Z$, equality $N^c=M^c$ for all $k,c$ holds if and only if \eqref{geo:test} holds at each repeated label. For the collection of all powers of a fixed list with the stated group equality, one must and need only impose this test at every label.
\end{cor}
\begin{proof}\label{proof:loc12}\phantomsection\label{idx:st9}
A rational subspace of a pure Hodge structure is a Hodge
substructure precisely when its real extension is preserved by
the Hodge circle. Its stabilizer is a rational closed subgroup.
Under the stated equality of groups this condition is therefore
equivalent to $B$-stability. In particular the argument of
Theorem~\ref{geo:levels} applies with this stability even without
arithmetic monodromy. The extreme weights computed there and
complete reducibility give
\[
 N^cH^k(Z,\Q)\otimes\C\ \subseteq\
 M^cH^k(Z,\Q)\otimes\C
  =\bigoplus_{w(\rho)\le k-2c} H_\rho
  = L^cH^k(Z,\Q)\otimes\C .
\]
The first inclusion is the Hodge-type bound for Gysin images.
For the equalities, the sum on the right descends because Galois
conjugation permutes the abelian indices without changing the sum
of partition sizes. Conversely a stable subspace meeting a type
with larger $w(\rho)$ would contain a vector with a Hodge index
below $c$. This is exactly where the group hypothesis is used.
Theorem~\ref{geo:levels} now gives the stated ranges and the
sufficient condition. For the abelian case compare
\cite[Theorem~3.7]{VialA}.

Necessity can be checked on $Z$ itself, with no group assumption.
The maps $J,R$ in the preceding proof are Hodge maps and $K_t$
has both indices at least one. Hence
\[
 J(K_t)\subseteq M^1H^6(Z),\qquad
 M^1H^6(Z)=N^1H^6(Z)\ \Longrightarrow\
 K_t=RJ(K_t)\subseteq N^1H^6(W_t^2).
\]
Even the equality in this single degree and step suffices for
necessity. This avoids assuming the conjecture separately for a
square absent from the list of geometric factors.
For the last assertion, changing the number of copies of an already present summand does not change the image of the Hodge circle on that summand. Omitting a summand takes a projection of the joint Hodge group, since the image of the smallest rational algebraic group containing the circle is the corresponding smallest group on the quotient. Hence the hypothesis for the full list suffices for each subproduct. Conversely the collection of powers contains $W_t^2$ for each label, where $(k,c)=(6,1)$ gives the required test.
\label{idx:en9}\end{proof}

\begin{prop}[What a support must look like]\label{geo:singular}
Fix $t\in\Q\setminus\{0,1\}$, put $X=D_t^2$ and identify $K_t$ with its image under $q^*\boxtimes q^*$. Write $P_K$ for the orthogonal projector to this summand of $H^6(X,\Q)$. Then \eqref{geo:test} holds if and only if there are an irreducible divisor $Y\subset X$ of bidegree $(a,b)$ with $a,b>0$ and a projective resolution $g:\widetilde Y\to Y\hookrightarrow X$ such that
\[
 P_Kg_*:H^4(\widetilde Y,\Q)\longrightarrow K_t(1)
 \quad\text{is nonzero}.
\]
Whenever this condition holds the map is surjective, $Y$ is singular, and a normal $Y$ cannot have rational singularities. The following further restrictions hold.
\begin{enumerate}[label=(\roman*)]
\item On every projective resolution that is an isomorphism over $Y_{\rm reg}$ and has simple normal crossings boundary, some boundary component $E$ satisfies $H^0(E,\Omega_E^4)\ne0$ and admits no dominant rational map from a product of smooth projective varieties of dimension at most three each, with arbitrary total dimension. In particular $E$ is not uniruled. If $\operatorname{Hg}(V_t)=\Sp(V_t)$, one can choose such an $E$ with a Hodge embedding $K_t(1)\hookrightarrow H^4(E,\Q)$. Its fourth cohomology cannot then be of abelian type.
\item Suppose the only singularities are isolated ordinary multiple points $P_i$ of multiplicities $m_i$, so their projectivized tangent cones are smooth. Put $r_i=\max(0,m_i-5)$ and $\mathcal J=\bigcap_i\mathfrak m_{P_i}^{r_i}$ on $X$. The jet evaluation
\[
 H^0(X,\mathcal O_X(a,b))\longrightarrow
 H^0(X,(\mathcal O_X/\mathcal J)(a,b))
\]
is not surjective and $\sum_i r_i\ge\min(a,b)+2$. Thus nodes alone cannot suffice, and a single ordinary multiple point would require $m_1\ge\min(a,b)+7$.
\end{enumerate}

More explicitly, set $F_t=\sum x_i^5-5t\prod x_i$, $m=\prod x_i$ and $\Omega=\sum_{i=0}^4(-1)^i x_i\,dx_0\wedge\cdots\wedge\widehat{dx_i}\wedge\cdots\wedge dx_4$. Define
\[
 \eta_t=\operatorname{Res}_{D_t}\frac{\Omega}{F_t},\qquad
 \xi_t=\left(\operatorname{Res}_{D_t}\frac{m\Omega}{F_t^2}\right)^{2,1},
 \qquad
 \alpha_t=\eta_t\boxtimes\xi_t-\xi_t\boxtimes\eta_t .
\]
The nonzero projected image condition for such a resolution is equivalent to the existence of $\omega\in H^0(\widetilde Y,\Omega^4_{\widetilde Y})$ with
\[
 \int_{\widetilde Y} g^*\alpha_t\wedge\overline\omega\ne0.
\]
The integral denotes evaluation of the cup product on the fundamental class.
\end{prop}
\begin{proof}\label{proof:loc13}\phantomsection\label{idx:st10}
\emph{Reduction to one divisorial image.}
Transport $K_t$ to $D_t^2$ by the quotient. Let $\pi_V$ denote the middle K\"unneth projector followed by the group average. Write $s_{12}$ for geometric interchange and let $\kappa:V_t\otimes V_t\to\Q(-3)$ be cup contraction. Choose an inverse tensor $\vartheta\in V_t\otimes V_t$ associated to the alternating pairing, with the Tate factor suppressed. On the image of $\pi_V\boxtimes\pi_V$ the projector in question is
\[
 x\longmapsto y-\frac{\kappa(y)}{\kappa(\vartheta)}\vartheta,
 \qquad y=\tfrac12(1+s_{12}^*)x .
\]
Here $s_{12}^*$ acts by the negative of ordinary transposition, and $\kappa(\vartheta)=\pm4$. The inverse tensor comes from the projected diagonal, so this endomorphism, extended by zero on the complementary summands, is algebraic. The image is the irreducible rank-five $\Sp(V_t)$-representation of partition $(1,1)$.

Write $P_K$ for this projector. Since it preserves coniveau, any nonzero projected Gysin image gives $0\ne P_KN^1\subset K_t\cap N^1$. Conversely the pushforward description of coniveau supplies a smooth projective fivefold with nonzero projected image if \eqref{geo:test} holds. Its image cannot have codimension at least two. Indeed $K_t\cap N^2$ is stable by Lemma~\ref{geo:stable}, and cannot be the whole irreducible module because $K_t^{5,1}\ne0$ whereas $N^2$ has both indices at least two.

For the first implication it suffices that the \emph{full} $N^1$ is stable. The algebraic projector maps it into itself, so a nonzero projected class puts a nonzero vector in $N^1\cap K_t$, and this intersection is invariant. Conversely choose a connected component of a source with nonzero projection. If the image is a divisor, the rational lift to its resolution exists over its generic point. In detail, for the dominant map $u:T\to Y$ from that fivefold,
resolve the rational lift by $\pi:T'\to T$ and $v:T'\to\widetilde Y$.
Writing $i:Y\hookrightarrow X$ for inclusion, one has
\[
 (iu)_*=(iu)_*\pi_*\pi^*=g_*v_*\pi^*
 \quad\text{on }H^4(T,\Q).
\]
Thus a nonzero projected class reaches the chosen resolution.
Further, nonvanishing is independent of which projective resolution is used. Indeed let $g_1,g_2$ be two choices, with a common smooth resolution $h_i:Y'\to\widetilde Y_i$ of their birational graph. Then $g_1h_1=g_2h_2$ and $h_{i*}h_i^*=1$ by the projection formula and generic degree one. Consequently
\[
 P_Kg_{1*}H^4(\widetilde Y_1)
 =P_K(g_1h_1)_*H^4(Y')
 =P_K(g_2h_2)_*H^4(Y')
 =P_Kg_{2*}H^4(\widetilde Y_2).
\]
This justifies applying the boundary obstruction on any chosen log resolution. If for example the divisor projects to a proper $B_1\subset D_t$ in the first factor, the class restricts to zero on $(D_t\setminus B_1)\times D_t$. The $(3,3)$ K\"unneth component then belongs to $N^1H^3(D_t)\otimes H^3(D_t)$ by linear algebra over $\Q$. The one-position bound of Theorem~\ref{geo:levels} kills its projection to $V_t$ in that factor.

\smallskip
\noindent\emph{Locating the top form on the boundary.}
Set $X=D_t^2$. Weak Lefschetz and K\"unneth give $H^2(X,\Z)=\Z h_1\oplus\Z h_2$ for the two hyperplane classes. Since $H^1(X,\mathcal O_X)=H^2(X,\mathcal O_X)=0$, the exponential sequence gives the same description of $\operatorname{Pic}(X)$. A divisor dominating both factors cuts a nonempty effective divisor on either generic fibre. Thus both coefficients are positive, so $Y$ is ample. The smooth affine sixfold $U'=X\setminus Y$ has $H^j(U')=0$ for $j>6$ by affine Lefschetz. Poincar\'e duality and localization give
\[
 0=H_c^4(U')\longrightarrow H^4(X)
 \xrightarrow{\sim} H^4(Y)\longrightarrow H_c^5(U')=0 .
\]
The middle groups have pure type $(2,2)$ by K\"unneth. On the other hand the single projected Gysin map
\[
 b=P_K g_*:H^4(\widetilde Y)\longrightarrow K_t(1)
\]
is surjective as soon as it is nonzero. Indeed spread this particular morphism as in Lemma~\ref{geo:stable}. Its image in the constant target is stable under connected arithmetic monodromy after comparison, hence fills the irreducible target. Since $b$ is a Hodge morphism, $K_t^{5,1}$ requires a preimage of type $(4,0)$. This already excludes smooth $Y$.

Let $U=Y_{\rm reg}$ and $E'=\widetilde Y\setminus U$ on a resolution as in the statement. The compact-support sequences are compatible with proper pullback and the identity on $U$. In particular
\[
 H_c^4(U)\longrightarrow H^4(\widetilde Y)
 \xrightarrow{\mathrm{res}} H^4(E')
\]
is exact and its first arrow factors through $H^4(Y)$. Its image has only type $(2,2)$. The map to $\operatorname{Gr}_4^W H^4(E')$ is therefore injective on $(4,0)$ by strictness. For $E'=\bigcup E_i$ simple normal crossings write $E^{[r]}$ for the disjoint union of $(r+1)$-fold intersections. The alternating restriction spectral sequence \cite[\S8]{Deligne} has
\[
 E_1^{r,s}=H^s(E^{[r]})\ \Longrightarrow\ H^{r+s}(E').
\]
Every term is pure of weight $s$. On the diagonal $r+s=4$ only $r=0$ can give weight four, and there is no incoming differential at $(0,4)$. This gives injections
\[
 H^{4,0}(\widetilde Y)\hookrightarrow
 \big(\operatorname{Gr}_4^W H^4(E')\big)^{4,0}
 \hookrightarrow \bigoplus_i H^0(E_i,\Omega^4_{E_i}).
\]
A component with a top form cannot be uniruled. Otherwise cutting down a covering family and resolving its parameter space gives a generically finite dominant rational map $\PP^1\times B\dashrightarrow E_i$ with $B$ a smooth projective threefold. Pullback preserves nonvanishing at the generic point in characteristic zero and extends over codimension two by local freeness, since the map is defined in codimension one. Yet
\[
 H^0(\PP^1\times B,\Omega^4)
 =H^0(\PP^1,\Omega^1)\otimes H^0(B,\Omega^3)=0 .
\]

\emph{A fourfold carrying the five-dimensional structure.}
Suppose now that $\operatorname{Hg}(V_t)=\Sp(V_t)$. Put $L=K_t(1)$, a simple Hodge structure of weight four with first Hodge indices $4,3,2,1,0$ each once. Indeed the exterior square has two middle lines and contraction removes one. Semisimplicity of polarizable rational Hodge structures splits the projected Gysin surjection and embeds $L$ into $H^4(\widetilde Y)$. The above restriction to the sum of the component groups is injective on this copy, since it is nonzero on the $(4,0)$ line and has Hodge kernel. At least one projection gives an injection $L\hookrightarrow H^4(E)$.

Here is why this condition rules out more than uniruledness. The derived Lie algebra of the Hodge group of $L$ is $\mathfrak{so}_5$. The symplectic action on the primitive alternating square preserves its symmetric form, and its differential is injective by simplicity and nontriviality. Both Lie algebras have dimension ten. The Lie algebra $\bigwedge^2L(4)$ has a nonzero Hodge component of type $(3,-3)$ from the indices $4,3$. On the other hand the Lie algebra of the Hodge group of the first cohomology of an abelian variety lies in its endomorphisms, of types $(j,-j)$ with $|j|\le1$. If $L$ belonged to the tensor category generated by such first cohomologies and Tate structures, the former Lie algebra would be a quotient of the latter, compatibly with Hodge types. Indeed the Hodge group on the generated object is the image of the group on the generators by the minimality of the rational group containing the Hodge circle. This excludes abelian type.

Suppose a product $P$ as in the statement dominates $E$. The transpose graph induces a Hodge map $H^4(E)\to H^4(P)$, nonzero on $L$ since it pulls back the top form nontrivially. To see this resolve the graph and use that pullback along a birational morphism of smooth projective varieties is an isomorphism on holomorphic forms, with pushforward its inverse. By simplicity $L$ injects and some K\"unneth projection remains injective. The pullback of a nonzero top form remains nonzero also when the total dimension of the source is greater than four, by separability of the function field extension. A surviving K\"unneth projection of the form has positive degrees at most three summing to four, after dropping degree-zero terms. If a degree is three the others sum to one. Otherwise the degrees can be grouped into two pairs of total degree two, allowing a singleton of degree two. Thus one obtains $H^2\otimes H^2$ or $H^3\otimes H^1$ on two groups of factors. The weights refer to cohomological degrees and do not require that the grouped varieties have those dimensions. The first possibility fails by the same Lie argument, since endomorphisms of both degree-two factors have $|j|\le2$.

For the second possibility put $U=H^3$, $W=H^1$ for the two factors and let $\mathfrak g$ be the Lie algebra of their joint Hodge group. It is reductive by polarizability. Its action on $L\subset U\otimes W$ surjects onto $\mathfrak{so}_5$. In the derived algebra the ideal complementary to the kernel is a simple ideal $\mathfrak s$ mapping isomorphically onto $\mathfrak{so}_5$. In fact the kernel is a sum of simple ideals and its Killing orthogonal complement is stable under the Hodge circle. The projection of $\mathfrak s$ to $\operatorname{End}(W)$ vanishes, since it kills the type $(3,-3)$ and $\mathfrak s$ is simple. Hence a nonzero $\mathfrak s$-map $L\to U$ exists by contracting with a linear functional on $W$. The space
\[
 B'=\operatorname{Hom}_{\mathfrak s}(L,U)
\]
is a Hodge substructure of $\operatorname{Hom}(L,U)$, because the Hodge circle normalizes $\mathfrak s$. Evaluation $L\otimes B'\to U$ is injective by absolute irreducibility of the standard $\mathfrak{so}_5$-module and complete reducibility. Indeed over $\C$ it identifies the source with the sum of the copies of that module. For any nonzero type $(a,b)$ in $B'$, the first indices in this tensor include $a$ and $a+4$. They cannot both belong to $[0,3]$. This contradiction proves the assertion. This part of the argument uses Hodge fullness on one mirror, independently of any fullness for the abelian factors.

\emph{Removing Hodge fullness from the exclusion of products.}
At a rational parameter the non-domination assertion survives without Hodge fullness. The argument is useful because it makes no absolute Hodge assertion about a splitting of the Gysin map. Suppose that each boundary component with a top form is dominated by a product of factors of dimensions at most three, with arbitrary total dimension. Let $a$ be the direct sum of the restrictions from $H^4(\widetilde Y)$ to these components followed by graph pullback to the products. Project each target onto the sum of all K\"unneth terms carrying the pulled-back holomorphic four-forms, grouping the positive degrees of each term into $2+2$ or $3+1$ as above. The K\"unneth projections here need only be maps of realizations. By the boundary argument $a$ is injective on $H^{4,0}(\widetilde Y)$. Write $b:H^4(\widetilde Y)\to K_t(1)$ for the projected Gysin map. It is surjective by the individual-image argument above.

Spread the smooth sources and targets, the restriction maps and graph cycles as in Lemma~\ref{geo:stable}. Both maps are morphisms of local systems, so the image of $b$ and the subspace $b(\ker a)$ in the constant target are unchanged under specialization to a number-field point. In particular, after comparison $b(\ker a)$ is stable under connected monodromy. Since $a$ is injective on the top forms, $b(\ker a)$ has no $(4,0)$ component on the original complex fibre. It is therefore proper. Theorem~\ref{VI:arith} forces $b(\ker a)=0$. The factorization
\[
 H^4(\widetilde Y)\xrightarrow{\ a\ }\operatorname{im}a
 \xrightarrow{\ \bar b\ } K_t(1),\qquad \bar b(a x)=b(x)
\]
is therefore well defined, with $\bar b$ surjective. On the specialized fibre the $\ell$-adic $K_t(1)$ is a subquotient of the stated sum of tensor products. This factorization only uses linear maps of realizations.

For precision, replace each individual $\ell$-adic cohomology factor by its semisimplification over the common number field. Tensoring composition series shows that no simple constituent of their products is lost. Take the joint algebraic monodromy of these semisimplifications and $K_t(1)$, passing to a finite extension for connectedness. It is reductive since the direct sum is faithful and semisimple. The new connected group still acts absolutely irreducibly on $K_t(1)$ by Theorem~\ref{VI:arith}. The occurrence as a subquotient is now an embedding into one of the indicated tensor products by complete reducibility and projection. One can restrict further to the connected image on that single product's two factors and $K_t(1)$.

Over $\C_\ell$ use the Hodge--Tate cocharacter at a place over $\ell$, as in Kret--Shin \cite[\S1, p.~17]{KS}. In the convention where $\Q_\ell(-1)$ has weight one, the weights on degree $i$ lie in $[0,i]$ by smooth proper comparison. These weights persist with multiplicities on semisimplification because Hodge--Tate representations are closed under subquotients and their graded dimensions are additive. The cocharacter belongs to the joint group because the Hodge--Tate grading respects tensor products, duals and invariant subspaces, in particular a defining line in a tensor construction. On $K_t(1)$ it has weights $0,1,2,3,4$ and the derived algebra acts as $\mathfrak{so}_5$. On this Lie algebra conjugation has a weight three, by the same exterior-square computation as above. Thus it cannot be a quotient of the joint Lie algebra acting faithfully on the two degree-two factors, whose adjoint weights lie in $[-2,2]$. Faithfulness on the two factors follows because the third representation embeds in their tensor product. In the $3+1$ case the simple ideal mapping onto $\mathfrak{so}_5$ again acts trivially on degree one. The evaluation argument over $\C_\ell$ now embeds $K_t(1)$ tensored with a nonzero graded multiplicity space in degree three, contradicting the range $[0,3]$. This rules out the assumed dominations simultaneously. It does not identify an individual Hodge summand on the complex boundary without Hodge fullness.

\emph{A coherent obstruction.} Let $f:\widetilde Y\to Y$ be the resolution with target the divisor, and write its bidegree as $(a,b)$, $a,b>0$. For $e>0$ the sequence
\[
 0\to\mathcal O_{\PP^4}(-e-5)\to\mathcal O_{\PP^4}(-e)
     \to\mathcal O_{D_t}(-e)\to0
\]
and the cohomology of projective space give $H^j(D_t,\mathcal O(-e))=0$ for $j<3$. Thus $H^5(D_t^2,\mathcal O(-a,-b))=0$ by K\"unneth. Also $H^4(D_t^2,\mathcal O)=0$, since the only nonzero degrees for $\mathcal O_{D_t}$ are $0,3$. Apply the divisor sequence to obtain
\[
 H^4(D_t^2,\mathcal O)\longrightarrow H^4(Y,\mathcal O_Y)
 \longrightarrow H^5(D_t^2,\mathcal O(-a,-b)),\qquad H^4(Y,\mathcal O_Y)=0 .
\]
If $Y$ is normal, $f_*\mathcal O_{\widetilde Y}=\mathcal O_Y$. The Leray spectral sequence and the already proved $H^{4,0}(\widetilde Y)\ne0$ give
\[
 0<h^4(\widetilde Y,\mathcal O_{\widetilde Y})
 \le\sum_{j=1}^4 h^{4-j}\!\left(Y,R^jf_*\mathcal O_{\widetilde Y}\right).
\]
For rational singularities every term on the right vanishes by definition. For isolated singularities the divisor is normal by Serre's criterion, being a hypersurface regular in codimension one. The higher direct images are then supported at finitely many points, so $H^0(Y,R^4f_*\mathcal O_{\widetilde Y})$ must be nonzero.

\smallskip
\noindent\emph{An interpolation obstruction for ordinary multiple points.}
Suppose the singular points are isolated and ordinary. Blow up their reduced union in $X$ by $\rho:\widehat X\to X$ and write $F_i\simeq\PP^5$ for the exceptional divisors. This resolves $Y$. In local blowup coordinates $z=u(1,w_2,\ldots,w_6)$ the strict transform has equation $f_{m_i}(1,w)+u(\cdots)=0$, where $f_{m_i}$ is the first homogeneous part of a local equation of $Y$. Smoothness of the projective tangent cone gives transversality to $F_i$ on every chart. Thus $E_i=F_i\cap\widetilde Y$ is a smooth hypersurface of degree $m_i$ with
\[
 K_{E_i}=\mathcal O_{E_i}(m_i-6).
\]
In particular ordinary double points alone are excluded by the boundary calculation. To retain the conditions imposed by the positions of the singular points, use $K_X=0$ and the blowup formula
\[
 K_{\widehat X}+\widetilde Y
 \ \sim\ \rho^*Y+\sum_i(5-m_i)F_i .
\]
The coefficient five in the canonical class is also the order of the Jacobian of the displayed coordinate substitution.

We record the relevant direct images. For $L=\mathcal O_{\widehat X}(\sum_i(5-m_i)F_i)$ one has
\[
 \rho_*L=\mathcal J,\qquad R^q\rho_*L=0\quad(q>0).
\]
This is local near the distinct centres. At a single point with exceptional divisor $F$, the ordinary functions with order at least $r$ form $\rho_*\mathcal O(-rF)=\mathfrak m^r$ for $r\ge0$, as seen in the same coordinates and by normality of $X$. The higher direct images vanish first for $r\gg0$ by relative Serre vanishing, since $-F$ is relatively ample. Descend to $r=0$ by
\[
 0\to\mathcal O(-(r+1)F)\to\mathcal O(-rF)
 \to\mathcal O_{\PP^5}(r)\to0 .
\]
For positive coefficients $1\le k\le5$ the quotient of $\mathcal O(kF)$ by $\mathcal O((k-1)F)$ is $\mathcal O_{\PP^5}(-k)$ and has zero cohomology in every degree. This proves the direct image formulas including the case of coefficient zero.

In particular $H^j(\widehat X,\mathcal O)=H^j(X,\mathcal O)=0$ for $j=4,5$. The divisor sequence on $\widehat X$, Serre duality in dimension six and the projection formula now give
\[
 \begin{aligned}
 0<h^4(\widetilde Y,\mathcal O_{\widetilde Y})
 &=h^5(\widehat X,\mathcal O_{\widehat X}(-\widetilde Y))\\
 &=h^1(\widehat X,\mathcal O_{\widehat X}(K_{\widehat X}+\widetilde Y))\\
 &=h^1(X,\mathcal J(a,b)).
 \end{aligned}
\]
Write $\operatorname{ev}$ for the jet evaluation of the statement. Since $K_X$ is trivial and $\mathcal O_X(a,b)$ is ample, Kodaira vanishing gives $H^1(X,\mathcal O_X(a,b))=0$. In the exact sequence of $\mathcal J(a,b)$ the connecting map therefore identifies $\operatorname{coker}(\operatorname{ev})$ with $H^1(X,\mathcal J(a,b))$. Consequently
\[
 h^4(\widetilde Y,\mathcal O_{\widetilde Y})
   =\sum_i\binom{r_i+5}{6}-\operatorname{rank}(\operatorname{ev}).
\]
Indeed the summands count monomials of degree less than $r_i$ in six regular parameters at distinct points. Sections on $X$ are represented by bihomogeneous polynomials modulo the two quintic equations, since restriction from $\PP^4$ onto the hypersurface is surjective in each degree and K\"unneth applies. Thus one can calculate the rank by truncating these polynomials at the given points.

For the numerical bound put $d=\min(a,b)$, $R=\sum_i r_i$. Suppose $d\ge R-1$. At each point $P_i$ with $r_i>0$, sections of $\mathcal O_X(r_i-1,r_i-1)$ realize arbitrary jets modulo $\mathfrak m_{P_i}^{r_i}$. Indeed $\mathcal O_X(1,1)$ embeds $X$ by Segre and affine linear coordinates in this embedding generate the maximal ideal after centering. Multiply these sections by
\[
 \prod_{j\ne i}L_{ij}^{r_j},
\]
where each $L_{ij}$ is a Segre hyperplane vanishing at $P_j$ but nonzero at $P_i$. The product is a unit for the $i$-th jet and kills all other jets. The remaining bidegree $(a-R+1,b-R+1)$ is nonnegative in both entries and has a section nonzero at $P_i$. Multiplication by these local units is invertible on the jet space. Summing the resulting sections over $i$ realizes every target vector, a contradiction. Therefore $R\ge d+2$. The inequality is necessary even when no independent condition count for the singularities is available.

\smallskip
\noindent\emph{An explicit test using one Hodge line.} In the Griffiths residue description \cite{Griffiths} the degree-five polynomial $m$ survives in the Jacobian ring. Indeed a degree-five element of the Jacobian ideal is a linear combination of
\[
 x_j(x_i^4-t\textstyle\prod_{k\ne i}x_k).
\]
Only the five terms with $i=j$ can contribute $m$. Each of their monomials $x_i^5$ occurs nowhere else, so all five coefficients would have to vanish in an expression for $m$. Both displayed residues are $H$-invariant since $H$ fixes $m$, $F_t$ and $\Omega$. They span respectively the $(3,0)$ and $(2,1)$ lines of $V_t$ inside $H^3(D_t)$ by their nonzero graded residues and the Hodge numbers of the invariant part. In particular $\alpha_t$ spans $K_t^{5,1}$, as the cup contraction vanishes on that bidegree.

The pairing on $H^6(D_t^2)$ restricts nondegenerately to $K_t$. Indeed averaging is self-adjoint for the pairing, the geometric interchange is an isometry, and in the alternating square the inverse pairing spans a nondegenerate line with orthogonal complement the kernel of contraction. To see the last assertion choose a symplectic basis. The inverse tensor is, up to sign, $\sum_{i=1}^2(e_i\otimes f_i-f_i\otimes e_i)$, whose contraction is $\pm4$, and pairing with it is contraction up to a nonzero scalar. Thus the projector used above can be taken orthogonal. If its projected Gysin image is nonzero it is all of $K_t$, so in particular it hits the $(1,5)$ line from $H^{0,4}(\widetilde Y)$. This line pairs perfectly with $K_t^{5,1}$ by Hodge type and nondegeneracy. Conversely any nonzero pairing detects the projection. The projection formula identifies the pairing with
\[
 \int_{D_t^2}\alpha_t\smile g_*\overline\omega
 =\int_{\widetilde Y}g^*\alpha_t\smile\overline\omega .
\]
All classes in $H^{0,4}(\widetilde Y)$ arise as the indicated complex conjugates. This proves the equivalence without replacing nonvanishing of the pairing by mere existence of a holomorphic form.
\label{idx:en10}\end{proof}

\begin{rem}\label{VI:remark56}
In the single mirror tensor power of length $a+b+2j$ the predicted coniveau for the weight $(a,b)$ is $b+3j$, since $(3(a+b+2j)-3a-b)/2=b+3j$. Even a positive solution of the support problem provides no inverse algebraic correspondence through four curves. In fact, when the Hodge group on $V_t$ is $\Sp_4$, the representation on $K_t(1)$ has finite kernel. Its adjoint Lie algebra contains a Hodge cocharacter weight of absolute value three, from the root twice the largest standard weight. Equivalently the Lie algebra is $\operatorname{Sym}^2V_t(3)$ with a $(3,-3)$ line. A tensor category generated by abelian varieties has adjoint Hodge types only $(1,-1),(0,0),(-1,1)$, since the Lie algebra embeds in endomorphisms of weight-one structures, and quotients retain that bound. The Fermat mechanism therefore cannot account for this module.
\end{rem}

\subsection{Obstruction from the universal family of sections}\label{geo:linear}

We now rule out an entire range of bidegrees. Even when the
original divisor has very bad singularities at the base locus
of its coefficients, resolving the coefficient map can leave
a family with canonical singularities. The useful vanishing
then takes place on a universal incidence variety.

\begin{prop}[Resolving the coefficient map]\label{geo:coeff}
Let $t\in\C$, $t^5\ne1$. Write $D=D_t$ and let
$Y\subset D\times D$ be an irreducible divisor of bidegree
$(a,b)$, $a,b>0$. Put $P_a=|\mathcal O_D(a)|$. Write the
equation of $Y$ in a basis $s_i$ of $H^0(D,\mathcal O_D(a))$
as $\sum_i s_i(x)c_i(y)=0$. Resolve its coefficient map
\[
 D\dashrightarrow P_a,\qquad y\longmapsto [c_i(y)],
 \qquad r:R\longrightarrow D,\qquad f:R\longrightarrow P_a
\]
on a smooth projective threefold $R$, where $r$ is birational
and $f$ is the resulting morphism. Let $Y_R\subset D\times R$
be the pullback of the universal incidence divisor. If $Y_R$
is normal with canonical singularities, then every resolution
$g:\widetilde Y\to Y\hookrightarrow D^2$ satisfies
\[
 g^*(\xi\boxtimes\eta)=0\quad\text{in }H^1(\widetilde Y,\omega_{\widetilde Y})
 \qquad\big(\xi\in H^1(D,\Omega_D^2),\ \eta\in H^0(D,\omega_D)\big).
\]
For $t\in\Q\setminus\{0,1\}$, using Theorem~\ref{VI:arith} at one
prime, it follows that $P_K g_*H^4(\widetilde Y,\Q)=0$.
Interchanging factors gives the corresponding statements with
$\eta\boxtimes\xi$ in the first conclusion.
\end{prop}
\begin{proof}\label{proof:loc14}\phantomsection\label{idx:st102}
The coefficient map is nonconstant. Otherwise the equation
factors into sections pulled back from the two factors, contrary
to irreducibility. A fixed divisorial component of the coefficients
is excluded for the same reason. The universal family is flat,
since its sections are nonzero on every fibre of the ambient
product and cut effective Cartier divisors. Thus $Y_R$ is a
hypersurface with every fibre of dimension two and has no vertical
components. Over the dense locus where $r$ is an isomorphism
and the coefficient map is defined we recover $Y$. In particular
a resolution $p:M\to Y_R$ maps properly and birationally to $Y$.
We may use this model for the pullback test on any resolution,
since pullback to a common resolution is injective by the degree-one
projection formula. The same argument gives equality of Gysin
images as in Proposition~\ref{geo:singular}.

Let $I\subset D\times P_a$ be the universal incidence divisor,
with projections $u,v$ to $D,P_a$. It is smooth, being a projective
bundle over $D$. Write $\omega$ for the canonical or relative
dualizing line bundle, as indicated by the subscript. The defining
section $s$ gives on $I$ a differential $d_Ds$ in the $D$ direction
with coefficients in $\mathcal O_D(a)\boxtimes\mathcal O_{P_a}(1)$.
This is intrinsic on the zero set because differentiating a change
of frame introduces a term divisible by $s$. Wedge product gives
\[
 u^*\Omega_D^2\longrightarrow\omega_{I/P_a},\qquad
 \beta\longmapsto\beta\wedge d_Ds,\qquad
 \omega_{I/P_a}=\big(\omega_D(a)\boxtimes\mathcal O_{P_a}(1)\big)|_I .
\]
The exact sequence on the product
\[
 0\longrightarrow\omega_D\boxtimes\mathcal O_{P_a}
 \longrightarrow\omega_D(a)\boxtimes\mathcal O_{P_a}(1)
 \longrightarrow\omega_{I/P_a}\longrightarrow0
\]
gives $H^1(I,\omega_{I/P_a})=0$. Indeed the middle term has
zero first cohomology by Kodaira vanishing and K\"unneth,
and the first term has zero second cohomology since
$H^2(D,\omega_D)=0$. In particular for every
$\xi\in H^1(D,\Omega_D^2)$ its pullback followed by the
displayed wedge map is zero.

Pull this identity back along $Y_R\to I$. Adjunction commutes
with this base change by the displayed line bundle formula.
Multiply by the pullback from $R$ of $r^*\eta$, for
$\eta\in H^0(D,\omega_D)$. The resulting class is zero in
$H^1(Y_R,\omega_{Y_R})$. By the canonical singularity hypothesis
there is a regular map $p^*\omega_{Y_R}\to\omega_M$ extending the
usual identification on the isomorphism locus. In fact $Y_R$
is Gorenstein and the discrepancy divisor on a resolution is
effective. Denote the resulting map $M\to D^2$ by $g$. We claim
\begin{equation}\label{geo:half}
       g^*(\xi\boxtimes\eta)=0\qquad\text{in }H^1(M,\omega_M).
\end{equation}
To check the map, in local coordinates write the equation as
$S(x,y)=0$. Under adjunction the restriction of the ambient
five-form $\beta(x)\wedge r^*\eta(y)$ corresponds, up to sign,
to the six-form
\[
 \beta(x)\wedge r^*\eta(y)\wedge dS
   =\beta(x)\wedge r^*\eta(y)\wedge d_DS .
\]
The term with a differential in the $R$ direction is zero.
Thus the two homomorphisms to $\omega_M$ agree up to sign
on a dense open, hence everywhere by local freeness. Applying
this identity to local representatives of $\xi$ proves
\eqref{geo:half}. This step uses the vanishing of a class
on the entire incidence variety before restricting to a
specific family.

For the last step take a nonzero rational parameter and use the
stated arithmetic input. Use the projector $\pi_V\boxtimes\pi_V$
of Proposition~\ref{geo:singular}. Its projected Gysin image
lies in $N^1\cap(V_t\otimes V_t)$, which has zero projection
to $\operatorname{Sym}^2V_t$. Indeed this projection is
algebraic, and a nonzero intersection would contain the entire
irreducible symmetric square by Lemma~\ref{geo:stable}.
That square contains type $(6,0)$. Thus the projected image
lies in the ordinary alternating square. Its $(1,5)$ component
can only be on the line spanned by $\overline\alpha_t$ from
Proposition~\ref{geo:singular}. Pairing with
$\xi_t\boxtimes\eta_t$ detects this line, since its alternating
projection is $-\alpha_t/2$ and the pairing between the two
extreme lines is perfect. Equation~\eqref{geo:half} and the
projection formula make this pairing zero. The nonzero
alternative of Proposition~\ref{geo:singular} would give
surjectivity onto $K_t$ and in particular the missing line.
This proves the claim.
\label{idx:en102}\end{proof}

\begin{lem}[Hyperplane sections of the pencil]\label{geo:hplane}
Let $t\in\C$ with $t\ne0$ and $t^5\ne1$.
Every hyperplane section of $D_t$ is a normal log canonical
surface whose smooth projective resolution has irregularity
zero. Apart from finitely many hyperplanes all sections
have at worst canonical singularities. If $R$ is a smooth
irreducible variety of positive dimension and
$f:R\to(\PP^4)^\vee$ is nonconstant, the pullback of the
universal hyperplane section to $R$ has canonical singularities.
\end{lem}
\begin{proof}\label{proof:loc15}\phantomsection\label{idx:st103}
\emph{The rank of the quadratic term.}
The Gauss map $x\mapsto [\partial F_t/\partial x_i]$ is finite
onto its image. Its pullback of $\mathcal O(1)$ is the ample
bundle $\mathcal O_D(4)$, so no fibre contains a curve.
Consequently every hyperplane section has finite singular
locus. In $\PP^3$ a nonreduced surface or two distinct
hypersurface components would give a positive-dimensional
singular locus. Normality follows from the hypersurface property
and regularity in codimension one.

At a contact point $x$ the rank of the quadratic term of the
surface equation in the tangent hyperplane is the rank of the
five-variable Hessian of $F_t$ minus two. Indeed the radial vector
$x$ pairs by this Hessian with $4\,dF_t$ by Euler's identity.
It is isotropic and outside the radical. Passing to its orthogonal
hyperplane and quotienting by its span removes a nondegenerate
plane. This gives the quadratic form on the affine tangent
coordinates. Rank at least two gives an $A_n$ surface singularity
for some $n\ge1$. In analytic coordinates two squares split off
by the Morse lemma with parameters, and the remaining one-variable
function has finite order since the singularity is isolated.
Extracting the root of its unit gives the $A_n$ equation.

For four nonzero coordinates the corresponding principal
four-by-four submatrix is nonsingular diagonal. For three
nonzero coordinates the analogous three-by-three diagonal
block is supplemented by an invertible off-diagonal block
on the other two coordinates, since $t\ne0$. With all
coordinates nonzero put $m=\prod x_i$ and use the tangent
variables $\delta x_i=x_i z_i$. Up to the nonzero factor five
the Hessian becomes
\[
  \operatorname{diag}(4x_i^5+tm)-tm\,\mathbf 1\mathbf 1^{\mathsf t}.
\]
If no diagonal entry vanishes its rank is at least four.
If $j>0$ entries vanish, its kernel consists of vectors on
those $j$ indices with sum zero, so the rank is $6-j$.
The five numbers $x_i^5/(tm)$ have sum $5$ and product
$t^{-5}$. Four entries equal to $-1/4$ force the fifth to be
$6$ and $t^5=128/3$. Five are impossible. For $j=3$ the
quadratic term on the tangent hyperplane has rank one.
On its two-dimensional radical, take representatives supported
on the three selected indices with $z_1+z_2+z_3=0$, relabelling
coordinates for this calculation. The cubic term is
\[
 10\sum_{i=1}^3 x_i^5 z_i^3-5tm z_1z_2z_3
              =-\tfrac{25}{2}tm z_1z_2z_3 .
\]
The representatives can be taken in a fixed affine chart by
fixing one of the other two coordinates. Splitting off the
nondegenerate square preserves this cubic on the radical,
since the eliminated variable starts in order two. The
residual plane curve has three distinct tangent lines.
Its three branches are smooth and transverse in pairs, as
one sees on blowing up the origin. Taking two branch
equations as coordinates $u,v$, the third has equation
$u A+v B=0$ with both $A,B$ units. Using $u A,v B$ as
coordinates and absorbing a unit into the square gives
$w^2+uv(u+v)=0$. This is $D_4$. Both $A_n$ and $D_4$ are
Du Val, hence canonical \cite[\S4.2]{Reid}.

\emph{The remaining contacts.}
Exactly two nonzero coordinates give finitely many points,
and a single nonzero coordinate is impossible. In an affine
chart the tangent hyperplane fixes the ratio of the two
coordinates. Thus the surface germ is
\[
    u^5+v^5+w^5+cuvw=0,\qquad c\ne0 .
\]
This is an ordinary triple crossing of tangent planes in the
sense that its projectivized tangent cone is a triangle.

There is one more case, namely $j=4$ when $t^5=128/3$.
Fix the fifth coordinate in an affine chart. The tangent
hyperplane then has equation $\sum_{i=1}^4 z_i=0$ in our
centred coordinates. The quadratic term vanishes. Denoting
the elementary symmetric polynomial of degree three by $e_3$,
the cubic is
\[
  -\tfrac52tm\sum_{i=1}^4 z_i^3-5tm e_3(z)
    =-\tfrac{25}{2}tm e_3(z)
    =\tfrac{25}{2}tm(z_1+z_2)(z_1+z_3)(z_2+z_3).
\]
The last three linear forms are independent. Here again the
projectivized tangent cone is a triangle. Only finitely many
points have these prescribed fifth-power ratios. Moreover a
hyperplane has at most one triple point of either kind. With
two nonzero coordinates the gradient has precisely that support
and its ratio determines the point, since $x_i^5=-x_j^5$ and
the ratio of fourth powers determines the ratio of coordinates
on that set. In the case $j=4$ all gradient coordinates are
nonzero. Put $r_i=x_i^5/(tm)$. The fifth powers of the gradient
coordinates are proportional to $(r_i-1)^5/r_i$, with values
$5^5/256$ on the four indices and $5^5/6$ on the remaining
one. Thus the exceptional index is determined. Then
$\partial_i F_t=5tm(r_i-1)/x_i$ determines $[x]$.

\emph{The triple point and irregularity.}
Let $S$ denote a section with such a point $P$, and blow up
$P$ in $\PP^3$. Write $B$ for the blow-up, $E$ for the
exceptional plane and $S'$ for the strict transform. Along
$E$, the surface $S'$ is smooth except possibly at the three
vertices of its triangle. This follows by restricting the local
equation to $E$. At each vertex its quadratic term, if the
point is singular, has rank at least two, since its restriction
to $E$ has rank two. Singularities are isolated by this same
description and smoothness off the exceptional divisor near $P$.
Thus $S'$ has only Du Val singularities, including at the other
contacts treated earlier. The equality
\[
 K_B+S'+E=\pi^*(K_{\PP^3}+S),\qquad \pi:B\to\PP^3,
\]
uses the multiplicity three. The pair on $E$ cut by $S'$ is a
simple normal crossings triangle with coefficients one, hence
log canonical. Inversion of adjunction \cite[Theorem]{Kaw} first
along $E$ gives log canonicity of $(B,E+S')$ near $E$. The
displayed crepant equality gives log canonicity of $(\PP^3,S)$
near $P$, and adjunction to the normal Cartier divisor $S$
gives log canonicity of $S$. The different is zero since $S$
is smooth in codimension one.

To compute the irregularity, let $H_B$ be the pullback of a
hyperplane. Then $K_B+S'=H_B-E$. The group
$H^1(B,\mathcal O_B(H_B-E))$ vanishes by the restriction
sequence for $E$, since $H^1(B,\mathcal O_B(H_B))=0$ and
linear forms evaluate onto the constants at $P$. Here and
for the structure sheaf one uses $\pi_*\mathcal O_B=\mathcal O$
and vanishing of the higher direct images of the structure
sheaf of a smooth blow-up. Thus by Serre duality
$H^2(B,\mathcal O_B(-S'))=0$. The divisor sequence gives
$H^1(S',\mathcal O_{S'})=0$, and resolving its rational double
points leaves this group unchanged. If there is no triple point
apply the same argument in $\PP^3$ directly to $S$, using
$H^2(\PP^3,\mathcal O(-5))=0$. This proves the irregularity
assertion in every case.

\emph{A moving hyperplane.}
The pullback family is flat by the Cartier argument above.
It and its restrictions to smooth base slices are Gorenstein
hypersurfaces and normal. Indeed their singular loci lie in
the fibrewise singular loci, finite on every surface fibre,
so have codimension at least two. At any specified base
point take a smooth curve germ in $R$ through it on which
$f$ remains nonconstant. One can choose successive local
linear sections in regular parameters, taking a direction
where the first nonzero homogeneous term of a nonconstant
coordinate difference does not vanish.

Let $T$ be the family over this curve and $S$ its central
fibre. Inversion of adjunction \cite[Theorem]{Kaw} gives
log canonicity of $(T,S)$ near $S$. Here $S$ is normal
Cartier, $T$ is Gorenstein and the different is zero by
adjunction, which can be checked at codimension-one points
of $S$ where the fibre is smooth. Every exceptional divisor
centred in $S$ therefore satisfies
\[
 a(E,T)=a(E,T,S)+\operatorname{ord}_E(S)\ge -1+1=0 .
\]
For a centre dominating the curve, restriction to the generic
fibre computes the same discrepancy. That fibre is canonical
by the preceding calculation, since the map is nonconstant.
Indeed on a resolution the horizontal prime restricts to
a divisor on the generic fibre and the base canonical terms
cancel by adjunction. This proves canonicity near the central
fibre, after ignoring any other exceptional fibres of the
pencil. More formally one may work over the local ring of
the curve, where every centre is vertical over the closed
point or dominant.

A normal Gorenstein variety is canonical exactly when it
has rational singularities \cite[Theorem~11.1.1]{Kol}.
Apply the deformation theorem of Elkik \cite[Th\'eor\`eme~2]{Elk}
successively to the Cartier slices from the curve up to $R$.
At each step the parameter cuts a nonzerodivisor by flatness,
so the local map to the parameter line is flat and its
central fibre has rational singularities near the point
in question. This proves rationality of the total space
there. The Gorenstein criterion converts it back to canonicity.
\label{idx:en103}\end{proof}

\begin{cor}[Lower bounds on both degrees]\label{geo:both}
Let $t\in\C$ with $t\ne0$ and $t^5\ne1$. No finite union of
irreducible divisors of bidegrees $(a_i,b_i)$ with $a_i\le1$
for every $i$ supports $K'_t$. The same holds with the second
degree in place of the first. In particular every single
equation supporting $K'_t$ has both degrees at least two.

For nonzero rational $t$ and with the arithmetic input of
Proposition~\ref{geo:singular}, even a union with
$\min(a_i,b_i)\le1$ for every $i$ is excluded. In this case
every irreducible divisor giving the nonzero projected image of
that proposition has both degrees at least two.
\end{cor}
\begin{proof}\label{proof:loc16}\phantomsection\label{idx:st104}
For the first assertion pair with $\xi_t\boxtimes\eta_t$ as
defined in Proposition~\ref{geo:singular}. This functional on
$H^6(D_t^2,\C)$ is nonzero on $K'_t$, since it pairs nontrivially
with $\overline\alpha_t$ by the two nondegenerate middle
pairings. The residue calculation and this nonvanishing hold
over the entire smooth base.

For $a_i=1$ and $b_i>0$ the complete linear system in the first
factor is the dual projective space by restriction of linear
forms. Lemma~\ref{geo:hplane} applies to the resolved nonconstant
coefficient map of Proposition~\ref{geo:coeff}, so the pairing
vanishes on every Gysin image from a resolution by the projection
formula. For $a_i=1$ and $b_i=0$ the component is the product of
a hyperplane section and $D_t$. On a resolved section the third
cohomology is zero by irregularity zero and duality. Thus the
pullback of $\xi_t$ vanishes. For $a_i=0$ the second projection
factors through a surface and the pullback of $\eta_t$ vanishes.
Here bidegrees of effective components are nonnegative by
restriction to general fibres and ampleness of the hyperplane
bundle. Proper descent and weights as in
Proposition~\ref{geo:specialize} below give the supported image
from the sum of the component resolutions, up to contributions
supported in codimension at least two. These have both Hodge
indices at least two and cannot pair with type $(5,1)$. This
proves the assertion for arbitrary complex parameters. One
interchanges the factors for a uniform bound on the second degree.

For rational parameters, Proposition~\ref{geo:coeff} kills the
entire projection to $K'_t$ for each component of positive
degrees linear in either variable. Components not dominating
one of the two factors give zero by Proposition~\ref{geo:singular}.
The codimension-two terms have zero projection by the
coniveau-two bound of Theorem~\ref{geo:levels} and algebraicity
of the projector. This proves the assertion allowing both
orientations in the same union.
\label{idx:en104}\end{proof}

\begin{rem}
For arbitrary positive bidegrees the incidence argument yields
a necessary condition on each resolved coefficient map of a
divisor giving the nonzero projection of
Proposition~\ref{geo:singular}. Either some surface fibre fails
to be normal and log canonical, or there is no dense open of
the coefficient base with canonical surface fibres. Otherwise
the curve-slice argument of Lemma~\ref{geo:hplane} applies
unchanged, taking a curve leaving the exceptional closed set
through each point. Normal surface fibres have only isolated
singularities, and the argument gives a canonical total space,
contrary to Proposition~\ref{geo:coeff}.
\end{rem}

\subsection{The odd Abel--Jacobi images}

\begin{lem}[Single-fibre bounds]\label{VI:single}
Let $t\in\C$ with $t^5\ne1$. The weight-one structure $M_t(1)$ defines an abelian subvariety $B_t\subset J^3(D_t)$ of dimension $100$ with
\[
 B_t\sim_\C\prod_{O} B_{t,O},\qquad
 \#\{O\}=25,\qquad \dim B_{t,O}=4.
\]
The indices are the rational orbits of the nontrivial $H$-characters occurring in $H^3(D_t)$. Coordinate permutations have two orbits of sizes $10$ and $15$ on these indices. Each $B_{t,O}$ has an action up to isogeny by $\Q(\zeta_5)$ of signature $(1,1)$ at each conjugate pair. If $V_t$ is simple as a rational Hodge structure, or if $t$ is algebraic and the connected arithmetic monodromy on $V_{t,\Q_\ell}$ is absolutely irreducible for some prime $\ell$, then
\[
 N^1H^3(W_t,\Q)=0,\qquad N^1H^3(D_t,\Q)=M_t.
\]
\end{lem}
\begin{proof}\label{proof:loc17}\phantomsection\label{idx:st11}
Compute at Fermat. The characters of the diagonal action on primitive middle cohomology there are tuples $(a_i)$ of nonzero residues with $\sum a_i=0\bmod5$, each occurring once. Indeed the residue description uses the monomials $\prod x_i^{a_i-1}$ in the Jacobian ring modulo the fourth powers, of degree $5q$ in Hodge bidegree $(3-q,q)$ \cite{Griffiths}. Restriction to $H$ identifies translates by a constant. The constant class gives four lifts. In any other class two distinct values cannot occur alone, since their multiplicities add to five and the sum is zero. Four distinct values are impossible, as replacing the missing residue by a repeat changes the sum. Five values admit no nonzero lift. The remaining classes have three distinct values. Translating the value of multiplicity three or the singleton to zero gives, up to permutations,
\[
 (0,0,0,a,-a)\quad\text{or}\quad (0,a,a,-a,-a),\qquad a\ne0 .
\]
They number $10\cdot 2\cdot 2=40$ and $5\cdot6\cdot2=60$, respectively. Each admits two nonzero lifts. Negation permutes the entries, so conjugation forces one lift of each of the types $(2,1)$ and $(1,2)$. These multiplicities are constant in the smooth family by the character projectors on the variation. Rational orbits have size four and hence give $10$ and $15$ summands of rank eight. After twisting they are polarizable of weight one, giving the asserted abelian subvarieties with their signatures.

The precise count is as follows. In the first pattern choose the two exceptional positions and one of the four values assigned to the first of these, giving $40$. In the second choose the singleton, one of the two unordered pairs $\{a,-a\}$ and the two positions occupied by a chosen representative of that pair, giving $5\cdot2\cdot6=60$. Translation by any residue avoiding the three forbidden values gives a lift. Only constant tuples can have sum five or twenty in positive representatives. Negation thus interchanges the two remaining Hodge types and preserves the multiset of entries up to permutation. The total dimension is $4+2(40+60)=204$. Multiplication by a nontrivial unit cannot fix a nonconstant character modulo translation because it would make every coordinate difference vanish. The rational summands therefore have four embeddings, each with two dimensions split evenly after twisting. The idempotents act on the variation of Hodge structures over the connected smooth base, so the ranks of the Hodge bundles of their images are locally constant. Finally the saturated intersection of each rational summand with the integral lattice defines a subtorus of the intermediate Jacobian, and polarizability after twisting makes it an abelian variety. Its realization by algebraically trivial cycles is a separate assertion.

The projection of a coniveau-one subspace to $V_t$ has no $(3,0)$ component. It is a Hodge substructure, and in the arithmetic case the spreading argument in Lemma~\ref{geo:stable} gives stability under connected monodromy. Thus this projection vanishes under either simplicity assumption. A correspondence from a curve with shift one supplies the reverse inclusion for $M_t$.
Equivalently the constant character contributes the Hodge polynomial $u^3+u^2v+uv^2+v^3$, and each nonconstant character contributes $u^2v+uv^2$. Thus
\[
 h^{2,1}(D_t)=1+40+60=101,\qquad
 \frac12\operatorname{rk} M_t=4(10+15)=100.
\]
For a nonconstant orbit $O$ the rational projector is explicitly
\[
 \epsilon_O=\frac{1}{125}\sum_{h\in H}
         \left(\sum_{\chi\in O}\chi(h)^{-1}\right)h^* .
\]
The inner sum is $4$ on the common kernel and $-1$ elsewhere by the fifth cyclotomic polynomial. This also shows directly why the four embeddings must be kept together in the rational count. To see explicitly why the rational splitting gives an isogeny, put $\Lambda=H^3(D_t,\Z)$, $\Lambda_M=M_t\cap\Lambda$ and $\Lambda_O=(\epsilon_O M_t)\cap\Lambda$. The map $\bigoplus_O\Lambda_O\to\Lambda_M$ is injective with finite cokernel. The summands are independent over $\Q$ and clearing denominators in $\sum_O\epsilon_O=1$ on $M_t$ gives
\[
 125\Lambda_M\subset\bigoplus_O\Lambda_O\subset\Lambda_M .
\]
The corresponding map of complex tori is onto with finite kernel. The restricted polarizations on the weight-one summands ensure that the tori are abelian varieties. No integral splitting by these operators is used.
\label{idx:en11}\end{proof}

Write $J_a^{2q+1}(Z)$ for the image of algebraically trivial cycles of
codimension $q+1$ under Griffiths' Abel--Jacobi map. Denote by
$Z_{\widehat i}$ the product with position $i$ omitted, and by $C^j(Y)$
the rational span of algebraic classes in $H^{2j}(Y)$, zero for $j<0$.

\begin{thm}[Algebraic intermediate Jacobians in odd degree]\label{geo:aj}
Let $Z=\prod_{j=1}^r Y_j$ be a product as in Theorem~\ref{VI:B}, where $Y_j=D_{t_j}$ or $W_{t_j}$ and positions are distinguished even when parameters repeat. For every integer $q\ge0$ one has
\begin{equation}\label{geo:odd}
 N^qH^{2q+1}(Z,\Q)=
 \sum_{i:\,Y_i=D_{t_i}}
 M_{t_i}\boxtimes C^{q-1}(Z_{\widehat i}) .
\end{equation}
The sum denotes a span. After twisting by $q$ this is the weight-one structure of $J_a^{2q+1}(Z)$. In particular
\[
 \dim J_a^3(Z)=100\sum_{t\in S}m_t,\qquad
 J_a^{2q+1}(Z)=0\ \text{if every }m_t=0 .
\]
For every $t\in S$ the distinguished model satisfies
\[
 J_a^3(D_t)\sim_\Q J(C_{3,t})^{10}\times J(C_{4,t})^{15}.
\]
For any one connected moving family over the Stein base the induced homomorphism $\prod_a J(\widetilde C_a)\to J_a^3(D_t)$ over $\C$ is surjective.
\end{thm}
\begin{proof}\label{proof:loc18}\phantomsection\label{idx:st12}
Write $w$ for the level invariant of Theorem~\ref{geo:levels}.

\emph{Step 1. The inclusion of the left side in the right side.}
Let a tensor type contribute to $N^qH^{2q+1}(Z)$. The upper bound in
Theorem~\ref{geo:levels} gives
\[
 w\ \le\ (2q+1)-2q=1 .
\]
Parity rules out $w=0$ in odd degree, and an \emph{unpaired} mirror slot would contribute at least three. Paired mirror slots have weight zero and may occur. Hence $w=1$ and the type has precisely one
unpaired abelian standard module, in a slot $i$ occupied by an
original fibre $D_{t_i}$. Every other slot is either even or belongs
to one of the inserted pairs. Those pairs are algebraic classes in the
indicated K\"unneth components, so after descent their products span
a subspace of $C^{q-1}(Z_{\widehat i})$. The tensor proof leaves the whole position $i$ available. In the notation used for the degree count, $l=1$ and all mirror partitions are zero. Hence
\[
 2q+1=2e+6P+3,\qquad q-1=e+3P.
\]
The $P$ inserted algebraic pairs and the even positions have precisely the required total codimension on $Z_{\widehat i}$. Scalar extension creates no new condition here, since the complex span of these products is contained in $C^{q-1}(Z_{\widehat i})\otimes\C$ and both sides of the proposed inclusion are rational. Therefore
\[
 N^qH^{2q+1}(Z)\ \subseteq\
 \sum_{i:\,D_{t_i}} M_{t_i}\boxtimes C^{q-1}(Z_{\widehat i}).
\]

\emph{Step 2. The reverse inclusion.}
The summand $M_{t_i}$ comes from a curve with shift one by
Proposition~\ref{VI:C}, so it has coniveau at least one. The class of
a cycle of codimension $q-1$ has coniveau $q-1$. For external products
\[
 N^1H^3(D_{t_i})\boxtimes N^{q-1}H^{2q-2}(Z_{\widehat i})
 \ \subseteq\ N^{q}H^{2q+1}(Z).
\]
This proves \eqref{geo:odd}. When $q=0$ the right side is zero,
consistent with $H^1(Z)=0$.

\emph{Step 3. Algebraic intermediate Jacobians.}
By Achter--Casalaina-Martin--Vial \cite[Theorem~A, (0.1)]{ACMV} the
rational $H^1$ of the distinguished model of $J_a^{2q+1}$ realizes
$N^qH^{2q+1}(q)$, also in \'etale cohomology over the ground field.
More precisely there is a correspondence over the ground field whose
image is the geometric \'etale coniveau space. The comparison with
the Betti calculation follows by the same spreading of smooth sources
and correspondences as in Lemma~\ref{geo:stable}. On a pure mirror
product the sum in \eqref{geo:odd} is empty, hence
\[
 N^qH^{2q+1}(Z)=0\quad\text{and}\quad J_a^{2q+1}(Z)=0
 \qquad\text{for every }q .
\]

\emph{Step 4. One original fibre.}
For $Z=D_t$ and $q=1$ one has $C^0=\Q$ and \eqref{geo:odd} reads
$N^1H^3(D_t)=M_t$, of dimension $200$. Thus
\[
 \dim J_a^3(D_t)=\tfrac12\dim M_t=100 .
\]
Proposition~\ref{VI:C} identifies the Galois module $M_t(1)$ with
$H^1(A_t,\Q_\ell)$ over $\Q$ itself, where
$A_t=J(C_{3,t})^{10}\times J(C_{4,t})^{15}$. Faltings' isogeny theorem
\cite{Falt} gives the isogeny over that field. Only a geometric
splitting into surfaces is used for the group calculation.

\emph{Step 5. The incidence family fills the image.}
Pushing degree-zero divisors through an incidence correspondence
yields algebraically trivial cycles. By functoriality the image on
rational homology of the induced homomorphism from the curve Jacobian
is the image of the degree-one cylinder map under duality. This image
has rank $200$ by Proposition~\ref{VI:C}. The homomorphism therefore
has a connected image of dimension $200/2=100$, equal to the abelian
variety of Step~4. Together with Corollary~\ref{geo:ghc} this proves
Theorem~\ref{VI:B}.

\emph{Step 6. A dimension check on products.}
For $q=1$ on a general product, $C^0(Z_{\widehat i})=\Q$ and the
distinct positions occupy disjoint K\"unneth summands, so
\[
 H^1(J_a^3(Z),\Q)\simeq\bigoplus_t H^1(A_t,\Q)^{\oplus m_t},
 \qquad \dim J_a^3(Z)=100\sum_t m_t .
\]
When $q>1$ the formula \eqref{geo:odd} is deliberately a sum. For
example a product with three original slots at a common label admits
classes constructed by pairing two of the three slots and leaving the
remaining one free. The proof uses the span over all choices and
imposes no independence on that family.
\label{idx:en12}\end{proof}

For an exact multiplicity formula let $A_j'$ run over distinct geometric
simple isogeny factors of $A$. Then, over a sufficiently large number
field,
\[
 J_a^{2q+1}(Z)\sim\prod_j (A_j')^{r_{qj}},\qquad
 r_{qj}=\frac{\dim_\Q\operatorname{Hom}_B(H^1(A_j'),H^{2q+1}(Z))}
                    {\dim_\Q\operatorname{End}^0(A_j')} .
\]
Indeed the standard types in the numerator are exactly those of
\eqref{geo:odd}. On the weight-one constituents after twisting the
commutants are the abelian endomorphism algebras, and the denominator
is Schur's multiplicity correction. Alternatively take the character
of $H^{2q+1}$ as the coefficient of $x^{2q+1}$ in the product of
\[
 \begin{aligned}
 1+101x^2+[V_t]x^3+101x^4+x^6 &\quad\text{for each }W_t,\\
 1+x^2+([V_t]+[H^1(A_t)])x^3+x^4+x^6 &\quad\text{for each }D_t .
 \end{aligned}
\]
For example $J_a^5(W_s\times D_t)\sim A_t^{101}$, including $s=t$.
These assertions concern the image on algebraically trivial cycles.
They imply no vanishing of the Abel--Jacobi map on the Griffiths group.

For the multiplicity formula, twisting by $q$ is invisible to $B$. Each $H^1(A'_j)$ is simple over $\Q$ as a $B$-module and has commutant $\operatorname{End}^0(A'_j)^{\rm op}$ by the contravariant weight-one equivalence. A nonzero map from it to an odd-degree type must have $w=1$, and hence lands in \eqref{geo:odd}. Homomorphisms between distinct isogeny classes vanish, giving the denominator in the formula. The resulting complex isogenies between abelian varieties over number fields descend after a finite extension, by rigidity of homomorphisms and finite definition of the individual maps. For the displayed example, the only abelian standard in degree five is $H^2(W_s)\otimes M_t$, with $101$ even choices in the first factor.

\subsection{Mixed products and a residual support test}\label{geo:extra}

In this subsection we only assume the mirror Hodge group specified
in Theorem~\ref{intro:residual}. The lower bound in the proof of
Theorem~\ref{geo:levels} uses pair diagrams and the geometric
correspondences, so it applies independently of the arithmetic
stability assertion. We combine that calculation with the transport
of supports in \cite[Lemma~8.1 and Theorem~8.2]{Series11} and the
K3 graph in \cite[Theorem~6.3]{Series08}. A coniveau test must
include odd classes, even on passing to a residual product.

\begin{lem}[Adding the support indices]\label{geo:separate}
Let $U\subset H^d(X)$ and $H\subset H^j(Y)$ be rational Hodge
substructures. Assume the simultaneous Hodge group is the product
of their two Hodge groups. Suppose on every complex irreducible
constituent of $U$ the extreme exponents of the Hodge circle are
$\pm l$. Write $a=(d-l)/2$. Then
\[
 M^c(U\otimes H)=U\otimes M^{c-a}H.
\]
If $U\subset N^a H^d(X)$ and $M^b H\subset N^bH^j(Y)$ for all
$b\ge0$, then $M^c(U\otimes H)\subset N^c H^{d+j}(X\times Y)$.
Here $M^bH=H$ for $b\le0$ and $M^bH=H\cap M^bH^j(Y)$ otherwise.
\end{lem}
\begin{proof}\label{proof:separate}
The minimum of either Hodge index on each simple constituent of
$U_\C$ is $a$, since the indices sum to $d$. This proves the
inclusion from right to left. For the reverse take the rational
image $H'$ of the evaluation
\[
 U^\vee\otimes M^c(U\otimes H)\longrightarrow H.
\]
It is stable under the second group. After extension to $\C$, each
simple constituent of $H'$ comes from an irreducible
$L\otimes L'$ in $M^c(U\otimes H)_\C$, with $L$ a constituent of
$U_\C$ and $L'$ isomorphic to the given constituent of $H'$. This
follows by decomposing for the product group and evaluating on the
first coordinate. The minimum of the first index on this tensor
product is $a$ plus the minimum on $L'$, and the same argument works
for the second index. Hence both indices on $H'$ are at least
$c-a$. The inclusion $M^c(U\otimes H)\subset U\otimes H'$ follows
by expanding in a basis of $U$. This proves equality without a
rationality assumption on the individual complex copies. Exterior
products of supports now give index $a+\max(0,c-a)\ge c$.
\end{proof}

For a mirror $V_t$, the highest and lowest exponents are $3,-3$.
The joint group on all mirrors therefore separates from any
collection of polarizable pure generators with exponents of
absolute value at most two. Indeed the joint Hodge group is
connected and reductive and projects onto each group. Lift a mirror
ideal $\mathfrak{sp}(V_t)$ by taking the complementary ideal to
the kernel of projection in the derived Lie algebra. The lift
is equivariantly isomorphic to the adjoint representation, with
an exponent six given by $x\mapsto\langle x,v\rangle v$ for $v$
on the exponent-three line. A nonzero action on a generator would
inject this simple ideal equivariantly into its endomorphisms,
whose exponents are at most four. Thus each lifted ideal acts
trivially there. This gives the mirror factors acting alone, and
surjectivity onto the remaining group gives the product. This
is the Hodge-circle version of \cite[Corollary~7.1]{Series08}.
It passes to tensor constructions by taking images.

\begin{cor}[Mirrors and low-level generators]\label{geo:surface}
The mirror-only equivalence of Theorem~\ref{intro:residual} holds
more generally when all $H^j(Y)$ are obtained as subquotients of
sums of tensor products of polarizable pure Hodge structures with
$|p-q|\le2$, their duals and Tate twists.
\end{cor}
\begin{proof}\label{proof:surface}
All cohomology groups of curves and surfaces have the required
bound. For abelian varieties use exterior powers of degree one.
Split $H^d(Z)$ into its rational isotypic spaces. The mirror groups
are split, and each such space has constant extreme exponents
$\pm w(\rho)$ by \eqref{geo:weights}. With the repeated-label tests,
Theorem~\ref{geo:levels} supplies support at $(d-w(\rho))/2$.
Apply Lemma~\ref{geo:separate} to each space and to $H^j(Y)$.
The projections onto all these direct summands are Hodge maps,
so the maximal Hodge filtration splits accordingly. This suffices
for the required geometric inclusion without an algebraicity
assumption on the projectors of $Y$. Conversely pullback followed
by restriction at points gives the identity on either factor and
preserves coniveau. Hence $\mathrm{GHC}(Y)$ is necessary, as are
the tests by the retractions in Corollary~\ref{geo:ghc}.
\end{proof}

For arbitrary $m_t$ let $P$ be a product of non-CM elliptic curves
and $Y$ any product of projective K3 surfaces. Use the following
graph of \cite[\S6.2]{Series08}. Start with the distinct geometric
elliptic isogeny classes in $P$ and in the $A_t$ for which $m_t>0$.
These vertices, called roots, are non-CM by Lemma~\ref{geo:toric}.
Write $U_E=H^1(E)$. For a current vertex $E$, use an unused position
$R$ whenever the lifted simple ideal on $U_E$ acts on $T(R)$.
By \cite[Lemma~6.2]{Series08} the possibilities are
\[
 T(R)\simeq\operatorname{Sym}^2 U_E
 \quad\text{or}\quad T(R)\simeq U_E\otimes U_F
 \quad(F\text{ not isogenous to }E).
\]
Both identifications and their inverses on these summands are
algebraic. Record a loop in the first case. In the second, join
$E$ to $F$ if $F$ is non-CM, adding its vertex if necessary.
Otherwise mark $E$ by $F$. Iterate until no such position remains.
Let $Y_0$ consist of the unused positions and let $C$ be the product
of the CM elliptic curves on the marks with their multiplicities.
Keep every mark, including those irrelevant for ordinary Hodge
classes in the graph of \cite[Proposition~6.5]{Series08}.

\begin{thm}[The residual product]\label{geo:graph}
A sufficient condition for $\mathrm{GHC}(Z\times P\times Y)$ is
\begin{equation}\label{geo:residual}
 \mathrm{GHC}(Y_0\times C)\quad\text{and}\quad
 K_t\subset N^1H^6(W_t^2)\quad\text{for every }r_t\ge2 .
\end{equation}
It is necessary as well if each connected component of the graph
can be assigned a different position in $P$ or among the $D_t$ in
$Z$ supplying a root in that component. In particular the latter
condition always holds under the surface classification of
\cite[Lemma~3.14 and Proposition~3.15]{Series03}.
\end{thm}
\begin{proof}\label{proof:graph}
We first prove sufficiency. Each $A_t$ is built, up to isogeny,
from elliptic curves and simple surfaces with real multiplication
by $\Q(\sqrt5)$. For the assertion about the geometric endomorphism
algebra, use the toric rank in Lemma~\ref{geo:toric}. Each simple
surface has full toric rank two by additivity and the dimension
bound on toric rank. Its division algebra acts unitally on the
two-dimensional rational cocharacter space of the torus after all
endomorphisms are defined. The module dimension formula forces the
algebra to have dimension dividing two, hence to be the given field.
This is also the argument of \cite[Theorem~7.2]{Series08}.

Among the positions in $Y_0$, replace any $T(R)$ sharing a rational
simple ideal with one of these real multiplication surfaces $B$
by $T(B)\subset H^2(B)$. This uses the algebraic isomorphisms of
\cite[Theorem~B]{Series08}. Put $Y_1$ equal to the remaining
product. The hypothesis implies $\mathrm{GHC}(Y_1\times C)$ by
restriction at points. Projectors to the Tate pieces and the
transcendental pieces of the surfaces are algebraic by the divisor
intersection matrix and the degree projectors, as in
\cite[\S5]{Series08}.

Now take one K\"unneth summand and resolve the original factors by
Propositions~\ref{VI:G} and~\ref{VI:C}. Replace the used K3
transcendental summands by the graph identifications, and those
just removed from $Y_0$ by the indicated real multiplication
summands. A symmetric or exterior power of first cohomology is a
direct summand of a tensor power by signed permutations, with
algebraic inclusion and retraction. For the exterior square of
$H^1(B)$ the map back is cup product, and the $H^1\otimes H^1$
component of addition pullback divided by two gives its section.
Thus, apart from Tate shifts and Tate lines, each resulting term
is an algebraic retract of
\[
  U\otimes H^j(Y_1\times C),
\]
where $U$ is a word of mirror spaces and first cohomologies of
non-CM vertices and real multiplication surfaces. Unused CM
slots on $C$ are filled by units and retracted at points.
These are correspondences in both directions. Each occurrence of
$H^1(A_t)(-1)$ contributes one to the shift back to the original
product.

The group on the displayed product is independent between the
two parts. For the mirrors this was proved above. For $U$ on the
abelian side the group is the product of the special linear
groups on the elliptic planes and the restrictions of scalars
of $\mathrm{SL}_2$ on the simple surfaces, amalgamating isogenous
copies. This follows from \cite[Lemma~3.1 and Proposition~6.1]{Series08}
or the calculation preceding \eqref{geo:weights}. Its lifted
simple ideals act trivially on $Y_1$ by the stopping rule and
the removal just made. They act trivially on $C$ since its group
is commutative. Consequently the abelian group acts on its own
slots alone. No independence between $Y_1$ and $C$ is required.

Group the complex isotypic spaces in $U$ by the value of
$w(\rho)$ in \eqref{geo:weights}, counting the new abelian letters
in degree one. Each group descends to a rational subspace because
conjugation permutes the real embeddings, preserving the sum of
partition sizes. For a group with level $l$ and word degree $d$,
the support bound is $(d-l)/2$. Indeed the argument of
Theorem~\ref{geo:levels} applies without the twist on the
abelian letters. Each inserted abelian pair contributes one by
the divisor theorem, unpaired abelian letters cost no support,
mirror pairings contribute three, and every alternating primitive
mirror column contributes one by \eqref{geo:residual}. There are
at most $r_t$ mirror slots for each $t$. Lemma~\ref{geo:separate}
applies with $H^j(Y_1\times C)$. For a retraction with shift $u$
back to the target, a Hodge substructure of index $c$ lifts to
index $c-u$, and composition gives support at least
$u+\max(0,c-u)\ge c$. The identity on each summand gives the
desired inclusion on the target. This proves sufficiency.

For necessity the repeated-label conditions follow by restriction
to $Z$ and Corollary~\ref{geo:ghc}. To recover $Y_0\times C$,
fix a K\"unneth term and let $I$ index its degree-one positions
in $C$. Ignore the other positions of $C$ temporarily, recording
their Tate shifts. Use the spanning-tree construction of
\cite[Theorem~6.3]{Series08}. In each component take the root
supplied by its assigned position and sum modulo two the tree
paths from the vertices of the selected marks to this root.
Keep the edges used an odd number of times. If the component
has an odd number of selected marks, take one copy of $U_E$ at
its root $E$. All non-CM vertices now have even degree counting
the selected marks and these extra copies. This follows by taking
the boundary of the sum of the paths over $\F_2$. The root copy
comes from $P$ or from a summand $U_E(-1)$ of $H^3(D_t)$ via
Proposition~\ref{VI:C} and isogeny projectors. Distinct components
use different positions, and each tree edge or mark uses at most
one K3 position.

Insert the alternating diagonal tensor at each pair of non-CM
slots at the same vertex. In a symplectic basis $e,f$ with
$\langle e,f\rangle=1$, the tensor $e\otimes f-f\otimes e$
is retracted by half the cup pairing. Rearrange the slots with
the graded signs and use the graph correspondences in reverse
to fill the chosen K3 positions. Insert units at all unused
positions outside $Y_0$. This gives an algebraically split
embedding from the chosen $Y_0$ and degree-one CM term into the
full product, of shift
\[
 b=\#\{\text{inserted pairs}\}
    +\#\{\text{root copies supplied by an original}\}.
\]
Its retraction has shift $-b$ by the inverse operations. A Hodge
substructure of index $a$ thus has image of index at least $a+b$,
which has support of that index by the full conjecture. Retracting
gives support of index $a$. If $q$ of the ignored CM positions
were top classes, restoring them increases both indices and the
support bound by $q$. For a requested index $c$ one uses
$a=\max(0,c-q)$. This proves the residual assertion including odd
$|I|$. The parity shortcut for ordinary Hodge classes with a single
marked component does not justify dropping such terms here.

Finally, under the cited surface classification all original
positions together supply at most one elliptic isogeny class, from
$P_{4,-1}$ in the notation of \cite[Corollary~7.16]{Series08}.
Assign a factor of $P$ in each component containing such a factor.
At most one other component remains, and there one uses an original
at $-1$. This proves the last assertion.
\end{proof}

\begin{cor}[Products with K3 factors]\label{geo:rank}
If the graph has no marks, the criterion is exactly
$\mathrm{GHC}(Y)$ together with the repeated-label tests.
In particular this applies to arbitrary $Y$ when $P$ is empty,
$m_{-1}=0$ and the individual simplicity input of
\cite[Proposition~3.15]{Series03} holds at the original labels.
The second assertion of Theorem~\ref{intro:residual} holds without
that simplicity input.
\end{cor}
\begin{proof}\label{proof:rank}
If $C$ is empty, restriction at points gives
$\mathrm{GHC}(Y)\Rightarrow\mathrm{GHC}(Y_0)$ and the converse
necessity on $Y$ follows from restriction of the full assertion.
When $P$ is empty and the stated simplicity holds away from $-1$,
there are no roots and hence no marks.

For the mixed ranks of Theorem~\ref{intro:residual} at most the
one further K3 position can give a mark, since a mark requires
transcendental rank four. If there are no marks, use
\cite[Corollary~E]{Series11} for $Y$. Otherwise $C$ is one CM
elliptic curve and $Y_0$ has only the specified ranks five and six.
The same input gives $\mathrm{GHC}(Y_0)$. Its Hodge group is
semisimple. Indeed, on each transcendental structure the commutant
is $\Q$ by hypothesis in rank six and by the following argument
in rank five. Simplicity follows from the unique $(2,0)$ line,
polarizability and the divisor theorem. The endomorphism field embeds
in $\C$ by its action on that line. Its degree divides five. If it
were five, the adjoint involution from the cup pairing would be
trivial since an automorphism of order two would give a quadratic
subextension over the fixed field. All its elements would therefore
be self-adjoint and the five distinct embedding lines pairwise
orthogonal. Each would be nondegenerate, contrary to isotropy of
the period line. This leaves degree one. The connected center of the
joint group then acts by scalars preserving each cup product, hence
trivially. All other cohomology of the K3 factors consists of
Tate lines.

The joint group with $C$ is consequently the product, since the
derived group surjects on the semisimple part and acts trivially on
the torus. The even groups of $C$ are Tate lines of indices zero
and one, with the corresponding algebraic supports. We claim
\[
 M^c\big(H^d(Y_0)\otimes H^1(C)\big)
             =M^cH^d(Y_0)\otimes H^1(C).
\]
By Zarhin's theorem \cite[Theorem~2.2.1]{ZarK3}, the group on each
transcendental factor of $Y_0$ is the full special orthogonal group.
The Hodge circle on its vector representation has exponents
$2,0,\ldots,0,-2$. Its differential is conjugate to its negative
over $\C$, by exchanging the two extreme vectors normalized to
pair to one and reflecting a nonisotropic perpendicular vector
to keep determinant one. The same holds in the joint group.
Indeed each complex orthogonal Lie algebra here is simple. In
the joint semisimple Lie algebra, for each simple ideal choose
one projection on which it acts nontrivially. The combined
projection to these representative Lie algebras is an isomorphism
because the images of the ideals in each target are commuting
ideals and the projections are onto. The corresponding map on
connected complex groups is therefore onto with finite kernel.
Lift the chosen conjugating elements simultaneously and use
injectivity on Lie algebras. This proves symmetry of circle
exponents on every complex irreducible constituent $L$ of
$H^d(Y_0)$, including constituents occurring with multiplicity.

The minimum of the two Hodge indices on $L$ is thus the same
for the first and second index. Tensoring with either complex
character of $H^1(C)$ leaves one of these minima unchanged.
In particular a constituent of the left hand side of the claim
can only use $L$ with both minima at least $c$. Evaluating on
$H^1(C)^\vee$ as in Lemma~\ref{geo:separate} gives a rational
image in $M^cH^d(Y_0)$, proving the nontrivial inclusion. The
reverse follows from effectivity of $H^1(C)$. Exterior products
of supports give $\mathrm{GHC}(Y_0\times C)$. Applying Theorem~\ref{geo:graph}
proves the sufficient direction, and restriction to $Z$ proves
necessity. This completes the proof of Theorem~\ref{intro:residual}.
\end{proof}

\section{A test for a proposed support using its defining equation}\label{sup:section}

Let $X$ be a smooth connected projective complex variety of dimension $d$,
with a nowhere vanishing $d$-form $\Omega$ and $H^1(X,\mathcal O_X)=0$.
For a resolution $g:M\to Y\hookrightarrow X$ of a prime divisor,
the question in bidegree $(d-1,1)$ concerns the map
\[
 H^1(X,\Omega_X^{d-1})\longrightarrow H^1(M,\omega_M).
\]
For a smooth divisor deforming with its ambient variety, Doran and
Morgan \cite[Lemma~3.17]{supDM} prove that the class corresponding
to the ambient deformation restricts to zero. For singular divisors
one must test the restriction on a resolution. The dimension of the
target can rule out a candidate. A positive dimension
does not decide whether a specified class has nonzero image. We compute
that image by adding one section to a restriction map on the singular
scheme defined by the adjoint ideal. We then apply the computation to a
primitive exterior square and give a bound on the degrees required of
divisors with ordinary singularities.

\subsection{The adjoint ideal and an infinitesimal deformation}

Write $Y=(S=0)$, with $S$ a section of $L=\mathcal O_X(Y)$.
On an embedded resolution $\pi:X'\to X$ let $M$ be the strict transform
of $Y$ and put
\[
 J=\operatorname{adj}_X(Y)=
 \pi_*\mathcal O_{X'}(K_{X'/X}+M-\pi^*Y),\qquad Z=V(J)\subset Y .
\]
We keep the scheme structure on $Z$. Suppose $X$ is embedded in a
smooth variety $B$ and that $L,S$ extend to $\widetilde L,\widetilde S$
near $X$. For $\nu\in H^0(X,N_{X/B})$ let $\partial\nu\in H^1(X,T_X)$
be its image under the boundary map of the normal sequence.
Choose local lifts $w_i$ of $\nu$ to $T_B|_X$ on open sets $U_i$.

\begin{thm}\label{sup:adjoint}
The sections $w_i(\widetilde S)|_{Z\cap U_i}$ glue to a section
$\sigma_\nu\in H^0(Z,L|_Z)$. Its class in the cokernel of
\[
 E_Z:H^0(X,L)\longrightarrow H^0(Z,L|_Z)
\]
is independent of the lifts and of the extension of $S$ in
$\widetilde L$. One has
\begin{equation}\label{sup:nonzero}
 g^*((\partial\nu)\mathbin{\lrcorner}\Omega)\ne0
 \quad\Longleftrightarrow\quad
 \sigma_\nu\notin\operatorname{im} E_Z .
\end{equation}
If also $H^2(X,\mathcal O_X)=H^1(X,L)=0$, the cokernel identifies
with $H^1(X,g_*\omega_M)$ and injects into $H^1(M,\omega_M)$.
\end{thm}

\begin{proof}\label{proof:loc19}
The residue sequence for the adjoint ideal
\cite[Proposition~3.1]{supEL}, trivialized by $\Omega$, gives
\[
 0\longrightarrow\mathcal O_X\xrightarrow{\ S\ }L\otimes J
 \xrightarrow{\ \mathrm{res}\ } A\longrightarrow0,
 \qquad A=g_*\omega_M .
\]
Indeed the sequence is obtained by pushing forward the residue
sequence for $M$ on $X'$, using $R^1\pi_*\omega_{X'}=0$.
Comparing with the sequence for $L|_Y$ yields
\begin{equation}\label{sup:short}
 0\longrightarrow A\longrightarrow L|_Y\longrightarrow L|_Z
 \longrightarrow0 ,
\end{equation}
where sheaves on closed subschemes are viewed on $X$.

For a local vector field $v$ on $X$, the section $v(S)|_Y$ belongs
to $A$. In fact the pullback of $v\mathbin{\lrcorner}\Omega$ to $M$
is regular and its image in $L|_Y$ equals $v(S)|_Y$. On the smooth
locus this follows from
$dS\wedge(v\mathbin{\lrcorner}\Omega)=v(S)\Omega$
in a local frame, with the residue convention placing $dS$ first.
Equality on a dense open gives equality everywhere because $Y$ is
reduced and $L|_Y$ is invertible. This also proves the inclusion of
the Jacobian ideal of $Y$ in $J$, including at nonnormal points.

Differentiating a change of frame for $\widetilde L$ introduces
a multiple of $\widetilde S$, which vanishes on $Y$. Hence
$b_i=w_i(\widetilde S)|_Y$ is well defined locally. Since $w_i-w_j$
is tangent to $X$, the preceding argument shows that $b_i-b_j$
lies in $A$. This proves gluing and independence of lifts on $Z$.
Changing the extension of $S$ adds on $Z$ the restriction of the
contraction of $\nu$ with a global section of
$N_{X/B}^{\vee}\otimes L$, namely the difference of the extensions
modulo the square of the ideal of $X$.

The connecting class of $\sigma_\nu$ in $H^1(X,A)$ is represented,
up to the choice of sign for the boundary, by $b_i-b_j$.
Under the edge injection
$H^1(X,g_*\omega_M)\hookrightarrow H^1(M,\omega_M)$ of Leray
this cocycle represents the pullback of
$(\partial\nu)\mathbin{\lrcorner}\Omega$, by the formula for $v$
above. This computation may be made on an affine cover of $X$ and
then refined on $M$. By \eqref{sup:short} the class vanishes precisely
when $\sigma_\nu$ lifts to $H^0(Y,L|_Y)$. Every such lift comes from
$X$ since $H^1(X,\mathcal O_X)=0$. Finally the two extra vanishings
give $H^1(Y,L|_Y)=0$ by the divisor sequence, proving the last assertion.
\end{proof}

\subsection{Application to the invariant part of a Dwork quintic}

Let $D=D_t\subset\mathbb P^4$ be smooth, with
\[
 F(x)=\sum_{i=0}^4x_i^5-5t\,m(x),\qquad
 m(x)=\prod_{i=0}^4x_i,\qquad F_i=\frac{\partial F}{\partial x_i}.
\]
Write $H=\ker(\mu_5^5\xrightarrow{\prod}\mu_5)/\mu_5$ for the
diagonal symmetry group, where the denominator is embedded diagonally.
Set $X=D^2$ and
\[
 V=H^3(D,\Q)^H,\qquad
 K=\ker\left(\bigwedge\nolimits^2 V\xrightarrow{\ \kappa\ }\Q(-3)\right)
 \subset H^6(X,\Q)
\]
with $\kappa$ cup contraction. We use the ordinary alternating tensors
inside the K\"unneth component $V\otimes V$. Denote by $P_K$ the
orthogonal projector for the middle intersection pairing.

We make explicit the large group condition used below. Either the Hodge
group on $V$ is $\Sp(V)$, or $t$ is algebraic and the identity component
of the Zariski closure on the corresponding $\ell$-adic space contains
$\Sp(V_{\Q_\ell})$ for some prime $\ell$. The second option uses a number
field of definition, enlarged to contain the fifth roots of unity.
These conditions are alternatives. Neither enters Theorem~\ref{sup:adjoint}
or the local multiplicity bound below.

For a prime divisor $Y$ given on $X$ by a bihomogeneous polynomial
$S(x,y)$ of bidegree $(a,b)$, put $L=\mathcal O_X(a,b)$ and use the scheme
$Z$ of Theorem~\ref{sup:adjoint}. The following expressions are sections
of $L|_Z$, computed on the open sets where the denominators are nonzero.
\begin{equation}\label{sup:columns}
 \sigma_x=\frac{m(x)S_{x_i}}{F_i(x)}\bigg|_Z,\qquad
 \sigma_y=\frac{m(y)S_{y_j}}{F_j(y)}\bigg|_Z .
\end{equation}
Here $S_{x_i}$ and $S_{y_j}$ are partial derivatives of the polynomial,
taken before restricting to $X$.

\begin{thm}\label{sup:dwork}
Assume the large group condition. For the resolution $g:M\to X$ of $Y$
the following conditions are equivalent.
\begin{enumerate}
 \item $P_Kg_*H^4(M,\Q)\ne0$.
 \item $K\subseteq g_*H^4(M,\Q)$.
 \item $K|_{X\setminus Y}=0$.
 \item $\operatorname{rank}[E_Z\mid\sigma_x]=\operatorname{rank}(E_Z)+1$.
 \item $\operatorname{rank}[E_Z\mid\sigma_y]=\operatorname{rank}(E_Z)+1$.
\end{enumerate}
The same divisor $Y$ occurs in all five conditions. Here adjoining
a section means adding a one-dimensional summand to the
domain and sending its generator to that section. In the cokernel of
$E_Z$ one has $[\sigma_x]+[\sigma_y]=0$. Moreover
$K\subset N^1 H^6(X,\Q)$ if and only if there exists a prime divisor
of positive bidegrees satisfying these conditions.
\end{thm}

\begin{proof}\label{proof:loc20}
Adjunction gives a volume form $\eta$ on $D$, fixed by $H$ since the
diagonal representatives have determinant one and preserve $F$.
The hypersurface sequence gives $H^1(D,\mathcal O_D)=
H^2(D,\mathcal O_D)=0$. Contraction with $\eta$ identifies $T_D$ with
$\Omega_D^2$. The Euler sequence restricted to $D$ gives
$H^1(D,T_{\mathbb P^4}|_D)=0$ and identifies its global vector fields
with linear vector fields modulo scalars. Thus the normal sequence
computes $H^1(D,T_D)$ as the quintics modulo the span of $x_jF_i$,
which contains $F$ by Euler's identity. The invariant quintic monomials
are $m$ and the five $x_i^5$, since their exponents must be congruent
modulo five. The relations $x_iF_i=5(x_i^5-tm)$ leave the single
generator $m$, which survives because no off-diagonal term contributes
$m$ or a pure fifth power. Taking invariants is exact. Consequently
\[
 \xi=(\partial m)\mathbin{\lrcorner}\eta
 \quad\text{spans }V^{2,1},\qquad
 \alpha=\xi\boxtimes\eta-\eta\boxtimes\xi
 \quad\text{spans }K^{5,1}.
\]
In particular $V$ has rank four and $K$ has rank five.

The middle K\"unneth projector of $D$ is algebraic. All other cohomology
is generated by hyperplane powers, so one subtracts their dual products
from the diagonal. Averaging over $H$ then projects onto $V$. On
$V\otimes V$ the geometric exchange acts as minus the ordinary flip.
Its positive projector selects $\bigwedge^2V$. If $\vartheta$ denotes the inverse
pairing tensor, the further map $u\mapsto u-\kappa(u)\vartheta/\kappa(\vartheta)$
projects onto $K$. Indeed in a symplectic basis $\vartheta$ is up to sign
$\sum_{i=1}^2(e_i\otimes f_i-f_i\otimes e_i)$, so $\kappa(\vartheta)=\pm4$.
Pairing against $\vartheta$ is proportional to contraction. As $\vartheta$ comes from
the projected diagonal, these operations give algebraic orthogonal
projectors onto $K$ and $\operatorname{Sym}^2 V$.

\smallskip\noindent\emph{The image before projection.}
Put $I_Y=g_*H^4(M,\Q)\subset H^6(X,\Q)$, suppressing the twist
in this inclusion of vector spaces. It matters that $I_Y$ itself
is stable under a copy of $\Sp(V)$ acting trivially on the
complementary middle cohomology. Stability only after applying
$P_K$ would leave open whether $K$ is supported on this particular
divisor.

In the Hodge case take the joint Hodge group of $H^3(D)$.
It stabilizes $I_Y$ because Gysin is a Hodge map with shift one,
and the even cohomology of $D$ is Tate. In the arithmetic case
take the connected algebraic monodromy on
$H^3(D)_{\Q_\ell}\oplus\Q_\ell(-1)$. Spread $M$ and $g$ over a
smooth connected base over $\overline\Q$ with smooth projective
source and constant target. The Gysin map is a morphism of local
systems by relative duality. Transport of the source along any
path leaves its image in the target unchanged. At an algebraic
point the data descend to a finite extension. Thus $I_Y$ after
comparison is stable under this connected group, as in Step~2
of Lemma~\ref{geo:stable}. Neither argument assumes that $Y$ is
defined over a number field.

In both cases extend coefficients to an algebraic closure.
The joint group commutes with $H$, whose elements act by Hodge
maps and are defined after adjoining fifth roots of unity.
By the character count in Lemma~\ref{VI:single}, every
nontrivial character space in $H^3(D)$ has dimension two, also
for nonrational $t$. The projection to $V$ contains $\Sp(V)$
and lies in its group of similitudes. The derived algebra of this
projection is therefore $\mathfrak{sp}(V)$. A Levi subalgebra of
the joint Lie algebra has a simple ideal mapping isomorphically
onto $\mathfrak{sp}(V)$, since the radical projects centrally
and distinct simple ideals commute. This ten-dimensional ideal
acts by zero on each character plane and each Tate line. Indeed
any such action has a nonzero kernel by dimension and the ideal
is simple. Thus $I_Y$ is stable under the indicated symplectic
Lie algebra acting on $V$ alone. This suffices for complete
reducibility of its action here.

In $H^6(X)$ the even K\"unneth terms are trivial for this Lie
algebra. The remaining terms outside $V\otimes V$ are trivial
or sums of standard copies. Inside $V\otimes V$ one has
\[
 V\otimes V=\operatorname{Sym}^2V\oplus K\oplus\Q(-3)
\]
with pairwise distinct irreducibles of dimensions $10,5,1$
\cite[\S17]{supFH}. Thus the first two types each occur exactly
once in all of $H^6(X)$. For a stable subspace a nonzero projection
to either type supplies an irreducible summand of that type.
Its maps to all other types vanish by Schur's lemma, so the
summand is the specified subspace itself. This gives
\[
 P_K I_Y\ne0\quad\Longleftrightarrow\quad K\subset I_Y
 \quad\Longrightarrow\quad K|_{X\setminus Y}=0 .
\]
The last implication is support of a proper pushforward. The
inclusion descends to $\Q$ because the composite
$K\to H^6(X)/I_Y$ vanishes after faithful scalar extension.

\smallskip\noindent\emph{The two columns.}
The symmetric square contains a $(6,0)$ line, whereas $g_*$ shifts
both Hodge indices up by one, so the symmetric projection vanishes.
By duality the pullback of
$\xi\boxtimes\eta+\eta\boxtimes\xi$ is zero. The restriction of the
intersection pairing to $K$ is nondegenerate. Thus projection onto
$K$ is nonzero precisely when $g^*\alpha\ne0$. In one direction use
surjectivity onto $K$ and pair against its $(1,5)$ line. In the other
use Poincar\'e duality on $M$ and the projection formula. In particular
$g^*\alpha=2g^*(\xi\boxtimes\eta)=-2g^*(\eta\boxtimes\xi)$.

Apply Theorem~\ref{sup:adjoint} to $\Omega=\eta\boxtimes\eta$,
$B=\mathbb P^4\times\mathbb P^4$ and the normal directions $(m,0)$
and $(0,m)$. Their contractions represent $\xi\boxtimes\eta$ and
$\eta\boxtimes\xi$ with the same sign. Indeed contraction on the
second factor passes the first three-form, and the degree-one
cohomology class on that factor also passes the same three-form in
the comparison with exterior products of differential forms.
Equivalently, deforming both factors together differentiates
$\eta\boxtimes\eta$ by the ordinary product rule. The vector field
$(m(x)/F_i(x))\partial_{x_i}$ on the homogeneous cone is of weight
zero and gives a local lift for the first deformation. Euler's identity
shows that radial ambiguity does not affect the derivative on $Y$.
Write $\delta_Z$ for the composite of the boundary in
\eqref{sup:short} and the Leray edge injection. It is injective
on $\operatorname{coker}E_Z$ by Theorem~\ref{sup:adjoint}. With
one common boundary convention the calculation gives
\[
 \begin{aligned}
 \delta_Z([\sigma_x]+[\sigma_y])&=0,\\
 \delta_Z([\sigma_x]-[\sigma_y])&=g^*\alpha .
 \end{aligned}
\]
Reversing that convention multiplies both right sides by $-1$.
Since $2$ is invertible, either column is nonzero in the
cokernel exactly when $g^*\alpha\ne0$. For clarity, replacing
the polynomial $S$ by $S+F(x)A+F(y)B$ changes the first column
by $m(x)A|_Z$ and the second by $m(y)B|_Z$. Both differences
are in the image of $E_Z$. Thus it is the rank test that is
intrinsic to the equation on $X$.

\smallskip\noindent\emph{From supports to one prime component.}
For a projective support $T$ of dimension at most five, duality
with supports identifies the restriction kernel with the image
of $H_6(T,\Q)$ in $H_6(X,\Q)$. This target is pure of weight $-6$.
In a proper smooth hyperresolution of $T$ the positive simplicial
degrees $p$ contribute homology of degree $6-p$, of weight
$p-6>-6$. Strictness and proper descent \cite[\S8]{Deligne}
therefore give the same image from the resolutions of components
and the lower-dimensional strata in simplicial degree zero.
One may start with resolutions isomorphic over dense opens of
the components and add resolutions over their complements.
A smooth source of dimension $e\le4$ contributes through
$H^{2e-6}$ with shift $6-e\ge2$ by duality. Such images have no
$(5,1)$ component. It follows that if $K$ vanishes off $T$, a
resolution of at least one five-dimensional component must
contribute to the $(5,1)$ line after projection to $K$. For
$T=Y$ this gives $P_K I_Y\ne0$, independently of the chosen
resolution by the common-resolution argument in
Proposition~\ref{geo:singular}. For arbitrary divisorial support
take the union of supports for a rational basis of $K$, and apply
the same argument. Multiplicity one then puts the whole $K$ on
a single prime component.

Weak Lefschetz, K\"unneth and the exponential sequence give
$\operatorname{Pic}(X)=\mathbb Z^2$ generated by the two hyperplane classes.
Every section of an effective bidegree is represented by a polynomial
by the hypersurface sequence in each factor. Both degrees are
nonnegative, and if one is zero the corresponding derivative in
\eqref{sup:columns} vanishes. This proves the last assertion.
\end{proof}

In particular the test remains valid if $Z$ is nonreduced or
positive dimensional. If $Z$ is empty, both columns are zero and
the test fails. If $\dim\operatorname{coker}E_Z>0$, one must still
evaluate the indicated class, as illustrated in
Section~\ref{sup:counter}.

There is a useful consequence for reducible equations. Let $t\ne0$
satisfy either group condition and let $T=\bigcup_jY_j$ be a finite
union of prime divisors of bidegrees $(a_j,b_j)$. The preceding
argument gives
\[
 K|_{X\setminus T}=0\ \Longrightarrow\
 \exists\,j:\quad K|_{X\setminus Y_j}=0,\qquad
 \min(a_j,b_j)\ge2 .
\]
Indeed the last inequality follows by applying the first assertion
of Corollary~\ref{geo:both} to the selected component, once in each
order. In particular a union of components each linear in at least
one variable fails even if that variable depends on the component.
This extends the mixed exclusion there to either large group
condition. Multiplicities in the equation do not change its open
complement.

\begin{cor}\label{sup:mirror}
Let $W$ be the smooth projective mirror of $D_t$ in a maximal projective crepant toric subdivision. Under the
large group condition the existence test of Theorem~\ref{sup:dwork}
is equivalent to
\[
 \ker\left(\bigwedge\nolimits^2 H^3(W,\Q)\longrightarrow\Q(-3)\right)
       \ \subset\ N^1 H^6(W^2,\Q).
\]
\end{cor}

\begin{proof}\label{proof:loc21}
On the dense torus the quotient coordinates $u_i=x_i^5/m(x)$ satisfy
$\prod_i u_i=1$ and $\sum_i u_i=5t$. The fibres are the $H$-orbits,
each of size $125$. Indeed, after rescaling homogeneous representatives
to give $m(x)=1$, one chooses fifth roots of the $u_i$ of product one,
modulo common fifth roots. In the first four torus coordinates the
Newton simplex has vertices $e_1,\ldots,e_4$ and $-\sum_i e_i$.
Every proper face polynomial is nonsingular on the torus because
its exponents are affinely independent. For the full equation a torus
singularity would imply $u_i=t$ for every $i$, hence $t^5=1$.
The simplex has no lattice points other than the vertices and the
origin. In fact its coordinates are bounded below by $-1$, with equality
only at the negative vertex, and their sum is at most one. Thus
Batyrev's formula \cite[Theorem~4.3.7]{Bat} gives
$h^{2,1}(W)=6-4-1=1$ and $b_3(W)=4$ since the mirror is Calabi--Yau.

Let $q$ be the closed graph of the rational quotient to $W$.
The image of $q^*:H^3(W,\Q)\to H^3(D,\Q)$ lies in $V$ by $H$-invariance.
It contains the holomorphic line, since top forms pull back nontrivially
under a generically finite map in characteristic zero. This follows
also by resolving the graph, since pulling back by a smooth birational
modification identifies the spaces of top forms. By the large group
condition the image is all of $V$. In the arithmetic case take the toric
model and graph over a finite extension and use comparison as above.
The equality of dimensions makes $q^*$ an isomorphism onto $V$.

The adjoint $q_*$ for the cup pairings gives an endomorphism $q^*q_*$
on $V$ commuting with the Hodge group or, after comparison, with
connected arithmetic monodromy. It is scalar by absolute irreducibility.
For a nonzero top form $\eta_W$, integration on a resolution of the
graph gives
\[
 \int_D q^*\eta_W\wedge\overline{q^*\eta_W}
       =125\int_W\eta_W\wedge\overline{\eta_W}.
\]
The two projections have degrees one and $125$, respectively.
Thus the scalar is $125$, and $q_*/125$ is inverse to $q^*$ on $V$.
The similarity of pairings identifies the contraction kernels and the
two exterior products of correspondences preserve geometric coniveau
in both directions. This transport need not preserve the particular
equation, since it uses maps of correspondences between two squares.
\end{proof}

\begin{cor}\label{sup:project}
For a successful divisor in Theorem~\ref{sup:dwork}, the image of $Z$
under either projection to $D$, taken scheme-theoretically, cannot lie
in the vanishing locus of any quintic of the form
\[
 m-\sum_{i=0}^4\ell_iF_i
\]
with $\ell_i$ linear forms. In particular neither projection is contained
scheme-theoretically in the union of the coordinate hyperplanes.
Neither can be a reduced set of at most five linearly independent points.
\end{cor}

\begin{proof}\label{proof:loc22}
On $Z$ the differential of $S$ vanishes in every direction tangent to
$X$, by the proof of Theorem~\ref{sup:adjoint}. In homogeneous coordinates
this gives $F_jS_{x_i}-F_iS_{x_j}=0$ on $Z$, by taking tangent directions
on the cone and trivializing locally. Hence a relation as in the
statement on the first projection gives the global lift
$\sum_i\ell_i(x)S_{x_i}$ of $\sigma_x$. The other projection is identical.
For independent points choose independent representatives $v_j\in\C^5$.
Since $dF_{v_j}\ne0$, vectors $u_j$ exist with $dF_{v_j}(u_j)=m(v_j)$.
Prescribe a linear map by $v_j\mapsto u_j$ and extend it to $\C^5$.
Its coordinate functions supply the required linear forms.
\end{proof}

\subsection{Ordinary singularities and the first possible bidegrees}

An ordinary point of multiplicity $k$ means that the first nonzero
homogeneous term of a local equation cuts out a smooth hypersurface
in the projectivized tangent space. In dimension six an ordinary point
contributes to the adjoint ideal only from multiplicity six on. The
following local bound limits how this can happen. It applies independently
of group hypotheses and also in higher dimension.

\begin{prop}\label{sup:bound}
Let $D_1,D_2\subset\mathbb P^{n+1}$ be smooth hypersurfaces of degree
$n+2$ over $\C$, with $n\ge3$. If a divisor on $D_1\times D_2$ of
bidegree $(a,b)$ has an ordinary point of multiplicity $k\ge 2n$,
then $a,b\ge3$.
\end{prop}

\begin{proof}\label{proof:loc23}
Assume $a\le2$ and fix such a point $(x,y)$. Choose affine coordinates
$(z_1,\dots,z_n,u)$ at $x$ with tangent hyperplane $u=0$. In the
completed local ring write $D_1$ as $u=h(z)=\sum_{j\ge2}h_j(z)$ with
$h_j$ homogeneous of degree $j$. If $G(z,u)$ is the affine defining
polynomial, then $G(z,u)=(u-h(z))U(z,u)$ for a formal unit $U$.
Since the irreducible hypersurface $D_1$ contains no hyperplane,
$G(z,0)$ is a nonzero polynomial of degree at most $n+2$. In particular
$r=\operatorname{ord}h$ satisfies $2\le r\le n+2<2n$.

Take local parameters $w_1,\dots,w_n$ on $D_2$ at $y$. Trivializing
the two factors of the line bundle in affine charts, the equation of
the divisor becomes
\[
 S(z,w)=Q_0(z,h(z))+\sum_{j=1}^n w_j Q_j(z,h(z))+
             \text{terms in }(w_1,\ldots,w_n)^2 ,
\]
where each $Q_j(z,u)$ has degree at most two. This follows by taking
the constant and first coefficients in $w$ of a bihomogeneous
representative. In the expansion on $D_1$ the order of $Q_0$ is at
least $k$ and the order of each $Q_j$ for $j>0$ is at least $k-1$.
Let $T(z,w)$ be the homogeneous part of degree $k$. On the plane
$\Pi=\{w=0\}\simeq\mathbb P^{n-1}$ the restriction of $T$ is the
degree-$k$ part of $Q_0(z,h)$, and its $w_j$-derivatives restrict to
the degree-$(k-1)$ parts of $Q_j(z,h)$. We exhibit a point on $\Pi$
where $T$ and all its derivatives vanish.

First suppose $r=2$. The space of polynomials $Q$ of degree at most
two with $\operatorname{ord} Q(z,h)\ge5$ has dimension at most one.
In fact vanishing through degree two forces the expression
\[
 Q=\lambda(u-h_2)+\ell(z)u+c u^2
\]
for a scalar $\lambda$, a linear form $\ell$ and a scalar $c$. If
$\lambda=0$, vanishing in degrees three and four gives successively
$\ell h_2=0$ and $c h_2^2=0$. Thus the linear functional $\lambda$
is injective on this space. Since $k-1\ge5$, the dimension bound
applies to all the $Q_j$. If $Q_0=0$, the normal derivatives on $\Pi$
are therefore multiples of one form of positive degree, possibly zero.
They have a common projective zero and all tangential derivatives
vanish identically there.

If $Q_0\ne0$, then $\lambda\ne0$ and the $Q_j$ are multiples of $Q_0$.
All normal derivatives on $\Pi$ vanish. For $3\le s<k$, vanishing of
the degree-$s$ part of $Q_0(z,h)$ gives
\[
 \lambda h_s=-\ell h_{s-1}
       -c\sum_{\substack{i+j=s\\i,j\ge2}}h_i h_j .
\]
It follows inductively that $h_2$ divides $h_s$ for every $s<k$.
The identity $G(z,0)=-h(z)U(z,0)$ and the bound $\deg G(z,0)<k$
now imply that $h_2$ divides the whole polynomial $G(z,0)$.
Consequently $h_2$ divides $h$ as a power series and divides
$T(z,0)$. If $T(z,0)$ is nonzero it is a product of $h_2$ with a
form of degree $k-2>0$. These forms have a common zero on $\Pi$ by
the projective dimension theorem, since $n-1\ge2$. At this zero every
tangential derivative vanishes. If $T(z,0)=0$ any point of $\Pi$ works.

Now suppose $r\ge3$. Vanishing through degree two forces each $Q_j$
to be $u(\lambda_j+\ell_j(z)+c_j u)$. Its first nonzero term after
substitution, if any, is divisible by $h_r$. Thus all normal derivatives
of $T$ on $\Pi$ vanish on $\{h_r=0\}$. For $Q_0$ we have
$\lambda_0=0$ since $r<k$. Consequently $T(z,0)$ is zero, or is
$\ell_0 h_r$, or is $c_0 h_r^2$. In the middle case choose a common
zero of $\ell_0$ and $h_r$. In either other case choose any projective
zero of $h_r$. Again every first derivative vanishes at that point.
Both cases contradict ordinariness. Interchanging the two factors
gives the assertion for $b$.
\end{proof}

\begin{cor}\label{sup:jets}
Suppose $Y\subset D_t^2$ is prime and its only singularities are
isolated ordinary points $P$ of multiplicities $k_P$. Under the large
group condition a nonzero projection as in Theorem~\ref{sup:dwork}
requires $a,b\ge3$. For a specified such divisor it is equivalent
to a rank increase by one upon adjoining to the evaluation matrix
\[
 H^0(X,\mathcal O_X(a,b))\longrightarrow
 \bigoplus_{\{P:\,k_P\ge6\}}
 \mathcal O_X(a,b)_P/
       \mathfrak m_P^{\,k_P-5}\mathcal O_X(a,b)_P
\]
the column of truncated local expansions of $\sigma_x$ from
\eqref{sup:columns}.
\end{cor}

\begin{proof}\label{proof:loc24}
Blow up the singular points in $X$. At a point of multiplicity $k_P$
the equation in a blowup chart is $s^{k_P}(T(1,v)+sR(s,v))$, where
$s$ is the exceptional coordinate. Smoothness of the projective tangent
cone gives a smooth strict transform meeting the exceptional divisor
transversely. The coefficient of that divisor in $K_{X'/X}$ is five,
by the Jacobian of the chart. Hence
\[
 J=\bigcap_{P}\mathfrak m_P^{\,\max(k_P-5,0)}
\]
as an ideal sheaf. Indeed a regular function pulls back with exceptional
order equal to its order at the centre, and regularity away from the
finite set extends across it by normality of $X$. This identifies $E_Z$
with the displayed map, and the denominator in the added column is a
unit on the chosen chart at each point. If one degree is at most two,
Proposition~\ref{sup:bound} forces $Z$ to be empty, so no rank increase
is possible.
\end{proof}

The rank condition singles out a particular vector in the cokernel.
A defect of interpolation alone leaves its value undetermined.
The test requires a divisor as input and supplies no existence assertion
for a nonzero Dwork parameter.

\subsection{Rigidity in the two parameter directions}
The extra column also distinguishes the two factors of the product. A simultaneous change of parameter may preserve the singularities of a successful equation. Changing just one factor is more restrictive. We give an infinitesimal assertion for the equation and a local assertion for families of resolutions.

\begin{prop}\label{sup:inf}
In Corollary~\ref{sup:jets} suppose a divisor passes the rank test. Over $\C[\epsilon]/(\epsilon^2)$ vary the two parameters to $t+\epsilon u$ and $t+\epsilon v$. Suppose a bihomogeneous lift $S+\epsilon T$ retains, along lifts of the points $P$ with $k_P\ge6$, multiplicity at least $k_P$ in the relative smooth sixfold. Then $u=v$.
\end{prop}
\begin{proof}\label{proof:loc25}
Work in an affine chart and choose indices with $F_i(x)F_j(y)\ne0$. In the first factor identify the first-order family with the original chart by moving $x_i$ by $5\epsilon u\,m(x)/F_i(x)$. Substitution in $F-5\epsilon u m$ gives zero modulo $\epsilon^2$. In homogeneous coordinates this is a local weight-zero derivation on the punctured cone and descends after trivializing the line bundle. Use the corresponding identification on the other factor. The coefficient of $\epsilon$ in the equation on the fixed chart restricts on $Z$ to
\[
                    T|_Z+5u\sigma_x+5v\sigma_y.
\]
A different frame only adds a multiple of $S$. A moving center changes the derivative by a linear combination of local first derivatives of $S$, of order at least $k_P-1$. Multiplicity at least $k_P$ along the lifted center therefore forces the coefficient at a fixed center to have order at least $k_P-1$, in particular at least $k_P-5$. Hence the displayed section vanishes on $Z$. Passing to the cokernel and using Theorem~\ref{sup:dwork} gives $5(u-v)[\sigma_x]=0$. The class is nonzero by hypothesis.
\end{proof}

The next argument keeps track of the entire image of the source. It applies to higher-dimensional parameter spaces and does not require the singularities of a support to be ordinary.

\begin{thm}[Local diagonal constraint]\label{sup:rigid}
Let $f:\mathcal X\to B$ be a smooth projective family of odd-dimensional $n$-folds over a complex manifold. Let $\mathcal V\subset R^nf_*\Q$ be a subvariation of rank at least four with nondegenerate alternating cup product. Suppose $\mathcal V^{n,0}$ is a line whose period map, in a local flat trivialization, is locally injective at $b\in B$. Write
\[
 K_b=\ker(\Lambda^2 V_b\longrightarrow\Q(-n)).
\]
Let $\alpha,\beta:(T,0)\to(B,b)$ be holomorphic maps from a pointed complex manifold. Suppose a smooth projective family of $(2n-1)$-folds $\mathcal M/T$ maps over $T$ to $\alpha^*\mathcal X\times_T\beta^*\mathcal X$. At zero assume the projection of the Gysin image of $H^{2n-2}(M_0)$ to $V_b\otimes V_b$ contains $K_b$. Here the projection uses K\"unneth and the orthogonal splitting on the two factors. Then $\alpha=\beta$ as germs.
\end{thm}
\begin{proof}\label{proof:loc26}
Shrink to simply connected charts and use flat identifications with the central fibres. The orthogonal splitting is flat since the pairing and $\mathcal V$ are flat. The Gysin maps are flat as duals of pullbacks in smooth proper families. Their projected image is consequently a constant subspace containing the fixed $K_b$. At each $s\in T$ the cup pairing of that subspace with
$\eta_{\alpha(s)}\otimes\eta_{\beta(s)}$ is zero for local generators $\eta$ of the period line. Indeed the exterior product is a holomorphic $2n$-form and pulls back to zero on a $(2n-1)$-fold. Orthogonal projection does not change this pairing.

Let $a$ and $b'$ be the two period vectors in the fixed complex vector space. For $x,y\in V_b$ the pairing with $x\otimes y-y\otimes x$ is, up to a common sign,
\[
        \langle x,a\rangle\langle y,b'\rangle-
        \langle y,a\rangle\langle x,b'\rangle .
\]
This alternating form annihilates the kernel of contraction, so it is a multiple of the original alternating form. The displayed form has rank at most two while a nonzero multiple has rank at least four. Thus the multiple is zero, and nondegeneracy implies that $a$ and $b'$ are proportional. The two projective period lines coincide. Local injectivity now identifies the two base maps.
\end{proof}

For $D_t$ the invariant period line has nonzero derivative in projective space, since the normal deformation gives the nonzero class $-5\xi$ up to sign by the infinitesimal period formula and the calculation in Theorem~\ref{sup:dwork}. Equivalently the connecting class of the local lifts acts by contraction on the volume form. This is the differential of the top filtration line, obtained by taking the differences of the local lifts of the parameter vector field. A nonzero derivative from a smooth curve gives local injectivity by choosing one affine coordinate with nonzero derivative. The symmetric projection of the central Gysin image vanishes by the same theorem. Its projection within $\Lambda^2 V$ actually contains $K$ when the test succeeds. Indeed the only complementary line is of type $(3,3)$, the image is a rational Hodge substructure, and in the Hodge case there is no equivariant map from $K$ to that line. In the arithmetic alternative the entire projected image is stable after comparison and specialization as in that proof, and the same statement follows from the symplectic action over $\Q_\ell$ and descent of the inclusion. Thus Theorem~\ref{sup:rigid} applies. It constrains deformations admitting the stated smooth family of sources. It does not preclude a family along the diagonal, precisely the situation relevant to universal support.

\subsection{Infinitesimal bases and the obstruction to moving on the diagonal}

A tangent-space calculation for one equation does not control a
nonreduced germ. We first extend the local diagonal constraint, then
give a sufficient condition for an ordinary solution to move. The
second calculation requires more jets than the adjoint test.

\begin{prop}[The diagonal over an Artin base]\label{sup:art}
In Theorem~\ref{sup:rigid} suppose the period-line map is immersive
at $b$. Allow the source germ to be the spectrum of any local Artin
$\C$-algebra $A$ with residue field $\C$, with the same assumption
of a smooth projective source family and its morphism. Then the two
maps to $B$ agree over $A$. In particular the assertion holds for the
Dwork pencil and a deformation of an ordinary successful divisor
preserving the multiplicity of every singular point at marked sections.
\end{prop}

\begin{proof}\label{proof:loc27}
On the underlying analytic space of a smooth deformation $Z_A$ the
natural inclusion of $A$-valued locally constant functions into the
relative holomorphic de Rham complex is a quasi-isomorphism. In local
smooth coordinates this is the holomorphic Poincar\'e lemma on a
polydisc tensored with the finite-dimensional vector space $A$.
These inclusions are natural for maps over $A$ and compatible with
products. Thus in the resulting identification with
$H^*(Z_0,\C)\otimes A$, pullback is the central pullback tensored
with $A$. The class of a pulled-back relative volume form on either
factor has as its coordinates the corresponding period vector
evaluated over $A$. To see this, on a small ball in the original
smooth parameter space the same relative Poincar\'e lemma resolves
the inverse image of its holomorphic structure sheaf. Proper
differentiable trivialization identifies its higher direct images
with the constant Betti groups tensored with holomorphic functions,
as one also sees on a finite good cover of the fibre. Pullback to
the Artin germ evaluates those coefficient functions modulo its
defining relations. The construction agrees on the two bases by
naturality of the inclusions of relative constants.

The product of the two volume forms pulls back to zero for relative
dimension reasons. Pairing against the central Gysin image as in
Theorem~\ref{sup:rigid} therefore gives
$u\wedge v=\lambda\omega$ over $A$, with $u,v$ the two period
covectors and $\omega$ the symplectic form. Since $u$ is nonzero
modulo the maximal ideal, its kernel is a direct summand. In that
kernel choose two vectors having unit symplectic pairing, by lifting
such a pair in the residue field, which exists in rank at least four.
Evaluation gives $\lambda=0$. A vector on which $u$ equals one now
shows $v$ is a unit multiple of $u$. An immersion admits a local
holomorphic left inverse by choosing independent target coordinates.
Hence the maps agree, including nilpotents.

For the final assertion blow up the disjoint sections in the smooth
ambient family. In a chart with exceptional parameter $s$, the
equation is divisible by $s^{k_P}$ by the stated multiplicity
conditions. After division its reduction is the smooth strict
transform of Corollary~\ref{sup:jets}. The relative Jacobian criterion
gives smoothness over $A$ on each chart and away from the centres,
where the central divisor is smooth. The divided equations glue to
a projective family mapping to the product. The hypothesis on the
central Gysin image and immersion were verified just after
Theorem~\ref{sup:rigid}.
\end{proof}

For a prime divisor as in Corollary~\ref{sup:jets}, include
\emph{all} its singular points, with multiplicities $k_P\ge2$. Use
local frames and smooth coordinates $z$ at the points. Let $s_P(z)$
be the equation, $s_{P,k_P}$ its first homogeneous part, and put
\[
 \begin{split}
 J_{\rm full}&=\bigoplus_P\mathcal O_{X,P}/\mathfrak m_P^{k_P},\\
 L_{\rm mov}: H^0(X,L)/\C S\ \oplus\!
       \bigoplus_P T_P X &\longrightarrow J_{\rm full},\\
 (R,(w_P))&\longmapsto
 \big(R_P+w_P\mathbin{\lrcorner}d s_{P,k_P}
              \bmod\mathfrak m_P^{k_P}\big)_P .
 \end{split}
\]
The sign corresponds to evaluating at $z+w_P$ to first order.
Changing frames or coordinates induces invertible changes on the
target and the centre tangent spaces, since $s_P$ vanishes to order
$k_P$. The quotient in the domain removes the projective scaling.

\begin{thm}[A sufficient condition for propagation]\label{sup:move}
Suppose the large group condition holds at one smooth parameter,
and a prime divisor there with only isolated ordinary singularities
passes the rank test of Corollary~\ref{sup:jets}. Then
\[
  \dim\operatorname{coker} L_{\rm mov}\ge
  \dim\operatorname{coker} E_Z\ge1.
\]
If the left side equals one, there is a local analytic family of
equations of the same bidegree with simultaneous smooth sources,
over an open disc of the diagonal. In particular
\[
 K'_s\subset N^1H^6(D_s^2,\Q),\qquad
 K_s\subset N^1H^6(W_s^2,\Q)
 \quad\text{for every }s\in\C,\quad s^5\ne1 .
\]
Here the primes on $K'_s$ distinguish the original from the mirror
as in Theorem~\ref{VI:bound}. No large group assumption at the
other parameters is needed.
\end{thm}

\begin{proof}\label{proof:loc28}
Truncation to orders strictly below $k_P-5$ at $k_P\ge6$ kills the
translations and sends the section part onto $\operatorname{im} E_Z$.
It induces a surjection on cokernels. Let $\Phi$ be the holomorphic
map recording the full Taylor coefficients below $k_P$ at all marked
centres. Its variables are an equation in a projective chart, the
centres in smooth local coordinates and the two independent pencil
parameters $t_1,t_2$. Section spaces are locally trivial by monic
division as in Theorem~\ref{geo:computable}. Trivialize the ambient
charts as in Proposition~\ref{sup:inf}. The differential in equation
and centres is $L_{\rm mov}$. The column for $t_1$ projects in the
adjoint cokernel to $5[\sigma_x]\ne0$. Thus if the full cokernel
has dimension one, the differential in the equation, centres and
$t_1$ alone is onto.

Choose a square invertible minor in those variables and fix the
remaining ones except $t_2$. The analytic implicit function theorem
gives a solution of $\Phi=0$ for $t_2$ in a disc. The blowup along
the moving sections and division by the prescribed exceptional
powers give a smooth family after shrinking. Indeed smoothness
holds along the central compact fibre by the same chart calculation
as above, and properness removes the complementary closed bad locus
near that fibre. Theorem~\ref{sup:rigid} forces $t_1=t_2$ on this
disc. The projected Gysin image on the primitive summand is full at
the centre. It stays full because we now have a map of local systems
on the diagonal with the algebraic orthogonal projectors varying
flatly. These projectors preserve coniveau as proved in
Theorem~\ref{sup:dwork}. The graph correspondences transfer the
inclusion to the mirror. A disc contains a transcendental parameter,
so Proposition~\ref{geo:specialize} and the inverse graph maps give
the two inclusions everywhere.
\end{proof}

More generally, along $t_1=t_2=t+h$ write the free section and
centre coordinates as $q(h)=q_0+\sum_{i\ge1}q_i h^i$. For a solution
through order $r-1$, extension through order $r$ is equivalent to
\[
 L_{\rm mov} q_r
 =-[h^r]\Phi\left(q_0+\sum_{1\le i<r}q_i h^i,t+h,t+h\right).
\]
This follows by Taylor expansion, since terms multiplying $q_r h^r$
by a positive power of $h$ disappear modulo $h^{r+1}$. In order
one the obstruction maps to zero in the adjoint cokernel by
$[\sigma_x]+[\sigma_y]=0$. Its class in the full cokernel may
remain. At higher orders the right side depends on earlier choices.
This recurrence does not produce a successful initial divisor.

\subsection{Divisors swept out by products}\label{sup:sw}
A natural way to construct a fivefold in the square is to vary a pair
of surfaces over one common parameter. This includes relations obtained
by eliminating a variable between two equations. The degrees of these
relations can be arbitrarily large. We show that the construction fails
for a reason intrinsic to the cup product on the total space.

\begin{lem}[Products in the last Leray step]\label{sup:top}
Let $f:M\to C$ be a surjection from a smooth connected projective
variety to a smooth connected projective complex curve, with smooth
fibre $i:F\hookrightarrow M$ at $c$. Let $n\ge1$. If $a,b\in H^n(M,\Q)$
restrict to zero on every fibre, then
\[
 a\cup b\in\operatorname{im}\left(
 H^{n-1}(F,\Q)^{\otimes2}(-1)
 \xrightarrow{\ i_*\circ\cup\ }H^{2n}(M,\Q)\right).
\]
In particular the intermediate group on the fibre can be restricted
to products of two classes of the indicated degree.
\end{lem}

\begin{proof}\label{proof:loc29}
Use rational sheaves for the classical topology. Put $R=Rf_*\Q_M$,
$A=\tau_{\le n-1}R$ for ordinary truncation and
$B=A\otimes^{\mathbf L}_{\Q}A$. The group
$\mathbb H^n(C,\tau_{\ge n}R)$ is $H^0(C,R^nf_*\Q)$ by the lower
degree bound. On stalks the map to this group is restriction by
proper base change \cite[Tag 09V4]{supStacks}. Thus both classes
lift to $\mathbb H^n(C,A)$. By functoriality of relative cup product
\cite[Tags 0FP6 and 0H99]{supStacks}, their product is in the image of
\[
 \mathbb H^{2n}(C,B)\longrightarrow\mathbb H^{2n}(C,R)
       =H^{2n}(M,\Q).
\]
Here the sheaf morphism in the derived category is obtained from
$A\to R$ in each factor followed by the relative multiplication on $R$.

At each stalk the tensor product is over a field. The
K\"unneth formula thus gives
\[
 \mathcal H^j(B)=0\quad(j>2n-2),\qquad
 \mathcal H^{2n-2}(B)=\mathcal T:=(R^{n-1}f_*\Q)^{\otimes2}.
\]
Indeed the only pair of allowed degrees adding to $2n-2$ is
$(n-1,n-1)$. Let $U\subset C$ be a connected smooth locus of
the map containing $c$, with finite complement, and let
$\Delta\subset U$ be a small open disc about $c$. We claim that
extension of supports gives a surjection
\[
 \mathbb H_c^{2n}(\Delta,B)
 \simeq H_c^2(\Delta,\mathcal T)
 \longrightarrow H^2(C,\mathcal T)
 \simeq\mathbb H^{2n}(C,B).
\]
Indeed the cohomology sheaves restrict to local systems on $U$.
Each is an extension of a sheaf on the finite complement by
extension by zero from $U$. Hence the cohomology in degrees above
two vanishes by duality on a real surface and vanishing for finite
sets. The top degree in hypercohomology therefore gives the displayed
isomorphisms by truncation. Also $H_c^2(U,\mathcal T)\to H^2(C,\mathcal T)$
is onto by that same exact sequence. By Poincar\'e duality the map
from the disc to $U$ in compactly supported degree two is dual to
restriction of flat sections of $\mathcal T^\vee$, which is injective.

Over the disc, a differentiable trivialization identifies the stalk
calculation with ordinary cohomology of $F$. More explicitly, the
source in compactly supported degree $2n$ is the orientation class
of $\Delta$ tensored with $H^{n-1}(F)^{\otimes2}$. Relative multiplication
takes it to that orientation class tensored with the cup product in
$H^{2n-2}(F)$, since the relative multiplication restricts to the
usual multiplication on each fibre. The map from
$H_c^{2n}(f^{-1}\Delta)$ to $H^{2n}(M)$ is then the Thom construction
of $i_*$. Naturality for extension of supports proves the assertion.
No degeneration of the Leray spectral sequence for a singular fibration
has been assumed.
\end{proof}

\begin{thm}[Exclusion over a curve]\label{sup:curve}
Let $D$ be a smooth connected complex projective variety of odd
dimension $n$, and let $V\subset H^n(D,\Q)$ be a Hodge substructure
of rank at least four with nondegenerate cup form and $V^{n,0}\ne0$.
Assume one of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The Hodge group on $V$ is $\Sp(V)$.
\item The variety and an algebraic projector realizing $V$ are
defined over a number field, and connected algebraic monodromy on
$V_{\Q_\ell}$ contains $\Sp(V_{\Q_\ell})$ for one prime $\ell$.
\end{enumerate}
Put $K=\ker(\bigwedge^2V\to\Q(-n))$. Suppose a smooth connected
projective $(2n-1)$-fold $M$ maps onto a smooth projective curve by
$f$ and admits a morphism $g=(g_1,g_2):M\to D^2$. Suppose that for
general $s$ both $g_j(f^{-1}s)$ are proper subsets of $D$. Then
\[
 g^*K=0,\qquad P_Kg_* H^{2n-2}(M,\Q)=0,
\]
where $P_K$ is the orthogonal projection. The same conclusion holds
with $K$ replaced by $\operatorname{Sym}^2V$.
\end{thm}

\begin{proof}\label{proof:loc30}
For each $j$, the image of $(f,g_j)$ in $C\times D$ is irreducible,
dominates $C$ and has dimension at most $n$. Each of its fibres is
cut out by a nonzero local parameter, so has dimension at most $n-1$.
We first show that the restriction of $V$ to any such projective
image $Z\subset D$ vanishes. In case (i) the kernel of restriction
to a resolution of each irreducible component is a Hodge
substructure. It is nonzero because the holomorphic $n$-forms pull
back to zero, so it is all of $V$ by irreducibility. In case (ii)
spread the smooth resolution and its morphism to $D$ and specialize
at a number-field point as in Theorem~\ref{sup:dwork}. The kernel in
the constant source stays fixed. After comparison it is stable under
connected algebraic monodromy, and the same nonzero-kernel argument
applies. This reasoning also applies to smooth sources resolving
lower strata. The image in $H^n(Z)$ is pure of weight $n$ by
strictness and hence injects into $\operatorname{Gr}^W_nH^n(Z)$.
Proper smooth descent \cite[\S8]{Deligne} embeds this graded piece
in the degree-$n$ cohomology of the zeroth term of a hyperresolution,
as higher simplicial degrees contribute smaller weights. This proves
the vanishing on $Z$, including the singular fibres.

By Lemma~\ref{sup:top}, with $F$ any smooth fibre, we now have
\begin{equation}\label{sup:inclusion}
 g^*(V\otimes V)\subset
 \operatorname{im}\big(H^{n-1}(F)^{\otimes2}(-1)
              \xrightarrow{\ i_*\circ\cup\ }H^{2n}(M)\big).
\end{equation}
In case (ii) spread $F,M,i,g$ together, preserving smoothness,
projectivity and the closed immersion of codimension one. The two
maps in \eqref{sup:inclusion} are maps of local systems by proper
smooth comparison and duality. The inclusion and all ranks are
constant, as seen by trivializing on small balls and transporting
along paths. Thus we may compare at a number-field point. We only
need the inclusion of images there, so the curve and its bad fibres
need not be specialized.

We explain why the two nontrivial symplectic constituents cannot
occur on the right. In case (i) use the joint Mumford--Tate group
on $V$, $E=H^{n-1}(F)$ and $T=\Q(-1)$. In case (ii) use the joint
connected algebraic monodromy on the corresponding realizations after
specialization. One may pass to a finite extension to obtain a
connected group. Denote its Lie algebra in either case by
$\mathfrak g$. Its projection to $\operatorname{End}(V)$ lies in
$\mathfrak{gsp}(V)$ and contains $\mathfrak{sp}(V)$. Subtraction of
the normalized trace gives a surjection onto $\mathfrak{sp}(V)$.
The kernel $\mathfrak a$ of the action on $E\oplus T$ is an ideal.
Its image under this surjection is either zero or all, by simplicity.

If zero, $\mathfrak{sp}(V)$ is an equivariant quotient of a subspace of
$\operatorname{End}(E)\oplus\operatorname{End}(T)$ for the adjoint
action. Apply the Hodge cocharacter in case (i), or the Hodge--Tate
grading at a place above $\ell$ in case (ii), with the convention
that $T$ has weight one. In the latter case the grading acts through
the joint group after extension to $\C_\ell$. Indeed tensor
constructions are Hodge--Tate and every invariant subspace is graded,
so the grading preserves a tensor construction line defining the
group by Chevalley's theorem. This argument does not require
semisimplicity of $E$. For the cocharacter convention compare
\cite[\S1, p.~17]{KS}. By smooth proper comparison \cite{Sch,BMS}
the weights on $E$ lie in $[0,n-1]$, and $V$ has weights $0,n$.
Thus the indicated endomorphisms have weights of absolute value
at most $n-1$. But
\[
 \mathfrak{sp}(V)=\operatorname{Sym}^2(V)\otimes T^{-n}
\]
as a representation by conjugation, with $T^{-n}$ denoting the
$n$th tensor power of the dual of $T$. The square of a weight-$n$
vector gives weight $n$ on this Lie algebra, a contradiction.

Consequently $\mathfrak a$ projects onto $\mathfrak{sp}(V)$,
and this projection needs no trace adjustment because $\mathfrak a$
kills the multiplier line $T^n$. It acts trivially on the source of
the right-hand map in \eqref{sup:inclusion}. Hence it kills the
image of $g^*$ on $V\otimes V$. More formally the latter image is a
quotient of $V\otimes V$ and a subquotient of $E^{\otimes2}\otimes T$.
The resulting subspaces and maps are equivariant for the joint group,
since the two maps in \eqref{sup:inclusion} are Hodge or Galois maps.
The primitive exterior and symmetric squares are nontrivial irreducible
$\mathfrak{sp}(V)$-modules \cite[\S17]{supFH}, so both pullbacks
vanish. The inverse pairing line is deliberately left out. Duality
and the projection formula prove the Gysin statements.
\end{proof}

\begin{cor}[Finiteness of products in a prime divisor]\label{sup:finite}
Assume the large group condition of Theorem~\ref{sup:dwork}. A prime
divisor $Y\subset D_t^2$ passing its rank test contains only finitely
many products $A\times B$ of integral surfaces in $D_t$.
\end{cor}

\begin{proof}\label{proof:loc31}
Both projections of $Y$ dominate $D=D_t$, since otherwise one pullback
of $V$ vanishes by the first part of the preceding proof. Write
$Y=(S=0)$ of bidegree $(a,b)$. By the Lefschetz hyperplane theorem
and the exponential sequence, $\operatorname{Pic}(D)=\Z[\mathcal O(1)]$.
If $A\times B\subset Y$, choose $y\in B$ such that $S(\cdot,y)$
is nonzero. Otherwise $D\times B=Y$ by irreducibility and dimension.
Consequently $A$ occurs as a component of a divisor of degree $a$,
so $A$ has degree $d$ in the hyperplane generator with $1\le d\le a$.
Likewise $1\le e\le b$ for $B$.

For each such pair of degrees the integral divisors form open sets
in their projective linear systems. Indeed the nonintegral loci are
finite unions of proper images of multiplication maps of lower degrees.
The condition $A\times B\subset Y$ is closed there. In the two
section spaces of degrees $a,b$, the subspaces of sections vanishing
on $A,B$ are the images of multiplication by their equations in
degrees $a-d,b-e$. The ranks are constant by integrality of $D$.
Vanishing of the section $S$ in the tensor product of the two quotient
bundles is precisely the required condition, by restriction and
K\"unneth in degree zero.

Infinitely many pairs would therefore give a nonconstant algebraic
curve of such pairs. Normalize and complete the curve, take the closure
of the family of products and resolve its component dominating the
curve. Its general fibre maps onto $A\times B$. The image in $Y$ is
all of $Y$, since distinct integral fourfolds cannot all lie in a
proper closed subset of an integral fivefold. After resolving the
map to the chosen resolution of $Y$, the resulting morphism between
smooth fivefolds is dominant and generically finite. Its pullback is
injective by push-pull and the degree formula. Theorem~\ref{sup:curve}
annihilates the pullback of $K$ upstairs, contradicting
Theorem~\ref{sup:dwork}.
\end{proof}

\begin{cor}[Coefficient systems and symmetry]\label{sup:tensor}
Under the same group condition, let $S\ne0$ be a section of
$\mathcal O_{D^2}(a,b)$, $a,b>0$, with minimal expression
\[
 S=\sum_{j=1}^r u_j(x)v_j(y).
\]
If either rational coefficient map
$[u_1:\cdots:u_r]$ or $[v_1:\cdots:v_r]$ has image of dimension at
most one, then every prime component of $V(S)$ has zero projected
Gysin image on $K$. In particular this holds for $r\le2$. It also
holds for every equation semi-invariant under the full diagonal
symmetry group $H$ acting on the first factor if $a\le4$, or on
the second if $b\le4$. Such a section cannot support $K$.
\end{cor}

\begin{proof}\label{proof:loc32}
A component missing dominance in one factor contributes zero by the
restriction argument in Theorem~\ref{sup:curve}. For a component
dominating both, minimality makes both lists linearly independent.
A constant coefficient map would force $r=1$, which only gives
vertical and horizontal divisors. If the first image is a curve,
resolve the map of the component to its normalized image. Over a
general point $[c_1:\cdots:c_r]$ its first projection lies in the
closure of the corresponding fibre of the coefficient map, and its
second projection lies in the proper divisor $\sum c_j v_j=0$.
These inclusions persist on the resolved general fibre by taking
closures of the dense graph. Apply Theorem~\ref{sup:curve}. The other
map works in the same way. The last assertion on supports follows by
proper descent as in Theorem~\ref{sup:dwork}, since strata of dimension
at most four cannot supply the $(5,1)$ line.

For the symmetry assertion use the determinant-one diagonal lifts
of $H$ to act on homogeneous forms. The scalar kernel acts by a
fixed scalar in each degree, so the common eigenlines are well
defined projectively. For $1\le a\le4$ the monomials give a basis
without any quintic relation. Two exponents of sum $a$ give the
same character precisely if they differ modulo five by a constant
vector. Adding $j$ to all entries, $1\le j\le4$, and reducing to
$\{0,\ldots,4\}$ preserves the sum only if exactly $j$ entries
wrap round. Consequently
\[
 a\ge j(5-j)\ge4.
\]
Equality forces the two monomials to be $x_i^4$ and
$\prod_{k\ne i}x_k$. Every weight space thus has dimension at most
two. All $u_j$ belong to one such space by linear independence of
the $v_j$. This proves the assertion.
\end{proof}

The exclusion covers a common-root resultant of two homogeneous
binary forms depending separately on $x,y$, provided the resultant
is a nonzero section. Indeed on the incidence of a common root
$z\in\PP^1$, each fixed $z$ imposes separate equations. If a root
is fixed on a component mapping onto a divisor, one of the equations
at that root vanishes identically and the image is vertical or
horizontal. Otherwise the incidence varies over $\PP^1$ with both
equations nonzero at a general root. Its components mapping onto
a divisor have dimension five, and their resolutions satisfy
Theorem~\ref{sup:curve}. An equation identically zero for both
families at the same fixed root would give the zero resultant.

Symmetry can be imposed for existence with a degree cost. For a finite
group of automorphisms preserving $K$ and the two hyperplane classes,
the product of translates of a supporting equation is again supporting,
and its line is stable. Its bidegrees are multiplied by the order of
the group. This does not justify averaging the equation additively,
requiring primality of the product or imposing symmetry at the original
degrees. In particular the separate $H$-actions used above cannot be
replaced by the simultaneous action on both variables in that argument.

\subsection{Cubic equations and the projection of ordinary points}

At the first degree left by Proposition~\ref{sup:bound}, the
position of the singularity matters. For a smooth quintic
threefold $D\subset\PP^4$ and $x\in D$ define
\[
 j^i_x:H^0(\PP^4,\mathcal O(3))\longrightarrow
 \mathcal O_D(3)_x/\mathfrak m_x^{i+1}\mathcal O_D(3)_x,
 \qquad r_i(x)=\operatorname{rank} j^i_x.
\]
Both spaces for $i=4$ have dimension $35$. Put
\[
             C(D)=\{x\in D:r_4(x)<30\}.
\]
This is a closed determinantal locus. Indeed the target fibres
are those of the bundle of principal parts, locally free by
smoothness, and the map is evaluation modulo the indicated
power of the ideal of the diagonal. In particular the rank is
independent of the affine chart and the frame of $\mathcal O(3)$.

\begin{thm}[Cubic equations]\label{sup:cubictest}
For every smooth complex Dwork fibre $D=D_t$, including $t=0$,
one has $r_4\le30$ and $C(D)\subsetneq D$. If a divisor of
bidegree $(3,b)$ on $D\times D$ has an ordinary point $(x,y)$
of multiplicity at least six, then
\begin{equation}\label{sup:cubicplace}
 x\in\{r_4\le28\}\ \cup\
       \bigl(\{r_4\le29\}\cap\{r_5\le33\}\bigr)\subset C(D).
\end{equation}
The symmetric statement holds in bidegree $(a,3)$. Consequently
in bidegree $(3,3)$ all ordinary points contributing to the
scheme in Corollary~\ref{sup:jets} lie in $C(D)\times C(D)$.
No large group assumption enters these restrictions.
\end{thm}

\begin{proof}\label{proof:loc33}
Use the coordinates of Proposition~\ref{sup:bound} at $x$, now
with $n=3$. A cubic in the affine chart is an arbitrary polynomial
in $(z,u)$ of total degree at most three. The following five
linearly independent polynomials lie in $\ker j^4_x$:
\[
             u^3,\qquad u^2z_i\ (1\le i\le3),\qquad
             u(u-h_2).
\]
Indeed $u=h(z)$ has order at least two and $h-h_2$ has order
at least three. The degree-two term $u^2$ in the last polynomial
shows independence from the other four. This proves $r_4\le30$.

Suppose first $r_4=30$, so this list is a basis. If $h_2=0$,
$z_1^2u$ supplies a sixth independent polynomial. If $h_2\ne0$
and $h_3=h_2 L$ for a linear form $L$, the same is true of
$z_1(u-h_2-uL)$. Its order is at least five and its $z_1u$
term proves independence. Thus $h_2\ne0$ and $h_3$ is not a
linear multiple of $h_2$. The degree-five terms of the last
four basis elements are
\[
                   h_2^2 z_1,\quad h_2^2 z_2,\quad
                   h_2^2 z_3,\quad h_2h_3 .
\]
They are independent by cancellation of the nonzero polynomial
$h_2$. It follows that $\ker j^5_x=\C u^3$ and $r_5=34$.

We treat simultaneously $r_4=30$ and $r_4=29$ with $r_5=34$.
In both cases $\ker j^5_x=\C u^3$ and $h_2\ne0$, since
$h_2=0$ would put all $u^2z_i$ in this kernel. As in
Proposition~\ref{sup:bound} write the equation in the local
parameters $w_j$ at $y$ as
\[
 Q_0(z,h(z))+\sum_{j=1}^3 w_j Q_j(z,h(z))+O((w)^2).
\]
Each $Q_j$ is an affine cubic of degree at most three. The
ambient sections restrict surjectively by the hypersurface
sequence and $H^1(\PP^4,\mathcal O(b-5))=0$, followed by
K\"unneth for global sections. For multiplicity $k\ge6$ one has
$Q_0\in\ker j^5_x$ and $Q_j\in\ker j^4_x$ for $j>0$.
The degree-$k$ tangent equation $T$ on $\PP^5$ therefore
restricts on $\Pi=\{w=0\}$ to a multiple of $h_2^3$ if $k=6$,
and to zero if $k>6$, since $u^3$ has order exactly six.
All tangential derivatives vanish along the conic $h_2=0$.

For $k=6$ the normal derivatives on $\Pi$ are the degree-five
parts of $Q_j(z,h)$. The five listed polynomials yield parts
divisible by $h_2$. For $r_4=30$ all normal derivatives thus
vanish on the conic. For $r_4=29$ there is at most one additional
quintic form on the conic, up to scalars. It has a projective
zero there by the projective dimension theorem, including when
the conic is reducible or nonreduced. For $k>6$ the $Q_j$,
$j>0$, already belong to $\ker j^5_x$, and their degree-$(k-1)$
parts are zero or multiples of $h_2^3$. In every case $T$ has a
singular point on $\Pi$, contrary to ordinariness. As $u^3$
always belongs to $\ker j^5_x$, the remaining possibilities
are precisely those allowed by \eqref{sup:cubicplace}.

It remains to show that rank $30$ actually occurs on every
smooth Dwork fibre. We first give a smaller matrix for the
rank. Let $G=G_1+\cdots+G_5$ be the local defining equation in
four centred affine variables $v$, with homogeneous pieces
$G_i$ and $G_1\ne0$. Write $R_i=\C[v]_i$ and
$R_{\le j}=\bigoplus_{i=0}^j R_i$. Inside $R_{\le4}$ the
truncated ideal is the image of
\[
       R_{\le3}\longrightarrow R_{\le4},\quad
               P\longmapsto (GP)_{\le4}.
\]
The map is injective, since the lowest nonzero term of $P$
survives multiplication by $G_1$. The kernel of evaluation on
$R_{\le3}$ is the intersection of this image with $R_{\le3}$.
Projecting the image to $R_4$ thus gives
\[
 r_4=\operatorname{rank}\bigl(R_{\le3}\to R_4,\ 
                       P\mapsto (GP)_4\bigr).
\]
Here the source of the multiplication map and the space of
cubics both have dimension $35$. The term $G_1 R_3$ contributes
$20$ dimensions. Reducing modulo $G_1$ identifies the quotient
with ternary quartics. If $g_i$ is $G_i$ on the tangent
hyperplane and $B_j$ denotes ternary forms of degree $j$, then
\begin{equation}\label{sup:ternary}
           r_4=20+\dim\bigl(\C g_4+g_3 B_1+g_2 B_2\bigr).
\end{equation}

Work in $x_4=1$ with the other four coordinates nonzero.
Choose a complex number $\lambda\ne-2$ with
\[
       (7+\lambda)^5=3125\cdot6t^5\lambda,\qquad
       A=(1,2,3,\lambda),\qquad s=7+\lambda .
\]
The monic degree-five polynomial on the left after subtraction
has constant term $7^5$, so no root is zero and it cannot
equal $(\lambda+2)^5$. Such a choice exists even for $t=0$.
Take fifth roots $x_i^5=A_i$ for $0\le i\le3$ with
$5t\prod_{i=0}^3 x_i=s$. For $t\ne0$ the two sides have the
same nonzero fifth power, and multiplying one root by a fifth
root of unity arranges equality. At $t=0$ both vanish.
We have obtained a point on $D_t$. In relative increments
$x_i\mapsto x_i(1+v_i)$ its equation is
\[
     G=\sum_{i=0}^3 A_i(1+v_i)^5+1-s\prod_{i=0}^3(1+v_i).
\]
Since $5A_0-s=-(\lambda+2)$, the following parametrization of
$G_1=0$ is invertible onto that hyperplane:
\[
   v_0=\sum_{k=1}^3(5A_k-s)z_k,\qquad
   v_k=(\lambda+2)z_k\quad (1\le k\le3).
\]
It gives
\[
 g_d=\binom5d\sum_{k=0}^3 A_kv_k^d
       -s\!\!\sum_{\substack{I\subset\{0,1,2,3\}\\ |I|=d}}
                     \prod_{k\in I}v_k,\qquad d=2,3,4 .
\]
Evaluate the ten forms in \eqref{sup:ternary} on
$z=(1,i,j)$ for $i,j\ge0$ and $i+j\le4$, ordered first by $i$
and then by $j$, both increasing from zero. This evaluation
on ternary quartics is invertible. After dehomogenization the
basis $\binom{i}{a}\binom{j}{b}$, $a+b\le4$, gives a triangular
matrix with diagonal one in the same order. The $15$ by $10$
matrix $M$ has rows
\[
       \bigl(g_4,\ g_3(1,i,j),\ g_2(1,i,j,i^2,ij,j^2)\bigr),
\]
where the last two blocks mean scalar multiplication by
the evaluated forms.

For reproducibility we give the two minors used in the
polynomial calculation. Number rows from zero and use all
columns in the displayed order. The row sets are
\[
 \begin{split}
 I_1&=(0,1,2,3,4,5,6,7,9,10),\\
 I_2&=(1,3,4,5,6,8,9,10,12,13).
 \end{split}
\]
With $D_i=\det M_{I_i}$, exact division in $\Z[\lambda]$ gives
$D_i=(\lambda+2)^{11}U_i$. The following small certificate
also specifies the residue computation:
\[
 \deg U_1=\deg U_2=24,\qquad
 \bigl(\operatorname{lc}U_1,\operatorname{lc}U_2,
       \operatorname{Res}(U_1,U_2)\bigr)
             \equiv (89,8,17)\pmod {101}.
\]
One can repeat the determinant operations over $\F_{101}$ for
the last congruence. After division by the monic factor, take
the determinant of the $48$ by $48$ Sylvester matrix, with
the first $24$ rows the shifted descending coefficient lists
of $U_1$ and the next $24$ those of $U_2$. The nonzero residue
proves that the integer resultant is nonzero. Thus $U_1,U_2$
have no common complex root. Since $\lambda\ne-2$, at least
one minor is nonzero. Equation~\eqref{sup:ternary} gives the
required rank on the chosen point of every fibre.
\end{proof}

\begin{cor}\label{sup:cubiclines}
In Theorem~\ref{sup:cubictest}, suppose the second and third
terms $h_2,h_3$ of the graph at $x$ are relatively prime.
Then $D$ contains every line through $x$ whose tangent direction
belongs to the plane complete intersection $h_2=h_3=0$.
In particular there is at least one such line, and there are
six distinct lines if the intersection is transverse.
\end{cor}
\begin{proof}\label{proof:loc34}
Write a cubic vanishing to order at least five on the graph as
\[
 Q=c(u-h_2-h_3)+L(u-h_2)+B u+\alpha u^2+L' u^2+\beta u^3
\]
with $L,L'$ linear in $z$ and $B$ quadratic. This expression
follows by successively cancelling pure $z$ terms of degrees
zero through three. Order at least five imposes
\[
              c h_4+L h_3+(B+\alpha h_2)h_2=0.
\]
When $c=0$, coprimality and $\deg L<\deg h_2$ imply $L=0$
and $B=-\alpha h_2$. These solutions are precisely the five
polynomials in the proof of Theorem~\ref{sup:cubictest} and
their span. Thus $r_4\ge29$ and \eqref{sup:cubicplace} forces
$r_5\le33$. Among cubics with $c=0$ only multiples of $u^3$
have order at least six by the degree-five calculation there.
Hence a cubic of order at least six exists with $c\ne0$.
The displayed identity puts $h_4$ in $(h_2,h_3)$. Its
degree-five counterpart
\[
 c h_5+Lh_4+B h_3+2\alpha h_2 h_3+L'h_2^2=0
\]
puts $h_5$ in that ideal as well. The equation $G(z,0)$ of the
tangent hyperplane section is $-h(z)$ times a formal unit and
has degree at most five. All its homogeneous terms lie in
$(h_2,h_3)$. Consequently $G(az,0)=0$ for every scalar $a$
at each common direction, giving the full projective line by
closure. The length of the complete intersection is six by
B\'ezout.
\end{proof}

\subsection{A large interpolation defect with vanishing columns}\label{sup:counter}
The following family illustrates why the derivative in
Theorem~\ref{sup:dwork} is essential. It also supplies examples with
positive-dimensional singular loci outside the dimension-one
coefficient systems in Corollary~\ref{sup:tensor}.

\begin{prop}\label{sup:planes}
Fix any smooth $D=D_t$ and $a,b\ge3$. Let $S$ be general among
bihomogeneous forms of degrees $(a,b)$ involving only $x_0,x_1,x_2$
and $y_0,y_1,y_2$. Then $Y=V(S)\subset D^2$ is prime. Put
\[
 N_d=\binom{d+4}{4}-\binom{d-1}{4},\quad
 c_d=\binom{d-1}{2},\quad
 r_d=5\binom d3-c_d,\quad k_d=N_d-r_d ,
\]
with binomial coefficients zero when the lower index exceeds the
upper one. For its adjoint scheme $Z$ one has
\[
 \operatorname{rank}E_Z=N_aN_b-k_a k_b,\qquad
 \dim\operatorname{coker}E_Z=c_a k_b+k_a c_b,\qquad
 \sigma_x=\sigma_y=0
\]
for the displayed polynomial representatives. At $(3,3)$ the
coefficient matrix has rank ten, $E_Z$ has rank $264$ in a target
of dimension $326$, and neither added column raises the rank.
\end{prop}

\begin{proof}\label{proof:loc35}
The base $B=D\cap\{x_0=x_1=x_2=0\}$ consists of the five distinct
roots of $x_3^5+x_4^5=0$ on the coordinate line. At each point
$x_0,x_1,x_2$ in the frame $x_3=1$ are parameters by the nonvanishing
$x_4$-derivative. On $R=\operatorname{Bl}_B D$ the projection to
$\PP^2$ is a morphism, with each exceptional plane mapping
isomorphically onto $\PP^2$. Its fibres are connected. Indeed each is
the strict transform of the plane quintic obtained by fixing
$[x_0:x_1:x_2]$. This plane contains the base line and is not
contained in $D$ by the restriction to that line. The plane curve
is connected by intersection of plane components, and is smooth at
the five base points, where passage to the strict transform replaces
each point by its single tangent direction.

On $R^2$ the divided equation is the pullback of a general divisor
of type $(a,b)$ on $\PP^2\times\PP^2$. Bertini applied to the
base-point-free system on $R^2$ and on the finitely many exceptional
strata gives smoothness and transversality. The divisor downstairs
on the product of planes is smooth and connected by very ampleness
and Bertini. Its inverse image is connected by properness and
connectedness of the fibres, hence integral by smoothness. It is
the strict transform of $Y$, with no exceptional component. Since the
centres have codimension three and $Y$ is Cartier, this proves primality.

Each exceptional divisor in the first factor has discrepancy two
and total transform multiplicity $a$, and in the second factor the
multiplicity is $b$. Consequently
\[
 J=\mathcal I_B^{a-2}\boxtimes\mathcal I_B^{b-2},\qquad
 Z=(B_a\times D)\cup(D\times B_b),\qquad
 B_d=V(\mathcal I_B^{d-2}).
\]
Indeed powers of the ideals of the two centres intersect in their
product, as is seen in independent local coordinates, and exceptional
orders compute the corresponding orders of vanishing. Each first
partial of $S$ already belongs to $J$ by its two degrees in the
base ideals. This proves the assertion about the columns, also on the
nonreduced scheme.

Write $U_d=H^0(D,\mathcal O(d))$ and $W_d=H^0(B_d,\mathcal O(d))$.
Their dimensions are $N_d$ and $5\binom d3$. To compute the restriction
rank take the basis of degree-$d$ monomials with $x_4$-exponent below
five by monic division. Those with total degree $j\ge d-2$ in the
first three coordinates vanish on $B_d$. All remaining restrictions
are independent. In fact at the smallest $j$ in any relation, each
coefficient of the order-$j$ terms is a polynomial in $x_4$ of
degree at most four in the frame $x_3=1$, evaluated at five distinct
roots. Its vanishing at all five forces it to be zero. Hence
\[
 \operatorname{rank}(U_d\to W_d)
 =\sum_{j=0}^{d-3}\binom{j+2}{2}\min(5,d-j+1)
 =5\binom d3-\binom{d-1}{2}.
\]
For the scheme union the section space is the kernel of the
difference of restrictions
\[
 (W_a\otimes U_b)\oplus(U_a\otimes W_b)
       \longrightarrow W_a\otimes W_b .
\]
The rank of this difference is
$\dim W_a\,r_b+r_a\dim W_b-r_a r_b$ by intersecting the two tensor
subspaces. The kernel of $E_Z$ is the tensor product of the individual
restriction kernels, of dimension $k_a k_b$. Subtraction gives the
claimed cokernel. Finally the monomials in three chosen coordinates
remain independent on $D$ by surjectivity of the projection from $R$.
A general matrix of coefficients has maximal rank, namely ten for
two ternary cubic systems.
\end{proof}

\section{Torsion cycles in codimension two}\label{geo:torssec}

In this section Chow groups have integral coefficients over $\C$. We
write $A^2$ for the algebraically trivial subgroup and
$\operatorname{Griff}^2=\mathrm{CH}^2_{\rm hom}/A^2$.
We first isolate a cofinite-prime theorem. The argument for the
exceptional primes is given separately in Section~\ref{geo:fixedsec}.

\begin{prop}[Reduction to a single mirror]\label{geo:transfer}
Let $Z=\prod_{j=1}^rY_j$ be any product of original and mirror threefolds with parameters in a finite $S\subset\Q\setminus\{0,1\}$. Work over $\C$ with integral coefficients. For each of the three functors
\[
 T(Y)=\CH^2(Y)_{\rm tors},\qquad
 T_a(Y)=A^2(Y)_{\rm tors},\qquad G(Y)=\operatorname{Griff}^2(Y)_{\rm tors},
\]
the pullbacks by the projections $\pi_j$ give an isomorphism
\[
 \bigoplus_{j=1}^r F(Y_j)\xrightarrow{\ \sum_j\pi_j^*\ }F(Z)
 \qquad(F=T,T_a,G).
\]
For every $t\in S$ one has $T_a(W_t)=0$, $T_a(D_t)\simeq(\Q/\Z)^{200}$. The integral graphs induce
\[
 G(D_t)\ \underset{q^*}{\overset{q_*}{\rightleftarrows}}\ G(W_t),
 \qquad q_*q^*=[125],\qquad q^*q_*=[125].
\]
In particular $q_*$ is an isomorphism on the $p$-primary parts for every $p\ne5$.
\end{prop}
\begin{proof}\label{proof:loc36}\phantomsection\label{idx:st13}
The integral cohomology is torsion-free by Proposition~\ref{VI:G} and
integral weak Lefschetz and duality for the hypersurface. In particular, if $nz=0$ then $n\operatorname{cl}(z)=0$ in $H^4(Y,\Z(2))$, so every torsion class in $\mathrm{CH}^2$ is homologically trivial.
The Abel--Jacobi map on $\mathrm{CH}^2_{\rm tors}$ is injective. Indeed the second Bloch map on $p$-primary torsion is injective by Merkurjev--Suslin, as recalled in the proof of \cite[Proposition~A.27]{Mur}. On homologically trivial torsion it agrees with Abel--Jacobi by Bloch's comparison \cite[Remark~A.11 and (A.5)]{Mur}. In our situation $H^4$ is torsion-free, so the target identifies with $H^3(Y,\Z(2))\otimes\Q_p/\Z_p$ by the coefficient sequence. To identify this target, let $\Lambda_Y=H^3(Y,\Z(2))$. Hodge symmetry in odd degree gives $H^3(Y,\C)=F^2\oplus\overline{F^2}$, so the projection from $H^3(Y,\mathbb R(2))$ to the quotient by $F^2$ is a real isomorphism. For the corresponding quotient torus this gives
\[
 J^3(Y)[p^n]\simeq p^{-n}\Lambda_Y/\Lambda_Y,\qquad
 J^3(Y)[p^\infty]\simeq\Lambda_Y\otimes_{\Z}\Q_p/\Z_p .
\]
The comparison is functorial for integral correspondences preserving degree. The argument applies to every factor and to the product, which has torsion-free cohomology by the integral K\"unneth theorem.

We also need $A^2(Y)_{\rm tors}\simeq J_a^3(Y)(\C)_{\rm tors}$. Injectivity follows from what was just proved. For surjectivity, algebraic equivalences are generated by differences of fibres over smooth curves. The resulting correspondences induce homomorphisms of their Jacobians into $J_a^3$. Their images span it by definition, and finitely many suffice. A sum of connected abelian subvarieties of maximal dimension cannot be enlarged by another such subvariety. The product homomorphism $B'\to J_a^3$ from these Jacobians is surjective. A complementary abelian subvariety to the connected kernel maps isogenously onto $J_a^3$ by Poincar\'e reducibility. A lift through that isogeny of any torsion point is torsion since a multiple lies in the finite kernel. The corresponding degree-zero divisor classes on the curves are torsion in their Chow groups and push to torsion in $A^2(Y)$. Thus no surjectivity on torsion is being inferred from surjectivity on complex points alone.
Since $A^2$ is divisible, each torsion class of the quotient admits a
torsion lift. If $nz\in A^2$, subtract an $n$-th part of $nz$ in $A^2$.
Divisibility follows by representing algebraic equivalences via
degree-zero divisors on curves. We obtain a functorial injection
\[
 \operatorname{Griff}^2(Y)_{\rm tors}
 \lhook\joinrel\longrightarrow
 (J^3(Y)/J_a^3(Y))(\C)_{\rm tors}
\]
for the varieties in question.

If the Abel--Jacobi image of a torsion lift belongs to $J_a^3$, the torsion surjectivity just proved produces an algebraically trivial torsion class with the same image. Their difference vanishes by injectivity, proving the asserted injection. Two torsion lifts differ by an element of $A^2_{\rm tors}$, which proves independence of the lift.

For brevity put $T(Y)=\CH^2(Y)_{\rm tors}$, $T_a(Y)=A^2(Y)_{\rm tors}$ and $G(Y)=\operatorname{Griff}^2(Y)_{\rm tors}$. The argument has given a natural diagram with exact rows
\[
\begin{array}{ccccccccc}
0&\to&T_a(Y)&\to&T(Y)&\to&G(Y)&\to&0\\
 &&\downarrow\wr&&\downarrow&&\downarrow\\
0&\to&J_a^3(Y)_{\rm tors}&\to&J^3(Y)_{\rm tors}&\to&
 (J^3(Y)/J_a^3(Y))_{\rm tors}&\to&0.
\end{array}
\]
For the rightmost surjectivity in the bottom row, lift a point killed by $n$ to $y$, and subtract a solution of $nz=ny$ in the subtorus. The two remaining vertical maps are injections. All maps to Jacobians commute with integral correspondences of relative degree zero by functoriality of Abel--Jacobi. In the application to products we also use its pullback functoriality.

Write $Y_j$ for the factors, $\pi_j$ for their projections and $\iota_j$ for their inclusions at fixed complex points of the other factors. Torsion-freeness rules out all Tor terms in integral K\"unneth. Since $H^1(Y_j)=0$, only one positive degree can occur in degree three. Consequently
\[
 \sum_j\pi_j^*\iota_j^*=1\quad\text{on }H^3(Z,\Z)
 \quad\text{and on }J^3(Z).
\]
For $z\in T(Z)$, the cycle $z-\sum_j\pi_j^*\iota_j^*z$ is torsion and has Abel--Jacobi image zero. Hence it vanishes. Conversely $\iota_k^*\pi_j^*=\delta_{kj}$ in codimension two as the off-diagonal maps factor through $\CH^2(\mathrm{pt})=0$. These maps preserve algebraic equivalence. The same decomposition therefore holds on $T_a$ and, by the top row, on $G$. The left vertical isomorphism and Theorem~\ref{geo:aj} give the two values of $T_a$.

On the quotients of Jacobians let $\phi$ be induced by $q_*$ and $\psi$ by $q^*$. By Proposition~\ref{VI:G} the two cohomological composites are
\[
 q_*q^*=125\,1_{V_t},\qquad q^*q_*=125\,1_{V_t}\oplus0_{M_t}.
\]
The real subspace associated with $M_t$ defines precisely $J_a^3(D_t)$. Thus $\phi\psi$ and $\psi\phi$ equal $[125]$ on the quotient tori. Indeed equality on the rationalized lattices implies equality on their real spans, which determine homomorphisms of tori. By the right vertical injections the two identities descend to $G$. For $p\ne5$ an inverse on $p$-primary torsion is $125^{-1}\psi$, with $125^{-1}$ taken in $\Z_p$. We have used no equality of integral Chow correspondences.
\label{idx:en13}\end{proof}

\begin{lem}[Restriction at a fixed prime]\label{geo:fixed}
Let $W=W_t$ be a smooth mirror defined over $\Q$, let $p$ be any prime and put $F=\C(W)$, $\Lambda=H^3_{\rm\acute et}(W_\C,\Z_p(2))$. Suppose that $H^*(W_\C,\Z)$ is torsion-free and the action of $G_\Q$ on $\Lambda_{\Q_p}$ is absolutely irreducible. For $n\ge1$ write
\begin{equation}\label{geo:res}
 \rho_n:H^3_{\rm\acute et}(W_\C,\Z/p^n(2))
 \longrightarrow H^3(F,\Z/p^n(2)).
\end{equation}
Assume that some $\rho_n$ is nonzero. Define
\[
 n_0=\min\{n\ge1:\rho_n\ne0\},\qquad
 a=\min\{a\ge0:p^a\operatorname{End}_{\Z_p}(\Lambda)
                  \subset\Z_p[\rho(G_\Q)]\},
\]
where $\rho$ is the integral Galois representation. Then $a$ exists and there are integers $0\le d_1\le\cdots\le d_4$ with $d_1=n_0-1$ and $d_4-d_1\le a$ such that
\[
 \begin{aligned}
 \CH^2(W_\C)[p^\infty]&\simeq\bigoplus_{j=1}^{4}\Z/p^{d_j},\\
 \operatorname{im}\rho_m&\simeq
       \bigoplus_{j=1}^{4}\Z/p^{\max(0,m-d_j)}\qquad(m\ge1).
 \end{aligned}
\]
Here $\Z/p^0=0$. In particular the Chow group displayed above is finite, and vanishes if $n_0=1$ and $\Lambda/p\Lambda$ is irreducible as a $G_\Q$-module.
\end{lem}

\begin{proof}\label{proof:loc37}\phantomsection\label{idx:st14}
By the codimension-two torsion theorem, in the form of
Patel--Ravindra,
Theorem~2.5 \cite{PR}, the group in question identifies with
\[
 T=\ker\left(
 H^3_{\rm \acute et}(W_{\C},\Q_p/\Z_p(2))
       \longrightarrow H^3(F,\Q_p/\Z_p(2))\right).
\]
Indeed coniveau one with these coefficients is the kernel at the generic
point by continuity. The source is $\Lambda\otimes\Q_p/\Z_p$, by
torsion-freeness in degree four. This kernel is stable under $G_\Q$ since
each automorphism of $\overline{\Q}$ extends to $\C$, and the action
on the source is the usual one by algebraically closed base change.

In the stability argument the choice of extension may change the open on which a class vanishes. Restriction to the generic point commutes with the induced automorphism of the field of rational functions. The source action depends only on the automorphism of $\overline{\Q}$ by proper base change and invariance under extension of algebraically closed fields. Thus the kernel, defined over the complex function field, is nevertheless a $G_\Q$-submodule.

The finite-level target in \eqref{geo:res} injects into the infinite-level
target since $H^2(F,\Q_p/\Z_p(2))$ is divisible by $p$. Indeed, by
Merkurjev--Suslin \cite{MS}
the classes at every finite level are sums of symbols and lift under
reduction from the next level. For $D=\Q_p/\Z_p(2)$ the multiplication sequence gives
\[
 0\to H^2(F,D)/p^nH^2(F,D)
 \longrightarrow H^3(F,\Z/p^n(2))
 \longrightarrow H^3(F,D)[p^n]\to0.
\]
The left term vanishes by divisibility. The analogous map on $W_\C$ identifies its source with $p^{-n}\Lambda/\Lambda$ by torsion-freeness in degrees three and four. Naturality identifies the kernel of $\rho_n$ with $T[p^n]$. In particular $T$ does not contain the entire subgroup killed
by $p^n$. When $n=1$ residual irreducibility now gives $T[p]=0$.

Here the transition from level $n$ to $n+1$ inside $\Q_p/\Z_p(2)$ is induced by multiplication by $p$ on the integral Tate lattice. If a class at level $n$ lifts under reduction, its image in the direct limit is $p$ times the image of that lift. This explains the divisibility assertion without confusing the two coefficient maps. For $W$, $H^4$ torsion-free identifies the finite source with $\Lambda/p^n$ and its injection into $\Lambda\otimes\Q_p/\Z_p$ sends $v$ to $p^{-n}v$. Nonzero generic restriction at that level therefore gives a class outside $T$. A nonzero $p$-primary torsion group always has nonzero $p$-torsion.

Let $B$ be the $\Z_p$-span of the Galois image in $\operatorname{End}(\Lambda)$. It is a subalgebra because the image is a group. The stability of $T$ under this integral span follows elementwise. On an element of order dividing $p^m$, each scalar in $\Z_p$ acts through $\Z/p^m$, so finite $\Z_p$-linear combinations of Galois operators preserve $T$. After scalar extension to $\overline{\Q}_p$, Burnside's theorem and absolute irreducibility identify the span with the full matrix algebra. Its dimension over $\Q_p$ is therefore $16$. The integral quotient by $B$ is finitely generated torsion, proving existence of $a$. Write an element of order $p^s$ of $T$ as $p^{-s}v\bmod\Lambda$ with $v$ primitive. For each $w\in\Lambda$ choose an integral matrix $E$ sending $v$ to $w$ by extending $v$ to a basis. Stability under $p^a E$ gives
\[
 p^{a-s}\Lambda+\Lambda\ \subset\ \widetilde T,\qquad
 \widetilde T=\{x\in\Lambda_{\Q_p}:x\bmod\Lambda\in T\}.
\]
If $s\ge a+n_0$, all of $p^{-n_0}\Lambda/\Lambda$ would be in $T$. This contradicts the nonzero restriction at $n_0$. Hence $T$ has exponent dividing $p^{a+n_0-1}$ and is finite as a subgroup of the corresponding torsion in $(\Q_p/\Z_p)^4$.

Diagonalize $\Lambda\subset\widetilde T$. In a basis $u_j$ of $\Lambda$ one has $\widetilde T=\bigoplus_j p^{-d_j}\Z_p u_j$. At level $m$ the kernel and image of \eqref{geo:res} are respectively
\[
 \frac{p^{-m}\Lambda\cap\widetilde T}{\Lambda}
  =\bigoplus_j\frac{p^{-\min(m,d_j)}\Z_pu_j}{\Z_pu_j},
 \qquad
 \frac{p^{-m}\Lambda}{p^{-m}\Lambda\cap\widetilde T}.
\]
The first equality uses the injectivity at the generic point proved above. The second quotient gives the stated image and first nonvanishing occurs exactly at $m=d_1+1$. The exponent bound gives $d_4\le a+d_1$.
\label{idx:en14}\end{proof}

\begin{cor}[The fixed-prime alternative]\label{VI:alternative}
Let $W,p,\Lambda$ satisfy the cohomological and irreducibility hypotheses of Lemma~\ref{geo:fixed}, without imposing nonvanishing of \eqref{geo:res}. With $T=\CH^2(W_\C)[p^\infty]$ and $a$ as in that lemma, exactly one of the following alternatives holds.
\begin{enumerate}[label=(\roman*)]
\item Some $\rho_n\ne0$, and $T$ is finite with elementary divisors as in Lemma~\ref{geo:fixed}.
\item All $\rho_n=0$, and the Bloch map identifies $T$ with $\Lambda\otimes\Q_p/\Z_p\simeq(\Q_p/\Z_p)^4$.
\end{enumerate}
Suppose $W$ has good ordinary reduction over a finite extension $K/\Q_p$ of absolute ramification index $e$. If the special fibre has torsion-free crystalline cohomology, or if
\[
 3<\frac{p-1}{\gcd(e,p-1)},
\]
then (i) holds with $n_0=1$, $p^aT=0$ and $|T|\le p^{3a}$. In particular the numerical hypothesis suffices over $\Q_p$ for every $p\ge5$.
\end{cor}
\begin{proof}\label{proof:loc38}\phantomsection\label{idx:st15}
Put $D=\Q_p/\Z_p(2)$. Using both coefficient identifications in Lemma~\ref{geo:fixed} gives a diagram with exact rows
\[
 \begin{array}{ccccc}
 0\to T[p^n]&\longrightarrow&p^{-n}\Lambda/\Lambda
      &\xrightarrow{\ \rho_n\ }&H^3(F,\Z/p^n(2))\\
 \downarrow&&\downarrow&&\downarrow\\
 0\to T&\longrightarrow&\Lambda_{\Q_p}/\Lambda
      &\longrightarrow&H^3(F,D).
 \end{array}
\]
The right vertical arrow is injective and the middle column exhausts its lower term as $n$ increases. Thus if every $\rho_n$ vanishes, every element of $\Lambda_{\Q_p}/\Lambda$ belongs to $T$. This group is infinite since $\operatorname{rk}\Lambda=4$. Otherwise Lemma~\ref{geo:fixed} gives finiteness. This proves the dichotomy.

For the ordinary case choose a smooth proper model over the ring of integers of the indicated local field $K$, with special fibre $Y$. The relative top exterior power of differentials is locally free. Upper semicontinuity gives
\[
 h^0(Y,\Omega_Y^3)\ge h^0(W_K,\Omega^3_{W_K})=1.
\]
The valuation ring is complete with perfect residue field. Ordinary reduction gives hypothesis (i) of Bloch--Esnault \cite[Theorem~1.2]{BE}. The two alternatives in the statement are exactly their hypothesis (ii) for a threefold. The inequality just proved for the top forms is hypothesis (iii). If $K=\Q_p$ then $e=1$ and the numerical condition reduces to $3<p-1$. Their conclusion in degree three is nonvanishing of restriction to the geometric function field with $\Z/p$ coefficients. The algebraic closure of $K$ and $\C$ are algebraically closed of characteristic zero and transcendence degree the continuum, so an abstract field isomorphism transports this assertion to $W_\C$. Trivialize the twist over that field. Hence $n_0=1$, and the elementary divisors satisfy
\[
 d_1=0,\qquad 0\le d_2\le d_3\le d_4\le a,\qquad
 \log_p|T|=\sum_{j=2}^4d_j\le3a .
\]
Thus at most three generators are required and the exponent divides $p^a$. No irreducibility modulo $p$ is needed for this bound.
\label{idx:en15}\end{proof}

\begin{prop}[Restrictions to divisors]\label{VI:topo}
Let $X$ be a smooth connected projective complex threefold with $H^3(X,\Z)$ and $H^4(X,\Z)$ torsion-free and $N^1H^3(X,\Q)=0$. For every reduced divisor $D\subset X$, possibly singular or reducible, put
\[
 R_D=\operatorname{im}\big(H^3(X,\Z)\xrightarrow{\rm res}H^3(D,\Z)\big).
\]
These groups are finite. With the directed set of reduced divisors ordered by inclusion and transition maps dual to restriction $R_{D'}\twoheadrightarrow R_D$ for $D\subset D'$, one has
\[
 \operatorname{Griff}^2(X)_{\rm tors}\simeq
 \varinjlim_D\operatorname{Hom}(R_D,\Q/\Z).
\]
The left side is finite if and only if $\sup_D|R_D|<\infty$, and has zero $p$-primary part precisely when $p\nmid|R_D|$ for every $D$. If it is finite, some reduced divisor $D_0$ realizes the entire dual and $R_{D'}\to R_{D_0}$ is an isomorphism for every $D'\supset D_0$.
\end{prop}
\begin{proof}\label{proof:loc39}\phantomsection\label{idx:st16}
The general comparison of \cite[Theorem~A]{ACMV} with $n=1$ gives $J_a^3(X)=0$ because its first cohomology identifies with $N^1H^3(X,\Q)(1)$. Only this comparison is needed for the present $X$. The injectivity on Chow torsion and surjectivity from algebraic torsion onto $J_a^3(X)_{\rm tors}$ in Proposition~\ref{geo:transfer} use torsion-freeness only in degrees three and four. The divisibility and torsion argument of Proposition~\ref{geo:transfer} identifies Griffiths torsion with Chow torsion. Apply the same codimension-two theorem as in Lemma~\ref{geo:fixed}, for every prime. By finite-coefficient comparison and passage to direct limits, after trivializing twists on $\C$ the answer is the union of the kernels of
\[
 H^3(X,\Q/\Z)\to H^3(U,\Q/\Z),\qquad U=X\setminus D.
\]
These opens are cofinal as any proper closed subset lies in a divisor. Since $\Q/\Z$ is injective, universal coefficients identify each kernel with the dual of $H_3(X,\Z)/\operatorname{im}H_3(U,\Z)$. Indeed exactness of $\operatorname{Hom}(-,\Q/\Z)$ gives the equality
\[
 \begin{aligned}
 &\ker\big(\operatorname{Hom}(H_3(X),\Q/\Z)
               \longrightarrow\operatorname{Hom}(H_3(U),\Q/\Z)\big)\\
 &\hspace{20mm}=
 \operatorname{Hom}\big(H_3(X)/\operatorname{im}H_3(U),\Q/\Z\big)
 \end{aligned}
\]
using integral homology. We identify the quotient on the right with $R_D$ integrally.

For the integral duality step, take a triangulation of the compact real manifold compatible with the algebraic subset $D$, or a closed regular neighbourhood of that subcomplex. Excision and Poincar\'e--Lefschetz duality on the neighbourhood identify the relative group with $H^3(D,\Z)$. Under cap product with the fundamental class the map $H_3(X,\Z)\to H_3(X,U;\Z)$ becomes restriction of cohomology in degree three. Exactness gives the asserted image quotient, including its torsion. Over $\Q$ the dual of $H_3(U)\to H_3(X)$ is injective on cohomology by $N^1=0$. The cokernel on integral homology therefore has rank zero and is a quotient of a finitely generated group. If $D\subset D'$ the map $R_{D'}\to R_D$ is surjective since both are images from $X$. Passing to the duals preserves the orders of finite groups and gives the indicated directed system. This reasoning does not replace a singular divisor by its resolution.
Explicitly the relevant square is
\[
\begin{array}{ccc}
H^3(X,\Z)&\xrightarrow{\rm res}&H^3(D,\Z)\\
\downarrow\wr&&\downarrow\wr\\
H_3(X,\Z)&\longrightarrow&H_3(X,X\setminus D;\Z).
\end{array}
\]
The orders in this directed system are bounded exactly when the union is finite. Indeed if they are bounded, choose a member of maximal order. A common upper member for it and any other must coincide with it by injectivity and equality of orders. Cauchy's theorem applied to the finite members gives the test for $p$-torsion. For finite Griffiths torsion choose a finite generating set of the union and one divisor supporting each generator. Their reduced union $D_0$ suffices for all generators. For $D'\supset D_0$ the injection on duals is then onto, so the original surjection is an isomorphism. In particular each $R_D$ is a quotient of $R_{D_0}$ by passing first to $D\cup D_0$. This gives simultaneous control of the elementary divisors at all primes, without claiming an explicit equation for $D_0$.
\label{idx:en16}\end{proof}

\begin{thm}[Uniformity in the powers]\label{geo:cofinite}
Fix a finite nonempty set $S\subset\Q\setminus\{0,1\}$. Assume the arithmetic conclusion of Theorem~\ref{VI:arith} at every prime for these parameters. There exists a finite set $E(S)$ of primes containing $5$ such that, for every choice of integers $m_t,n_t\ge0$, every $p\notin E(S)$ and $Z=\prod_{t\in S}(D_t^{m_t}\times W_t^{n_t})$,
\[
 \begin{aligned}
 \operatorname{Griff}^2(Z_\C)[p^\infty]&=0,\\
 \CH^2(Z_\C)[p^\infty]&=A^2(Z_\C)[p^\infty]
       \simeq(\Q_p/\Z_p)^{200\sum_t m_t}.
 \end{aligned}
\]
In particular $\CH^2(W_{t,\C})[p^\infty]=0$ for every $t\in S$ and $p\notin E(S)$.
\end{thm}
\begin{proof}\label{proof:loc40}\phantomsection\label{idx:st17}
Fix one label. The compatible system is the rank-four degree-three cohomology itself, with coefficient field $\Q$ and with finitely many bad places removed, independently of $p$. For a good prime $v\ne p$ let $\Phi_v$ be geometric Frobenius. The factor in degree three is determined by
\[
 Z(W_{t,\F_v},T)=
 \prod_{j=0}^6\det(1-T\Phi_v\mid H^j_{\rm\acute et}
 (W_{t,\overline{\F}_v},\Q_p))^{(-1)^{j+1}} .
\]
The reciprocal roots in degree $j$ have absolute value $v^{j/2}$ at every complex embedding. The degree-three factor therefore has no cancellation with even degrees, and its set of reciprocal roots, with multiplicities, is Galois invariant and independent of $p$. This supplies the rational characteristic polynomials of the weakly compatible system. The Hodge numbers and the de Rham and crystalline assertions follow by the smooth proper comparison theorems, with crystalline comparison only at good reduction \cite{Sch,BMS}. The symplectic pairing is perfect by Poincar\'e duality and complex conjugation has multiplier $-1$. Thus regularity, total oddness and the alternating polarization are explicit. Its Hodge--Tate numbers are $0,1,2,3$ in the convention in which $\Q_p(-1)$ has weight one. Its alternating pairing has multiplier $\chi_p^{-3}$, for $\chi_p$ the cyclotomic character. Absolute irreducibility at every coefficient prime implies in particular the irreducibility requirement for the system in \cite[Corollary~5.4.2]{BLGGT}. By \cite[Corollary~5.4.3(2)]{BLGGT} the system is strictly pure. Under the definition of strict purity in \cite[\S5.1]{BLGGT} this includes strict compatibility. In particular, for every finite place $v$, even of bad reduction, there is one Weil--Deligne datum $\mathrm{WD}_v$ whose base change gives
\[
 \mathrm{WD}\!\left(V_{t,\Q_p}|_{G_{\Q_v}}\right)^{F\text{-}\mathrm{ss}}
 \qquad(p\ne v)
\]
up to isomorphism after identifying the algebraic coefficient closures. Since the coefficient field is $\Q$, there is no choice of embedding on that field. This is the independence required in \cite[Definition~2.1(d)]{Hui}. Good Frobenius polynomials by themselves would not supply it. Part~(ii) of \cite[Theorem~1.2]{Hui} now applies. The system is over $\Q$, has rank four and distinct weights, and is fully symplectic at one prime by Theorem~\ref{VI:arith}. If $c$ denotes complex conjugation then $\chi_p(c)^{-3}=-1$, the required oddness condition. It follows that for all sufficiently large $p$ the semisimplified residual image contains a conjugate of $\Sp_4(\F_p)$. To see absolute irreducibility let $0\ne v$ belong to an invariant subspace over $\overline{\F}_p$. For each $u\in\F_p^4$ the transvection $T_u$ gives
\[
 T_u(v)-v=\langle v,u\rangle u .
\]
Thus $u$ belongs to the subspace whenever $\langle v,u\rangle\ne0$. Choose one such $u_0$ by nondegeneracy. Every $u$ pairing to zero is the difference $(u+u_0)-u_0$ of two vectors pairing nontrivially. The subspace contains the whole rational basis. If the actual reduction had a proper nonzero submodule, its semisimplification would have at least two composition factors.

Since $h^{3,0}(W_t)=1$,
Farb--Kisin--Wolfson,
Corollary~2.2.15 \cite{FKW} gives nonzero restriction \eqref{geo:res} at $n=1$
for all sufficiently large primes. Tate twists are constant over $\C$.
Apply Lemma~\ref{geo:fixed} and Proposition~\ref{geo:transfer}, excluding
five and taking the finite union of the exceptional sets of the
individual mirrors.

For this use of \cite[Corollary~2.2.15]{FKW}, take the boundary empty and degree three. The lower bound on the dimension of the restriction image is $h^{0,3}=1$. Together with irreducibility of the residual lattice this gives vanishing of mirror Chow torsion at each such $p$. The transfer then kills the corresponding Griffiths torsion on each original factor. The direct-sum calculation and the computed abelian dimensions give both assertions with the same exceptional set, regardless of the number of copies.
In detail let $E_t^{\rm im}$ be the exceptional set for the residual image and $E_t^{\rm res}$ that for the restriction bound. The set used for every power is
\[
 E=\{5\}\cup\bigcup_{t\in S}(E_t^{\rm im}\cup E_t^{\rm res}).
\]
The formulation in \cite[Corollary~2.2.15]{FKW} already uses the generic point. Equivalently, it suffices to bound restriction to each dense open uniformly in the open. If the generic map had rank zero, a finite basis would vanish on a common dense open by continuity and intersection, contrary to the bound. This argument also explains why the finite coefficient field and finite-dimensional source cause no loss on passage to the generic point.
More explicitly, for any basis $v_1,\ldots,v_4$ of the source
at level one, if all its images in the direct limit vanished there
would be opens $U_j$ with $v_j|_{U_j}=0$. Then
\[
 U=\bigcap_{j=1}^4U_j\ne\varnothing,\qquad
 \operatorname{rk}\big(H^3(W_\C,\F_p)\longrightarrow
                       H^3(U,\F_p)\big)=0<1.
\]
Here irreducibility of the variety guarantees nonemptiness and the
last strict inequality contradicts the uniform lower bound.
\label{idx:en17}\end{proof}

\section{A separate argument at the exceptional primes}\label{geo:fixedsec}

The large-prime result of \cite[Corollary~2.2.15]{FKW} is already a statement at level one. For a specified prime one can instead use the growth of the image with the level. This distinction is necessary in the torsion application. A positive rank at the generic point rules out a full divisible summand, even if a first reduction gives no information. The exponent of $p$ is allowed to grow. The Zariski open on which a class vanishes modulo $p^n$ may vary with $n$. Write $C=\widehat{\overline{\Q}_p}$ and $\mathcal O=\mathcal O_C$. Throughout we use the pro-\'etale topology with the corrected covering families recalled in \cite[\S5, including footnote~10 and Definition~5.4]{BMS}. In particular $\widehat{\mathcal O}^+=\varprojlim_r\mathcal O^+/p^r$ and $\widehat{\mathcal O}=\widehat{\mathcal O}^+[1/p]$ on the same site in both comparisons.

\begin{lem}[Compatibility of the two restriction maps]\label{VI:BT}
Let $p$ be a prime, $C=\widehat{\overline{\Q}_p}$ and $X/C$ smooth projective. For every $i\ge0$ there is a natural map
\[
 \theta_X:H^i_{\rm\acute et}(X,\Z_p)\longrightarrow
 H^i_{\rm pro\acute et}(X^{\rm an},\widehat{\mathcal O}^+)
\]
with the following properties for every Zariski open $U\subset X$ and analytic open $T'\subset U^{\rm an}$.
\begin{enumerate}[label=(\roman*)]
\item For every $n\ge1$ and every $x$ in the source,
\[
 (x\bmod p^n)|_U=0\ \text{in }H^i_{\rm\acute et}(U,\Z/p^n)
 \ \Longrightarrow\
 \rho_n\big(\theta_X(x)|_{T'}\big)=0 ,
\]
where $\rho_n$ is induced by the sheaf map
$\widehat{\mathcal O}^+\to\widehat{\mathcal O}^+/p^n$ on $T'$.
\item Extension of scalars from $\Z_p$ to $C$ followed by passage to $\widehat{\mathcal O}$ gives the first arrow in
\[
 H^i_{\rm\acute et}(X,\Z_p)\otimes C
 \xrightarrow{\ \sim\ } H^i_{\rm pro\acute et}(X^{\rm an},\widehat{\mathcal O})
 \xrightarrow{\ e_X^i\ }\ H^0(X^{\rm an},\Omega^i)(-i).
\]
The Hodge--Tate edge $e_X^i$ is surjective. The edge on $\widehat{\mathcal O}$-cohomology commutes with restriction to $T'$ and takes cup products to exterior products.
\end{enumerate}
\end{lem}
\begin{proof}\label{proof:loc41}\phantomsection\label{idx:st18}
\emph{The algebraic class and its reductions.}
Write $A=X^{\rm an}$ and $\nu:A_{\rm pro\acute et}\to A_{\rm\acute et}$ for the projection. Proper finite-coefficient comparison is Huber's theorem as stated in \cite[Theorem~3.12]{Sch} for $\F_p$ and target a point. The map is pullback to the analytification. The exact sequences
\[
 0\longrightarrow\Z/p^{n-1}\xrightarrow{\ p\ }\Z/p^n
 \longrightarrow\F_p\longrightarrow0,\qquad n>1,
\]
give comparison for $\Z/p^n$ by induction on $n$ in all degrees, using naturality and the five lemma. Let $b_n$ be this pullback followed by pullback along $\nu$. As in the proof of \cite[Theorem~3.20]{Sch}, the continuous system on $A$ is computed on the pro-\'etale site with coefficients $\widehat{\Z}_p$. More explicitly, the comparison with continuous cohomology gives the limit sequence
\[
 \begin{aligned}
 0\longrightarrow &\varprojlim\nolimits_n^{1}
       H^{i-1}_{\rm\acute et}(A,\Z/p^n)
 \longrightarrow H^i_{\rm pro\acute et}(A,\widehat{\Z}_p)\\
 &\longrightarrow \varprojlim_n H^i_{\rm\acute et}(A,\Z/p^n)
 \longrightarrow0 .
 \end{aligned}
\]
The left term vanishes. For each fixed level the images from higher levels form a descending sequence of subgroups in a finite group and eventually stabilize. Thus the identification
\[
 H^i_{\rm\acute et}(X,\Z_p)\xrightarrow{\sim}
 H^i_{\rm pro\acute et}(A,\widehat{\Z}_p)
\]
has reduction $b_n(x\bmod p^n)$ at every level. Composing with the coefficient inclusion $\widehat{\Z}_p\to\widehat{\mathcal O}^+$ defines $\theta_X$. This construction only compares the proper spaces.

On the pro-\'etale site the square of coefficient sheaves
\[
 \begin{array}{ccc}
 \widehat{\Z}_p&\longrightarrow&\widehat{\mathcal O}^+\\
 \downarrow&&\downarrow\\
 \Z/p^n&\longrightarrow&\widehat{\mathcal O}^+/p^n
 \end{array}
\]
commutes before taking any cohomology or localization. Apply cohomology and restrict to $T'$. Equivalently, writing $j:T'\hookrightarrow X^{\rm an}$ and $\rho_n$ for reduction on cohomology, we have
\[
 \begin{split}
 \rho_n j^*\theta_X(x)
 &= (\Z/p^n\to\widehat{\mathcal O}^+/p^n)_*
             j^* b_n(x\bmod p^n)\\
 &= (\Z/p^n\to\widehat{\mathcal O}^+/p^n)_*
             b_{n,T'}((x\bmod p^n)|_U),
 \end{split}
\]
where $b_{n,T'}$ denotes the pullback through $T'\subset U^{\rm an}$. The lower-left value of $x$ is the pullback of its algebraic reduction, first to $U$, then to $U^{\rm an}$, then to $T'$ and the pro-\'etale site. This follows by functoriality of pullback of the finite constant sheaf through the two open immersions and the morphism of sites. Its vanishing gives (i). In particular no inverse comparison is used on a nonproper open, and the argument does not assert that an almost isomorphism detects integral zero classes.

\smallskip
\noindent\emph{The rational edge.}
For (ii), the proof of \cite[Theorem~3.20]{Sch} uses the coefficient maps at all finite levels. It gives an almost isomorphism
\[
 H^i_{\rm pro\acute et}(A,\widehat{\Z}_p)
       \otimes_{\Z_p}\mathcal O
 \longrightarrow H^i_{\rm pro\acute et}(A,\widehat{\mathcal O}^+).
\]
This is exactly the extension of the map just constructed. The same comparison after inversion of $p$ gives the isomorphism with $H^i_{\rm pro\acute et}(A,\widehat{\mathcal O})$. Only this last assertion is used for dimensions. The Leray spectral sequence of $\nu$ is multiplicative, and its edge is the map to global sections of $R^i\nu_*\widehat{\mathcal O}$. Restricting to an open restricts this morphism of sites and hence the edge. The identification
$R^i\nu_*\widehat{\mathcal O}\simeq\Omega^i(-i)$
is natural and multiplicative for smooth adic spaces by \cite[Proposition~3.23]{Sch}, including $T'$. On the proper smooth space the Hodge--Tate spectral sequence degenerates at its second page by \cite[Theorem~13.3(ii)]{BMS}. The edge to the term in bidegree $(0,i)$ is therefore onto. No degeneration is required on $T'$.

In the algebraic case there is also a dimension proof of degeneration, as in \cite[Remark~3.21]{Sch}. Transport $X$ to a smooth projective complex variety $X'$ by an abstract field isomorphism $C\simeq\C$. For every $k$, proper analytic GAGA for coherent sheaves, algebraic base transport, classical Hodge decomposition and finite-coefficient Betti comparison give
\[
 \begin{aligned}
 \sum_{u+v=k}\dim_C H^u(A,\Omega^v)
 &=\sum_{u+v=k}h^{v,u}(X')=b_k(X')\\
 &=\dim_{\Q_p} H^k_{\rm\acute et}(X,\Q_p)
 =\dim_C H^k_{\rm pro\acute et}(A,\widehat{\mathcal O}).
 \end{aligned}
\]
Every nonzero differential would strictly decrease the sum of the dimensions on its source diagonal from one page to the next. These sums cannot increase on later pages. The equalities for every diagonal therefore force $E_2=E_\infty$.

More explicitly, for $A=X^{\rm an}$ or $T'$ write $\nu_A$ for the corresponding projection. The edge is induced by truncation in the arrow
\[
 R\Gamma(A_{\rm\acute et},R\nu_{A*}\widehat{\mathcal O})
 \longrightarrow
 R\Gamma(A_{\rm\acute et},\tau_{\ge i}R\nu_{A*}\widehat{\mathcal O}).
\]
In degree $i$ the target identifies with $H^0(A_{\rm\acute et},R^i\nu_{A*}\widehat{\mathcal O})$, since the truncated complex has no cohomology sheaves in degrees below $i$. Open restriction is exact and commutes with this truncation. On $X^{\rm an}$ the quotient map to $E_\infty^{0,i}$ has target $E_2^{0,i}$ by degeneration. The map on degree-$i$ cohomology to this term is thus a surjection, even without a splitting of the filtration.
For the product assertion let $x,y$ have degrees $i,j$, respectively. The map on filtration-zero quotients of multiplicative Leray is the product on $E_\infty^{0,*}$, viewed as a subspace of $E_2^{0,*}$ because the left column has no incoming differentials. By the cup-product description of \cite[Proposition~3.23]{Sch} this gives
\[
 e_A^{i+j}(x\smile y)=e_A^i(x)\wedge e_A^j(y)
 \quad\text{in }H^0(A,\Omega^{i+j})(-i-j).
\]
The same argument applies on $T'$. For external products apply this identity to the two pullbacks along the projections, using naturality of the edge for these morphisms.
\label{idx:en18}\end{proof}

\begin{prop}[Generic restriction and uniform lower bounds at finite level]\label{geo:deep}
Let $X$ be a smooth projective integral complex variety of dimension $d$, let $p$ be any prime and put $F=\C(X)$. For $i\ge0$ and $n\ge1$ define
\[
 \begin{aligned}
 R_p^i(X)&=\operatorname{im}\left(H^i_{\rm\acute et}(X,\Z_p)
           \longrightarrow\varprojlim_m H^i(F,\Z/p^m)\right),\\
 R_{p,n}^i(X)&=\operatorname{im}\left(H^i_{\rm\acute et}(X,\Z_p)
           \longrightarrow H^i(F,\Z/p^n)\right),
 \end{aligned}
\]
using reduction maps in the inverse system. If $0\le i\le d$ and $h=h^{i,0}(X)$, then
\[
 \operatorname{rank}_{\Z_p}R_p^i(X)\ge h .
\]
There exist integers $0\le a_1\le\cdots\le a_h$ depending only on $X,i,p$ such that, for every $n\ge1$, there is an injection of abelian groups
\[
 \bigoplus_{j=1}^h\Z/p^{\max(0,n-a_j)}
 \lhook\joinrel\longrightarrow R_{p,n}^i(X).
\]
In particular for $h>0$ and $n>a_h$ the image contains $(\Z/p^{n-a_h})^h$, already using reductions of integral classes. No assumption on reduction at $p$ is imposed.
\end{prop}

\begin{proof}\label{proof:loc42}\phantomsection\label{idx:st19}
Transport the algebraic data by an abstract isomorphism of fields
$\C\simeq C=\widehat{\overline{\Q}_p}$, possible since these algebraically
closed fields have the same characteristic and transcendence degree.
Indeed $C$ contains $\Q_p$ and has cardinality at most the continuum as a completion of $\overline{\Q}_p$. Both fields consequently have cardinality the continuum, which for an uncountable characteristic-zero field equals its transcendence degree over $\Q$ by counting rational functions and algebraic elements. The isomorphism is used only for algebraic data.
This preserves the generic restriction maps with finite coefficients
and the algebraic dimensions of the spaces of forms. Put
$\mathcal O=\mathcal O_C$. Write $X^{\rm an}$ for the analytification
after transport.

\emph{The rational comparison.}
The Hodge--Tate edge map
\begin{equation}\label{geo:edge}
 H^i_{\rm \acute et}(X,\Z_p)\otimes_{\Z_p}C
 \ \simeq\ H^i_{\rm pro\acute et}(X^{\rm an},\widehat{\mathcal O})
 \ \longrightarrow\ H^0(X^{\rm an},\Omega^i)(-i)
\end{equation}
is onto by Lemma~\ref{VI:BT}. We use $\theta_X$ there before inversion of $p$, and the naturality of the edge only after inversion. There is no need to identify a chosen basis of integral differentials with a normalized basis for this rational edge.

\emph{An integral lattice on a torus and its formal opens.}
In the analytification of a nonempty affine chart take a small
polydisc in local coordinates at a smooth $C$-point. Inside it take
the product of annuli $|T_j|=1$ after rescaling the coordinates.
This gives an analytic open $T$ with formal model
\[
 R=\mathcal O\langle T_1^{\pm1},\ldots,T_d^{\pm1}\rangle .
\]
For $f\in R$ of Gauss norm one set
$R_f=\widehat{R[1/f]}$ (completion at $p$). Its generic fibre $T_f$
is the rational subdomain $|f|=1$ of $T$. Both $R$ and $R_f$ are
small formally smooth algebras with the same toric coordinates in
the sense of \cite[Definition~8.5]{BMS}.

To construct $T$ take an \'etale coordinate map at a smooth point of the affine chart. The nonarchimedean inverse function theorem gives analytic coordinates in a neighbourhood of the point. Choose a smaller closed polydisc of radii in $|C^\times|$, rescale to radius one and impose the rational inequalities $|1|\le|T_j|$ for every coordinate. This is a nonempty full-dimensional rational open in that polydisc. The algebra $R_f$ is $R\langle Y\rangle/(fY-1)$, the formal open obtained by inverting the reduction of $f$. Modulo each $p^r$ this is ordinary localization at $f$, hence \'etale, and the inverse limit is formally \'etale in the adic sense. It has the same continuous differential basis since $Y$ is determined and $dY=-f^{-2}df$. The condition $|f|=1$ ensures that $1/f$ is power bounded on the chosen subdomain.

In particular the toric framing remains formally \'etale after localization. Reduction of a norm-one Laurent series is a nonzero Laurent polynomial over the residue field, so the formal open used here is nonempty. For $S=R$ or $R_f$, write $T_S$ for the generic fibre
and put $P_S=H^i_{\rm pro\acute et}(T_S,\widehat{\mathcal O}^+)$.
Fix a primitive $p$-th root $\zeta_p$ and let $I=(\zeta_p-1)\mathcal O$.
Use the complex of $S$-modules
\[
 K_S=L\eta_I R\Gamma_{\rm pro\acute et}(T_S,\widehat{\mathcal O}^+)
\]
of \cite[Definition~8.6]{BMS}. By \cite[Lemma~6.4]{BMS}, applied on an $I$-torsion-free complex representing the derived sections, there is a functorial isomorphism
\begin{equation}\label{geo:lattice}
 (P_S/P_S[I])\otimes_{\mathcal O}I^{\otimes i}
 \ \simeq\ H^i(K_S),\qquad P_S[I]=\{u\in P_S:Iu=0\}.
\end{equation}
The local calculation \cite[Theorem~8.7 and Corollary~8.13(i)--(ii)]{BMS} gives $H^j(K_S)$ free of rank $\binom dj$ for $0\le j\le d$ and zero otherwise. We verify the precise base change needed to use a single integral basis as the open varies. Since $R\to R_f$ is formally \'etale between small formally smooth algebras, \cite[Corollary~8.13(iii)]{BMS} gives a natural quasi-isomorphism
\[
 K_R\otimes_R^{\mathbf L}R_f \ \xrightarrow{\ \sim\ }\ K_{R_f}.
\]
This is the map adjoint to restriction on the complexes. In the base change spectral sequence the terms $\operatorname{Tor}^R_a(H^b(K_R),R_f)$ vanish for $a>0$ by freeness. Convergence follows from the bounded range of $b$. Hence restriction induces an isomorphism
\[
 H^i(K_R)\otimes_R R_f \ \xrightarrow{\ \sim\ }\ H^i(K_{R_f}).
\]
To see the precise functoriality of the lattice, set $\delta=\zeta_p-1$. In a $\delta$-torsion-free complex $C^\bullet$ representing the sections the term of $\eta_\delta C^\bullet$ in degree $i$ consists of $\delta^i z$ with $dz\in\delta C^{i+1}$. A cycle is represented by $\delta^i z$ for $dz=0$. This cycle is a boundary exactly when $\delta z=dy$ for some $y\in C^{i-1}$, since $\delta^{i-1}y$ then belongs to the modified complex. The argument includes $i=0$. If the model has a term in degree $-1$, the expression $\delta^{-1}y$ is interpreted in $C^{-1}[1/\delta]$, as in the definition of $\eta_\delta$. No torsion-free connective truncation is needed. This describes the map of \eqref{geo:lattice} on cycles and its kernel, with compatibility under every morphism of such complexes. Passage to derived sections uses the functoriality of \cite[Lemma~6.4]{BMS}. In particular the base change arrow above is induced by the very restriction that acts on $P_S$.

Choose an $R$-basis of $H^i(K_R)$ once, and use precisely its restricted basis for every $f$. Set $m=\binom di$ and trivialize $I^{\otimes i}$ by $(\zeta_p-1)^{\otimes i}$, including for $p=2$, using $1$ in degree zero. Taking the quotient in \eqref{geo:lattice}, tensoring by this generator and taking coordinates defines $\phi_S:P_S\to S^m$ with kernel $P_S[I]$. Functoriality of \eqref{geo:lattice} and the base change calculation give the commutative square
\[
 \begin{array}{ccc}
 P_R&\xrightarrow{\ \phi_R\ }&R^m\\
 \downarrow{\scriptstyle\mathrm{res}}&&\downarrow\\
 P_{R_f}&\xrightarrow{\ \phi_{R_f}\ }&R_f^m .
 \end{array}
\]
The right arrow is ordinary coordinatewise extension of scalars. Thus no denominator depending on $f$ is introduced. This argument needs neither a normalization of the integral differential isomorphisms in Theorem~8.7 nor an identification of an integral basis with a rational Hodge--Tate basis.

\emph{Uniformity as the open varies.}
Suppose first that the reduction of $x\in H^i_{\rm\acute et}(X,\Z_p)$ vanishes generically at a fixed level $n$. By continuity
of finite-coefficient \'etale cohomology, its reduction modulo $p^n$
vanishes on a dense algebraic open $U_n$ at that level. Choose a
nonzero regular function on the affine chart vanishing on the complement
of $U_n$ in that chart. Its restriction to $T$ is nonzero since an
analytic open of full dimension is Zariski dense in the integral chart.
Indeed a regular function vanishing on $T$ has zero Taylor expansion at any interior classical point, by restriction to a smaller polydisc. The algebraic and analytic completed local rings there have the same regular parameters, and the algebraic local ring injects into its completion. Integrality of the chart then forces the original function to be zero. The argument also applies coefficientwise to sections of a vector bundle on a trivializing open.
After multiplying by a constant the restriction is $f_n\in R$ of
Gauss norm one. Then $T_{f_n}\subset U_n^{\rm an}$.

Write $x_T\in P_R$ for the restriction of $\theta_X(x)$. On $T_{f_n}$ its reduction
in the cohomology of $\widehat{\mathcal O}^+/p^n$ is zero by Lemma~\ref{VI:BT}(i), applied
to the algebraic finite-coefficient class. Since
$\widehat{\mathcal O}^+$ is $p$-torsion-free, the multiplication exact
sequence gives
\[
 x_T|_{T_{f_n}}\in p^n P_{R_{f_n}} .
\]
Consequently every coefficient $a\in R$ of $\phi_R(x_T)$ belongs to $p^nR_{f_n}$ after restriction.
The Gauss norm defines a point on \emph{every} $T_{f_n}$ and every
element of $R_{f_n}$ has norm at most one there since both $R$ and $1/f_n$
do, and the evaluation extends to the completion. Thus for the same $a=\sum_{\nu\in\Z^d}a_\nu T^\nu$ one has
\[
 a|_{T_{f_n}}\in p^nR_{f_n}
 \quad\Longrightarrow\quad
 \max_\nu|a_\nu|=\lVert a\rVert_{\rm Gauss}\le |p|^n
 \quad\Longrightarrow\quad a\in p^nR .
\]
The final implication uses that the coefficients still tend to zero after division by the fixed scalar $p^n$. This is a bound at a single level, uniform over the choices of $U_n$. If $x$ belongs to the kernel defining $R_p^i(X)$, the same coefficients satisfy this inequality for every $n$, so all vanish.
We have $x_T\in P_R[I]$. Its image in $H^i_{\rm pro\acute et}(T,\widehat{\mathcal O})$ is therefore zero, since $\zeta_p-1$ is invertible in $C$. This uses only torsion of the class in the integral group, independently of every choice of basis or normalization in \eqref{geo:lattice}.

Here the multiplication exact sequence is the one for sheaves
$0\to\widehat{\mathcal O}^+\xrightarrow{p^n}\widehat{\mathcal O}^+\to\widehat{\mathcal O}^+/p^n\to0$.
Torsion-freeness can be checked on the basis of affinoid perfectoid objects, where completed integral functions form a subring of their characteristic-zero analytic functions by \cite[Lemma~5.6]{BMS}. Exactness at $P_{R_{f_n}}$ gives the asserted divisibility even when the next cohomology group has torsion. For the norm argument, a restricted Laurent series attains its largest coefficient norm. Its Gauss norm is multiplicative because the reductions of two norm-one series are nonzero Laurent polynomials over a field and their product remains nonzero. In particular it defines a point of every domain $|f_n|=1$ and vanishes on a coefficient function only if that function is zero.

By compatibility of the edge in \eqref{geo:edge}, the global form
attached to $x$ vanishes on $T$, hence everywhere by proper GAGA and
Zariski density. Write $B$ for the kernel of restriction from
$H^i_{\rm\acute et}(X,\Z_p)$ to the inverse limit in the statement.
The edge kills $B\otimes_{\Z_p} C$. Since $C$ is flat over $\Z_p$, it descends to a surjection
\[
 R_p^i(X)\otimes_{\Z_p} C\twoheadrightarrow
 H^0(X^{\rm an},\Omega^i)(-i).
\]
Taking dimensions proves the rank bound. In
particular the proof does not interchange an inverse limit over $n$
with a direct limit over opens.

For the finite-level assertion, choose $h$ integral classes $x_1,\dots,x_h$ whose images under \eqref{geo:edge} form a $C$-basis. Let $v_j=\phi_R(\theta_X(x_j)|_T)$. These vectors are linearly independent over $C$ in $R[1/p]^{\binom di}$. Indeed a relation, scaled so its coefficients lie in $\mathcal O$, would give an $I$-torsion combination in $P_R$ by the kernel description of $\phi_R$. The rational edge of that combination would vanish on $T$, hence everywhere, contradicting independence. The restrictions of the global forms are independent because their vanishing on $T$ would imply algebraic vanishing by GAGA and density.

Write
\[
 v_j=\left(\sum_{\nu\in\Z^d}a_{j,k,\nu}T^\nu\right)_{1\le k\le m},
 \qquad a_{j,k,\nu}\in\mathcal O .
\]
Coefficient extraction separates the $C$-span $V$ of the $v_j$, since a Laurent series with all coefficients zero is zero. The linear span of these functionals equals $V^\vee$. Otherwise its annihilator in the finite-dimensional space $V$ would contain a nonzero vector. Choose $h$ pairs $(k_s,\nu_s)$ whose coefficient functionals form a basis of $V^\vee$. The matrix
\[
 A=(a_{j,k_s,\nu_s})_{1\le s,j\le h}\in M_h(\mathcal O)
\]
has nonzero determinant and was chosen before specifying a level or an algebraic open. Let $a=\lceil v_p(\det A)\rceil$, normalized by $v_p(p)=1$. If $\sum b_j x_j$ with $b_j\in\Z_p$ restricts to zero generically modulo $p^n$, the single-level Gauss estimate gives $A b\in p^n\mathcal O^h$. Multiplication by the adjugate yields $b\in p^{n-a}\Z_p^h$ for $n>a$. The kernel in $\Z_p^h$ lies between $p^n\Z_p^h$ and $p^{n-a}\Z_p^h$. By elementary divisors the quotient contains $(\Z/p^{n-a})^h$, as asserted. The argument gives no reason for $a$ to be zero.
One can sharpen the loss in this estimate. Give $A$ elementary divisors of valuations $\lambda_1\le\cdots\le\lambda_h$ over the valuation ring $\mathcal O$. Such diagonalization for a finite square matrix only requires choosing an entry of smallest valuation, dividing the others by it to clear its row and column, and continuing on the remaining block. Thus $UAV=\operatorname{diag}(c_j)$ for $U,V\in\operatorname{GL}_h(\mathcal O)$ with $v_p(c_j)=\lambda_j$. From $Ab\in p^n\mathcal O^h$ we deduce
\[
 \min_j v_p(b_j)=\min_j v_p((V^{-1}b)_j)\ge n-\lambda_h .
\]
The left side is integral for nonzero $b$. Hence one may take $a=\lfloor\lambda_h\rfloor$ in the proposition. The loss depends on a minor chosen once on $T$, and is independent of the level and of all the moving algebraic opens. The argument uses the reductions of integral classes only. It does not assume that every finite-coefficient class lifts integrally.

In fact the individual elementary divisors give the stronger subgroup
\[
 \bigoplus_{j=1}^h \Z/p^{\,\max(0,n-\lfloor\lambda_j\rfloor)}
\]
at every level, with exponents in decreasing order. Let $B_n$ be the kernel in $\Z_p^h$ for the selected classes at level $n$. Write $\Z_p^h/B_n=\bigoplus_j\Z/p^{e_j}$ with $e_j$ decreasing, allowing zero entries. The estimate $AB_n\subset p^n\mathcal O^h$ gives a surjection
\[
 \bigoplus_j\mathcal O/p^{e_j}\mathcal O
 \longrightarrow \mathcal O^h/\{b:Ab\in p^n\mathcal O^h\}
 \simeq \bigoplus_j\mathcal O/I_j,\quad
 I_j=\{u\in\mathcal O:v_p(u)\ge\max(0,n-\lambda_j)\}.
\]
This follows by extending generators of $B_n$ and diagonalizing $A$. For any index $j$ with $e_j<n-\lambda_j$, multiply the two modules by $p^{e_j}$ and reduce the resulting modules modulo the maximal ideal. The source has dimension at most $j-1$ over the residue field. At least the first $j$ cyclic summands on the right remain nonzero after multiplication and each gives one residue dimension because $I_k$ is principal. This contradicts surjectivity, proving $e_j\ge\max(0,n-\lfloor\lambda_j\rfloor)$. The assertion follows on taking $a_j=\lfloor\lambda_j\rfloor$. Indeed the selected integral classes define a surjection from $\Z_p^h$ onto their subgroup of $R_{p,n}^i(X)$, with kernel $B_n$. For $d_j=\max(0,n-a_j)$ we have $e_j\ge d_j$. Multiplication by $p^{e_j-d_j}$ identifies $\Z/p^{d_j}$ with the unique subgroup of that order in $\Z/p^{e_j}$. Summing these injections gives the asserted subgroup without any discreteness assumption on the valuation of $C$.
\label{idx:en19}\end{proof}

\begin{cor}[Finiteness of the torsion quotient]\label{geo:finite}
Fix $S$ and $Z$ as in Theorem~\ref{geo:cofinite}. For every $t\in S$ put
\[
 T_t=\CH^2(W_{t,\C})_{\rm tors},\qquad c_t=|T_t|,\qquad e_t=\exp T_t .
\]
Then $T_t$ is finite. With the convention $\exp(0)=1$, the group $G(Z)=\operatorname{Griff}^2(Z_\C)_{\rm tors}$ is finite and satisfies
\[
 \begin{aligned}
 \exp G(Z)&\mid 5\,\operatorname{lcm}_{t\in S}e_t,\\
 |G(Z)|&\mid 25^{\sum_t m_t}\prod_{t\in S}c_t^{m_t+n_t},\\
 v_p(|G(Z)|)&=\sum_{t\in S}(m_t+n_t)v_p(c_t)\qquad(p\ne5).
 \end{aligned}
\]
The maximal divisible subgroup of $\CH^2(Z_\C)_{\rm tors}$ is precisely $A^2(Z_\C)_{\rm tors}\simeq(\Q/\Z)^{200\sum_t m_t}$.
\end{cor}
\begin{proof}\label{proof:loc43}\phantomsection\label{idx:st20}
Apply Proposition~\ref{geo:deep} with $i=3$ to each mirror at each
exceptional prime and trivialize the twists over $\C$. Lemma~\ref{geo:fixed}
gives finiteness at those primes. Theorem~\ref{geo:cofinite} disposes
of all others. Write $G_D,G_W$ for the respective Griffiths torsion groups of $D_t,W_t$. We have $G_W=\CH^2(W_{t,\C})_{\rm tors}$ by Proposition~\ref{geo:transfer}. Consider the induced map
\[
 \phi:J^3(D_t)/J_a^3(D_t)\longrightarrow J^3(W_t).
\]
The real span of the kernel of $q_*$ on rational degree-three cohomology is the real subspace defining $J_a^3(D_t)$ by Theorem~\ref{geo:aj}. Its intersection with integral cohomology is saturated since the target lattice is torsion-free. On the quotient tori the induced linear map is invertible. Writing $\Lambda_D,\Lambda_W$ for the two integral lattices before quotienting, the kernel is
\[
 \ker\phi\simeq\Lambda_W/q_*\Lambda_D
 \simeq \Z/1\oplus\Z/1\oplus\Z/5\oplus\Z/5
 \simeq(\Z/5)^2
\]
by the Smith entries in Proposition~\ref{VI:G}. Indeed for an invertible linear lift $L$ with source lattice $\bar\Lambda_D$ the kernel is $L^{-1}\Lambda_W/\bar\Lambda_D$, identified by $L$ with the displayed quotient. Thus multiplying a torsion class by $e_t$ first places its image in this kernel, and multiplication by five annihilates it. For a torus with lattice of rank $b$, the subgroup killed by $m$ is isomorphic to $(\Z/m)^b$. This gives finiteness for each product and a uniform exponent, although the order bound depends on multiplicities. A divisible subgroup maps to a divisible subgroup of the finite quotient, necessarily zero. 
For the order bound the exact sequence on $G_D$ reads
\[
 0\to G_D\cap\ker\phi\longrightarrow G_D
 \xrightarrow{q_*} q_*G_D\to 0,\qquad q_*G_D\subset G_W ,
\]
using the injections of Proposition~\ref{geo:transfer}. Put $k_t=|G_D\cap\ker\phi|$ and $b_t=[G_W:q_*G_D]$. Since $\ker\phi\simeq(\Z/5)^2$ and $125G_W\subset q_*G_D$, both $k_t$ and $b_t$ are powers of five, with $k_t\mid25$. The exact sequence gives
\[
 |G_D|=k_t\,\frac{c_t}{b_t},\qquad
 \exp G_D\mid 5\exp(q_*G_D)\mid5e_t .
\]
In particular $|G_D|\mid25c_t$. Here the first divisibility of exponents follows because multiplying by $\exp(q_*G_D)$ sends each class into a group killed by five. The converse transfer gives $125G_W\subset q_*G_D$, so also $|125G_W|\mid |G_D|$. These estimates impose no assertion that a specified nonzero point of the kernel is a cycle. Taking products of orders and least common multiples of exponents in the direct sum proves the two bounds, and the prime-to-five equality follows from Proposition~\ref{geo:transfer}. Finally the exact sequence
\[
 0\to A^2(Z_\C)_{\rm tors}\to \CH^2(Z_\C)_{\rm tors}\to G(Z)\to0
\]
has a divisible first term of corank $200\sum m_t$ by Proposition~\ref{geo:transfer}, and a finite last term. Every divisible subgroup thus lies in the first term. This proves Theorem~\ref{VI:D}.
\label{idx:en20}\end{proof}

The bound is structural. It does not compute the $e_t$, imply that
any one of them exceeds one, or assert finiteness of the full
Griffiths group.

\begin{cor}[Ranks of generic restriction on products]\label{geo:generic}
Let $p$ be a prime, let $Z$ be the product of Theorem~\ref{VI:B} and assume Theorem~\ref{VI:arith} at $p$. Put $r_t=m_t+n_t$. For every $i\ge0$ one has
\[
 \operatorname{rank}_{\Z_p}R_p^i(Z)\ \ge\
 [x^i]\prod_{t\in S}\left(
      \sum_{a=0}^{r_t}\binom{r_t}{a}\binom{a+3}{3}x^{3a}\right).
\]
Equality holds in all degrees if $K_t\subset N^1H^6(W_t^2)$ for every $t$ with $r_t\ge2$. In particular, if $Z$ has $r$ factors with pairwise distinct parameters, then
\[
 \operatorname{rank}_{\Z_p}R_p^i(Z)=
 \begin{cases}
  \binom{r}{a}4^a& i=3a,\quad 0\le a\le r,\\
  0&\text{otherwise}.
 \end{cases}
\]
\end{cor}
\begin{proof}\label{proof:loc44}\phantomsection\label{idx:st21}
Let $P$ be the kernel of generic restriction after tensoring with
$\Q_p$. As in Lemma~\ref{geo:fixed}, it is Galois stable. For $i\le\dim Z$, the proof of Proposition~\ref{geo:deep} shows that the scalar extension of $P$ is killed by the Hodge--Tate edge, and for $i>\dim Z$ the target of that edge is zero. It contains $N^1H^i(Z)\otimes\Q_p$ by comparison.
Indeed a rationally supported class vanishes off its support after
clearing denominators and the finite torsion in the integral cohomology
of that open. Its reductions then vanish generically at every level.

Here $P$ denotes the rationalization of the kernel in the integral group, equivalently the kernel after tensoring the map into the inverse limit with $\Q_p$, by flatness. A smooth complex quasi-projective open has the homotopy type of a finite complex, so its integral cohomology has finite torsion. Comparison on that fixed open justifies the denominator clearing. If $i>\dim Z$ there are no global $i$-forms and the coefficient on the right of the claimed bound is zero. The equality argument below still applies because there are then no chosen-position tensors of total degree $i$.

Choose $a_t$ of the $r_t$ positions of each label and take the unit
elsewhere. Inside this K\"unneth summand take
$U=\bigotimes_t\operatorname{Sym}^{a_t} V_{t,\Q_p}$, using the ordinary
symmetric tensors and the quotient identifications. This is irreducible
for the mirror product. Its image under the edge is nonzero. In fact the
degree-three edge on each chosen factor is onto its line of three-forms
and kills $M_t$ by support. Hence its restriction to the copy of $V_t$
is a nonzero functional after extension to $C$. For each label choose
a vector outside the finitely many kernels for its chosen positions.
The tensor of its repeated copies at that label, and then the product
over labels, has nonzero edge by multiplicativity of the Leray spectral
sequence. Different choices of positions have images in distinct
K\"unneth lines of global forms. Therefore $P$ meets the direct sum of
these $U$'s trivially. Indeed any nonzero intersection would project
onto some $U$ by irreducibility, whereas its projection is killed by
the edge since the lines are independent. Counting choices and
dimensions proves the lower bound.

For clarity, the symmetrization here ignores cohomological Koszul signs and is the standard symmetrization of vector spaces over $\Q_p$. This is legitimate for the Galois-module splitting. The symmetric power of the four-dimensional symplectic standard is irreducible of weight $(a,0)$. Its Cartan constituent has dimension $(a+1)(a+2)(a+3)/6$ by the Weyl dimension formula, already the dimension of the symmetric power. The connected derived product therefore acts irreducibly on each indicated tensor product. For a fixed selection and any vector in $P$ lying in the sum of all selections, independence of the lines of forms implies that its individual component lies in the kernel of that selection's edge. The projected subspace is Galois stable since the selections are rational Galois summands. If nonzero it would be the entire irreducible module, contradicting the nonzero edge there. This excludes possible diagonal intersections of isomorphic copies.

Every positive even single-factor class and each $M_t$ has coniveau
at least one. For the remaining tensors the kernel of symmetrization
at a repeated label is spanned by differences under ordinary
transpositions. Each difference has an exterior-square pair. Under
\eqref{geo:test} this pair has coniveau at least one, since the
complement of $K_t$ in the exterior square is the algebraic pairing
line. Thus all discarded summands are contained in $P$, proving equality.

More explicitly, in characteristic zero the complement of the symmetrizer is generated by differences $u-\sigma u$ since subtracting the average is a sum of such differences. Write a permutation as a product of transpositions and telescope. Each resulting difference belongs, after permuting slots, to $\bigwedge^2 V_t$ tensored with the remaining copies. For clarity, after identifying both positions with $V_t$ by the quotient maps, the ordinary flip $\sigma$ gives
\[
 (1-\sigma)(v\otimes w)=v\otimes w-w\otimes v
       \in K_t\oplus\Q(-3).
\]
The restriction of the geometric interchange of two mirror positions to their degree-three factors is $-\sigma$, by the Koszul rule. On mixed positions first transport to two mirrors and then back, using $q^*$ and $q_*/125$ on the indicated summands. This realizes the differences by degree-preserving algebraic correspondences over $\Q$ and avoids assuming that distinct threefolds can be permuted by an automorphism. Each of these maps preserves coniveau. Thus every omitted term indeed has rational geometric support of codimension at least one.
Writing $I_t$ for the chosen positions, the edge on the summand indexed by $(I_t)$ takes its values in the line
\[
 \bigotimes_{t}\left(
   \bigotimes_{j\in I_t} H^0(Y_{tj},\Omega^3)
   \otimes\!\!\bigotimes_{j\notin I_t} H^0(Y_{tj},\mathcal O)\right)(-i),
\]
where $Y_{tj}$ is the corresponding factor. The direct sum decomposition of the cotangent bundle of a product and the degree-zero K\"unneth formula for global sections separate these lines. The count is consequently
\[
 \sum_{\sum_t 3a_t=i}\prod_t
 \binom{r_t}{a_t}\frac{(a_t+1)(a_t+2)(a_t+3)}{6}.
\]
In particular a single mirror has full rank four at any prime satisfying the arithmetic input. This is a statement on the rationalized restriction image and allows nontrivial finite kernels at individual levels.
\label{idx:en21}\end{proof}

\begin{cor}[The Tate module and the finite images]\label{VI:rank}
Let $X/\C$ be smooth, projective and integral, let $p$ be any prime, and put $T_p M=\varprojlim_n M[p^n]$ with transition maps multiplication by $p$. If $\dim X\ge3$, then after a compatible trivialization of the Tate twists there is an exact sequence
\[
 0\longrightarrow T_p\CH^2(X)
 \longrightarrow H^3_{\rm\acute et}(X,\Z_p(2))/\mathrm{tors}
 \longrightarrow R_p^3(X)\longrightarrow0 .
\]
In particular
\[
 \operatorname{rank}_{\Z_p}T_p\CH^2(X)
 =b_3(X)-\operatorname{rank}_{\Z_p}R_p^3(X)
 \le b_3(X)-h^{3,0}(X).
\]
In every dimension and every degree $i\ge0$, put $r=\operatorname{rank}_{\Z_p}R_p^i(X)$. There exist integers $0\le d_1\le\cdots\le d_r$ independent of $n$ such that for every $n\ge1$
\[
 R_{p,n}^i(X)\simeq\bigoplus_{j=1}^r\Z/p^{\max(0,n-d_j)},\qquad
 \log_p|R_{p,n}^i(X)|=\sum_{j=1}^r\max(0,n-d_j).
\]
The logarithm is eventually affine of slope $r$ and its successive differences determine the multiset of the $d_j$. The group $R_{p,n}^i(X)$ is the full finite-coefficient restriction image whenever $H^{i+1}_{\rm\acute et}(X,\Z_p)$ has no $p$-torsion.
\end{cor}
\begin{proof}\label{proof:loc45}\phantomsection\label{idx:st22}
Keep the twist $(2)$ in the following maps and choose a compatible system of roots of unity to compare ranks with the untwisted definition. Set $F=\C(X)$,
$L=H^3(X,\Z_p(2))$, $\bar L=L/L_{\rm tors}$ and $B=H^3(X,\Q_p/\Z_p(2))$. The coefficient sequence gives
\[
 0\to\bar L\otimes\Q_p/\Z_p\longrightarrow B
 \longrightarrow H^4(X,\Z_p(2))_{\rm tors}\to0 .
\]
For $T_pM=\varprojlim_n M[p^n]$ with transition $p$, the final finite group has zero Tate module. Indeed, if $p^a$ kills it, then the image of $z_n=p^az_{n+a}$ vanishes for every compatible tower. Left exactness therefore gives
\[
 \bar L\xrightarrow{\sim}T_p B,\qquad
 \bar x\longmapsto(p^{-n}\bar x\bmod\bar L)_n.
\]
This uses completeness of the finite free module $\bar L$. By compatibility of the coefficient maps the $n$-th term is also the image of the reduction of any lift $x\in L$ modulo $p^n$.

On the field side the divisibility argument in Lemma~\ref{geo:fixed} and exactness of multiplication by $p^n$ give isomorphisms
\[
 H^3(F,\Z/p^n(2))\xrightarrow{\sim}
 H^3(F,\Q_p/\Z_p(2))[p^n].
\]
The reduction maps on the left correspond to multiplication by $p$ on the right, by $p\cdot p^{-n-1}=p^{-n}$. Passing to inverse limits identifies the integral generic map, after quotienting $L$ by torsion, with
\[
 T_p B\longrightarrow T_p H^3(F,\Q_p/\Z_p(2)).
\]
In particular the original generic map kills the torsion of $L$. By \cite[Theorem~2.5]{PR} the kernel before applying $T_p$ to the divisible-coefficient restriction is the image of $\CH^2(X)[p^\infty]$. Taking Tate modules preserves this kernel. Explicitly a compatible tower in the kernel lifts termwise to cycles by the image theorem, and their uniqueness by injectivity gives both $p^nz_n=0$ and $pz_{n+1}=z_n$. Hence there is an exact sequence
\[
 0\to T_p\CH^2(X)\longrightarrow\bar L
 \longrightarrow R_p^3(X)\to0.
\]
Here the last identification uses the selected trivialization of the twist. Rank additivity gives equality, and Proposition~\ref{geo:deep} gives the bound.

\emph{The image in every degree.} For $i=0$ the map is reduction on constants, so $r=1$ and $d_1=0$. For $i\ge1$, trivialize twists over $\C$ and put $M=H^i(F,\Q_p/\Z_p(i-1))$. We first check that
\[
 H^i(F,\Z/p^n(i-1))\simeq M[p^n]
\]
with the same transition conventions as above. By the norm residue theorem \cite[Theorem~6.16]{RostV}, the group $H^{i-1}(F,\Z/p(i-1))$ is generated by symbols. This extends to every $p^m$ by induction. Reduce a class to level one, lift the symbol expression using the same entries, and subtract it. The difference lies in the image from level $m-1$ by the coefficient sequence for
\[
 0\to\Z/p^{m-1}(i-1)\xrightarrow{p}\Z/p^m(i-1)
       \to\Z/p(i-1)\to 0 .
\]
Each symbol from level $m-1$ maps to $p$ times the corresponding symbol at level $m$, by compatibility of Kummer classes with reduction. In degree zero this argument means lifting constants. Thus reduction is onto in degree $i-1$, and the direct limit in that degree is divisible, proving the identification by the multiplication sequence. The general norm residue theorem is needed here only for this extension in arbitrary degree. The preceding degree-three result uses just Merkurjev--Suslin.

Put $P=T_pM$. Evaluation of a tower at level $n$ has kernel $p^nP$. Indeed if $z_n=0$, the tower $y_j=z_{j+n}$ satisfies $p^jy_j=z_n=0$ and $p^ny_j=z_j$. Conversely a multiple by $p^n$ evaluates to zero. Also $P$ is torsion-free, since $pz=0$ implies $z_j=pz_{j+1}=0$ for all $j$, and $\bigcap_n p^nP=0$ by evaluation. The integral image $R=R_p^i(X)$ is therefore a finite free module inside $P$, and the finite image in question is
\[
 R/(R\cap p^nP).
\]

The ambient module need not be finitely generated. We justify diagonalization on the saturation
$S=(R\otimes\Q_p)\cap P$ inside $P\otimes\Q_p$. Suppose $r>0$. In the compact space $R\setminus pR$ the decreasing subsets
\[
 (R\setminus pR)\cap p^mP
\]
are closed because $R\cap p^mP$ contains $p^mR$ and is a union of cosets modulo $p^mR$. Their intersection is empty. Hence some $m_0$ already gives the empty set. For $x\in S\setminus R$ take the least $b>0$ with $p^b x\in R$. Then $p^b x$ is primitive in $R$ and belongs to $p^bP$, whence $b<m_0$. Thus $R\subset S\subset p^{-m_0}R$, and $S$ is finite free. When $r=0$ the image is zero. In a basis $u_j$ of $S$ we may now write
\[
 R=\bigoplus_j p^{d_j}\Z_pu_j,\qquad
 R\cap p^nP=R\cap p^n S=\bigoplus_j p^{\max(d_j,n)}\Z_pu_j.
\]
For the middle equality, if $x\in R\cap p^nP$ then $x=p^n y$ for some $y\in P$. In $P\otimes\Q_p$ the element $y=p^{-n}x$ belongs to $R\otimes\Q_p$, so $y\in S$. This gives the nontrivial inclusion. On the $j$-th coordinate the quotient is
\[
 p^{d_j}\Z_p/p^{\max(d_j,n)}\Z_p
 \simeq\Z_p/p^{\max(0,n-d_j)}\Z_p .
\]
Taking the product gives the formula. For $n\ge d_r$ and $r>0$ its order is $p^{rn-\sum_jd_j}$. More precisely, put $b_0=0$ and $b_n=\log_p|R_{p,n}^i(X)|$ for $n>0$. Taking differences of the formula on each coordinate gives
\[
 b_n-b_{n-1}=\#\{j:d_j<n\}\qquad(n\ge1).
\]
Thus $b_1$ counts the zero exponents and $b_{n+1}-2b_n+b_{n-1}$ counts the exponents equal to $n\ge1$. This recovers the elementary divisors without any chosen basis of the ambient Tate module. Finally the cokernel of $H^i(X,\Z_p)/p^n\to H^i(X,\Z/p^n)$ is $H^{i+1}(X,\Z_p)[p^n]$, proving the assertion on lifts.
\label{idx:en22}\end{proof}

\subsection{Uniformity for fixed rational parameters}
The elimination of the exceptional primes is individual. Passing to all powers of a fixed list does not require estimates on the variation of integral Galois images in that list.

\begin{cor}[All rational mirror products]\label{VI:lists}
Fix any finite $S\subset\Q\setminus\{0,1\}$ and let $T_t=\CH^2(W_{t,\C})_{\rm tors}$, $e_t=\exp T_t$. Each $T_t$ is finite. For every tuple of integers $n_t\ge0$, put $Z=\prod_{t\in S}W_t^{n_t}$. Then
\[
 \operatorname{Griff}^2(Z_\C)_{\rm tors}\simeq\bigoplus_{t\in S} T_t^{\oplus n_t},
 \qquad \exp\operatorname{Griff}^2(Z_\C)_{\rm tors}=\operatorname{lcm}_{n_t>0}e_t,
\]
with empty least common multiple one. The conclusion applies to every fixed admissible rational specialization of a finite list of rational functions.

For fixed $r\ge1$, among ordered $r$-tuples of rational numbers of naive height at most $B$, the proportion with pairwise distinct coordinates outside $\{0,1\}$ is $1-O_r(B^{-2})$ as $B\to\infty$. For all such tuples the preceding formula applies to the corresponding set of parameters.
\end{cor}
\begin{proof}\label{proof:loc46}\phantomsection\label{idx:st23}
Use \cite[Theorem~A]{PM} at every prime and Proposition~\ref{VI:G}. Only mirror factors occur, so no identification of $M_t$ with curve cohomology is required here. This gives all the hypotheses of Theorem~\ref{geo:cofinite} and Corollary~\ref{geo:finite}. Residual irreducibility is used only at sufficiently large primes. At a fixed exceptional prime the proof uses Lemma~\ref{VI:BT} and Proposition~\ref{geo:deep}.

For the corresponding density assertion, let $N(B)$ count fractions of naive height at most $B$, including zero and one. For positive integers $B$, $N(B)=1+2\sum_{d\le B}\mu(d)\lfloor B/d\rfloor^2$, by counting coprime pairs in the positive square and allowing either sign. Here the height of $a/b$ in lowest terms with $b>0$ means $\max(|a|,b)$. Inserting $\sum_{d\mid\gcd(a,b)}\mu(d)$ for the coprimality indicator and estimating the floors gives
\[
 \begin{aligned}
 N(B)&=1+2B^2\sum_{d\le B}\frac{\mu(d)}{d^2}
       +O\left(B\sum_{d\le B}\frac1d\right)\\
     &=\frac{2B^2}{\zeta(2)}+O(B\log(2B)).
 \end{aligned}
\]
The extension of the series to infinity costs $O(B)$ since $B^2\sum_{d>B}d^{-2}=O(B)$. The tuples with an excluded coordinate or a coincidence number at most $(2r+\binom r2)N(B)^{r-1}$. Thus the proportion discarded from all ordered $r$-tuples is $O_r(B^{-2})$, entirely due to the chosen parametrization. There is no further arithmetic exceptional set of rational labels. Repetitions can also be kept by combining the multiplicities.

More explicitly the bound for $Z=\prod_{t\in S}W_t^{n_t}$ is
\[
 \operatorname{Griff}^2(Z)_{\rm tors}
 \simeq \bigoplus_{t\in S}\CH^2(W_t)_{\rm tors}^{\oplus n_t},
 \qquad
 \exp\operatorname{Griff}^2(Z)_{\rm tors}
 =\operatorname{lcm}_{n_t>0}e_t .
\]
Indeed there is no original factor needing transfer, so the factor five in Corollary~\ref{geo:finite} drops out. The least common multiple over the empty list is one. Neither the full infinite sequence nor varying lists are assigned a common finite exceptional set.
\label{idx:en23}\end{proof}

\subsection{Variation of the support condition}
The preceding torsion assertions concern fixed rational parameters. For the support problem the arithmetic nature of a single successful parameter would have a different consequence. We work here with geometric coniveau, without assuming either the monodromy statement or an equality of Hodge groups.

\begin{prop}[Specialization of a divisorial support]\label{geo:specialize}
Let $U=\mathbb A^1_\C\setminus\mu_5$, $V_t=H^3(W_t,\Q)$ and
\[
 K_t=\ker\left(\bigwedge\nolimits^2 V_t\xrightarrow{\ \cup\ }\Q(-3)\right)
           \ \subset H^6(W_t^2,\Q).
\]
For the fixed split toric family put
$\mathcal S=\{t\in U(\C):K_t\subset N^1H^6(W_t^2,\Q)\}$.
Then
\[
 \mathcal S=U(\C)\qquad\text{or}\qquad
 \mathcal S\subset U(\C)\cap\overline\Q .
\]
In particular, a support at one transcendental parameter suffices for the inclusion at every smooth parameter.
\end{prop}
\begin{proof}\label{proof:loc47}\phantomsection\label{idx:st26}
\emph{The finite data to be spread.}
Write $\pi:\mathcal X\to U$ for the family of squares. It is smooth and projective. The fixed fan is given by integral lattice data and the pencil by an equation over $\Q[t]$. Thus $\pi$ descends to $\overline\Q$. The rational K\"unneth embedding and cup contraction are maps of local systems. Consequently the $K_t$ form a rank-five subsystem $\mathcal K\subset R^6\pi_*\Q$, since the alternating form on a four-dimensional fibre is nondegenerate.

Suppose $t_0\in\mathcal S\setminus\overline\Q$. By the Gysin description of rational coniveau there are smooth projective fivefolds $Y_i$ and proper maps $g_i:Y_i\to\mathcal X_{t_0}$ with
\[
 K_{t_0}\ \subseteq\
 \operatorname{im}\!\left(\bigoplus_{i=1}^m H^4(Y_i,\Q)(-1)
                 \xrightarrow{\ \sum_i g_{i*}\ }
                       H^6(\mathcal X_{t_0},\Q)\right).
\]
Here one can first take supports for each of five basis vectors and then take their union. To recall why smooth sources suffice, for a projective support $D$ of dimension at most five in a smooth projective sixfold $X$, the restriction kernel is the image of $H_6(D,\Q)$ in $H_6(X,\Q)$ by duality with supports. The latter is pure of weight $-6$. Strictness and proper descent \cite[\S8]{Deligne} give its image from resolutions of the components of $D$. Indeed the weight $-6$ piece of $H_6(D)$ is a quotient of the homology in degree six of the zeroth term of a proper smooth hyperresolution. Higher simplicial degrees involve homology of degree less than six and therefore have larger weights. A smooth source of dimension $d<5$ can be replaced by its product with $\PP^{5-d}$, using a point on the extra factor in homology. Duality on these fivefolds gives precisely the displayed maps.

\emph{Dominance and constancy.}
Choose a finitely generated subfield of $\C$ over $\overline\Q$ containing $t_0$ and all coefficients of the finitely many sources and maps. Take an integral model of this field over $\overline\Q$. After shrinking it to a smooth connected base $B$, the sources extend to smooth projective families $p_i:\mathcal Y_i\to B$, and the maps to morphisms over $B$ into the pullback of $\pi$ by $u:B\to U$. Here and below we use the same letters after base change to $\C$. The chosen field embedding defines a complex point $b_0$ over $t_0$ which remains in every open obtained by shrinking over $\overline\Q$. The map $u$ is dominant, since a proper closed subset of the parameter curve defined over $\overline\Q$ cannot contain $t_0$.

By relative duality the Gysin maps are the transposes of pullback on the dual local systems. Hence their summed image $\mathcal I$ is a local subsystem of $u^*R^6\pi_*\Q$. The composite
\[
 u^*\mathcal K\longrightarrow u^*R^6\pi_*\Q
                \longrightarrow (u^*R^6\pi_*\Q)/\mathcal I
\]
is zero at $b_0$, hence everywhere by parallel transport on the connected complex base. Thus the required inclusion holds at every point in the image of $B$.

\emph{Extension to a missing fibre.}
Take the closure of a closed point in the generic fibre of $B\to U$. Its function field is finite over $\C(U)$. Normalize $U$ in this extension to obtain a smooth curve $C$ finite and surjective over $U$, with a map from a dense open $C^\circ$ into $B$ over $U$. In the generic sixfold of $\mathcal X_C$ the union of the images of the sources has dimension at most five. In a projective embedding choose a homogeneous equation over $\C(C)$ vanishing on that union but not on the entire generic fibre. Let $\mathcal D$ be the reduced closure of the resulting divisor in $\mathcal X_C$. After shrinking $C^\circ$, it contains all the images there. Every component of $\mathcal D$ dominates $C$ and has dimension six. A local parameter of $C$ is nonzero on each component, so each fibre $D_c$ has dimension at most five. In particular it is a proper support in the sixfold $X_c$.

Fix $c\in C\setminus C^\circ$ and a small complex disc about $c$ whose punctured disc lies in $C^\circ$. Extend any vector of $\mathcal K_c$ to a flat section $v$ there. A proper smooth submersion is a differentiable fibre bundle by Ehresmann's theorem. For a singular six-cycle $\gamma$ in $X_c\setminus D_c$, transport its finitely many simplices in a product trivialization. Their union in the central fibre is compact and disjoint from the closed subset $\mathcal D$. After shrinking the disc for this particular cycle the transported cycle $\gamma_s$ therefore lies in $X_s\setminus D_s$. For $s\ne c$ in the disc,
\[
 \langle v_c,[\gamma]\rangle=\langle v_s,[\gamma_s]\rangle=0 .
\]
The first equality uses flatness and the second uses the support of the Gysin images. The disc may depend on $\gamma$. As this holds for every cycle, universal coefficients over $\Q$ imply $v_c|_{X_c\setminus D_c}=0$. This proves the required inclusion at $c$ and hence at every parameter by surjectivity of $C\to U$.
\label{idx:en26}\end{proof}

The second branch permits a countable set of parameters. The proposition neither exhibits a transcendental member of $\mathcal S$ nor rules out any prescribed algebraic parameter.

\subsection{A finite test in each bidegree}\label{geo:bound}
We refine the specialization statement by keeping the equation
of the support. Write $K'_t=(q^*\boxtimes q^*)K_t$ in $H^6(D_t^2)$.
By functoriality of coniveau and the inverse maps of
Proposition~\ref{VI:G},
\[
 K'_t\subset N^1H^6(D_t^2)\quad\Longleftrightarrow\quad
                K_t\subset N^1H^6(W_t^2).
\]
For a positive integer $d$ put
\[
 \begin{aligned}
 \mathcal S_d=\{t\in U(\C):\ &\text{there is a divisor }
      Y\in|\mathcal O_{D_t^2}(d,d)|\\
 &\text{such that } K'_t|_{D_t^2\setminus Y}=0\}.
 \end{aligned}
\]
Then $\mathcal S_d\subset\mathcal S_{d+1}$ by multiplication of
sections and $\mathcal S=\bigcup_{d\ge1}\mathcal S_d$. Indeed one
can take the union of supports for a basis and contain this
proper closed subset in a hypersurface of the Segre embedding
which does not contain the whole variety.

\begin{thm}[The bounded support locus]\label{geo:computable}
For every $d$ the set $\mathcal S_d$ is either the entire
smooth base or a finite set of algebraic parameters. There is
a terminating procedure for deciding which case holds and for
listing the points in the second case. The same assertion holds
for a prescribed positive bidegree $(a,b)$ in place of $(d,d)$.
\end{thm}
\begin{proof}\label{proof:loc48}\phantomsection\label{idx:st105}
\emph{Proper parameters and a closed condition.}
Set $X_t=D_t^2$. Let $L_e$ be the space of forms of degree $e$
in five variables, with $L_e=0$ for $e<0$. For $a,b>0$ one has
\[
 H^0(X_t,\mathcal O(a,b))=
   (L_a/F_t L_{a-5})\otimes(L_b/F_t L_{b-5}).
\]
Indeed the two hypersurface sequences are exact on global
sections since intermediate cohomology of line bundles on
$\PP^4$ vanishes. In either factor take monomials with exponent
of $x_0$ less than five, by division by the monic equation in
$x_0$. They form a basis on every fibre. Thus nonzero sections
modulo scalar are parametrized by $U\times\PP^N$ for a fixed
$N$. This removes the zero section even under specialization.

The condition on $(t,[s])$ that $K'_t$ restrict to zero off
the vanishing set of $s$ is closed in the classical topology.
In fact let $(t_i,[s_i])\to(t,[s])$ with the condition holding
at every term. Transport any singular six-cycle in
$X_t\setminus V(s)$ by a smooth local trivialization over a
disc about $t$. As its image is compact, the transported cycles
miss $V(s_i)$ for $i$ sufficiently large, by closedness of the
total incidence. The subspaces $K'_t$ form a local system, also
described by taking $H$-invariants in degree three and then the
kernel of cup contraction in their alternating square. Evaluation
of a transported vector on these transported cycles is constant,
hence zero. This gives the required vanishing on the limiting
complement by the universal coefficient theorem. The projection
of this closed set to $U$ is closed since $\PP^N$ is compact.

\emph{A finite calculation of the condition.}
Regard all complex varieties in this construction as
semialgebraic sets with coefficients in the real algebraic
numbers. Projective space can, for instance, be realized by
Hermitian rank-one projectors of trace one. Apply Hardt's
compatible triviality theorem in the form
\cite[Theorem~4.1]{Coste} to the family of $X_t$ over
$U\times\PP^N$, marking the incidence as a subset of the
total space. Refine the pieces into cells. On each such piece
the pair $(X_t,V(s))$ is topologically a product with the base,
so restriction on cohomology is a fixed linear map of constant
local systems. The subspace $K'_t$ is flat in the ambient
cohomology and therefore constant in these same coordinates.
It suffices to test one sample point per piece.

Here are details justifying effectivity, without a bound on
the running time. Quantifier elimination over a real closed
field \cite[Theorems~1.9 and 2.6]{Coste} tests any proposed
finite semialgebraic partition equipped with formulas for
trivializations and inverses. Bijectivity, continuity by the
epsilon-delta condition, compatibility with the projection and
preservation of the marked sets are first-order conditions.
One may include cell coordinates, given by homeomorphisms to
open cubes of appropriate dimensions, allowing a point in
dimension zero. Such data exist by compatible triviality
and cell decomposition. For any fixed finite list of formula
shapes the real coefficients can be treated as unknowns. A
successful choice over the reals gives one over the real
algebraic numbers by the same elimination theorem. Enumerating
finite descriptions with algebraic coefficients and testing
these conditions therefore terminates. Sample points can be
taken over the real algebraic numbers.

At the sample, triangulate the compact pair compatibly by
\cite[Theorem~3.12]{Coste}. Its closed marked set is a subcomplex.
The same search by formulas finds a triangulation, since finite
abstract complexes with standard linear realizations suffice.
In the barycentric subdivision the complement retracts onto the
full subcomplex on vertices outside the marked subcomplex. On
each simplex set the marked barycentric coordinates to zero and
renormalize the others to sum to one, using straight line
interpolation for the retraction. A point outside the marked set
has some unmarked weight because the subdivided marked complex
is full on its vertices.

Compute rational simplicial cohomology and the restriction
matrix to this last subcomplex. In computing $K'_t$, compute
the degree-three group on $D_t$, average the $125$ group
actions, take the ordinary alternating square and the kernel
of its cup map to degree six. Map that kernel into $H^6(X_t)$
by cup products of pullbacks by the projections. Cup products
use ordered simplicial cochains. Each required continuous
semialgebraic map between compact triangulated spaces can
be replaced by a simplicial approximation. Search over
subdivisions of the source and vertex assignments, checking
the open-star condition by quantifier elimination. The inverse
images of target vertex stars give a finite open cover, so a
sufficiently small mesh works by the Lebesgue number lemma.
The approximation induces the same cohomology map, since on
each point the two images lie in a common target simplex.
This explains the termination of all the matrix computations.
For algorithms on semialgebraic diagrams compare also
\cite{Basu}. Only the elementary existence argument above is
needed here.

Project the union of the successful pieces to $U$ by quantifier
elimination. This gives the requested semialgebraic parameter set.
It remains to prove that any infinite such set is the full base.

\emph{Conjugating the entire support condition.}
The condition on the pair $(t,[s])$ is invariant under
$\operatorname{Aut}(\C/\overline\Q)$. Indeed test the zero map
after extending coefficients to $\Q_\ell$ at any one prime.
The comparison of singular and \'etale cohomology
\cite[Expos\'e~XVI, Th\'eor\`eme~4.1]{SGA} at finite coefficients,
followed by inverse limits and inversion of $\ell$, is natural
for the complement inclusion, the group actions and projections,
and respects cup products. The complex algebraic varieties here
have finite homotopy type, so the finite-coefficient systems are
Mittag--Leffler. The \'etale condition is carried to itself under
conjugation of schemes, including the exterior square and
contraction since they are defined by these operations. Faithful
extension of scalars proves the claim. No conjugation of a
chosen Betti vector is required.

An infinite semialgebraic set contains a positive-dimensional
cell and hence a transcendental parameter. Its orbit under the
indicated automorphism group contains all transcendental
parameters by extending a singleton to a transcendence basis.
It is therefore dense. Classical closedness proves the assertion.
If the set is finite, the zero-dimensional cells give its
algebraic coordinates explicitly.
\label{idx:en105}\end{proof}

\begin{proof}[Proof of Theorem~\ref{VI:bound}]\label{proof:loc49}\phantomsection\label{idx:st106}%
\phantomsection\label{proof:VIbound}
The equivalence between universal support and bounded degree on
an infinite set follows from Theorem~\ref{geo:computable} and
the union description. Indeed if support holds everywhere,
choose one transcendental parameter. Some finite degree works
there, so the same degree works throughout. Conversely a single
infinite bounded-degree set forces the entire base. This also
proves the unbounded-degree assertion if universal support fails.

It remains to descend a common equation. Suppose universal support
holds and choose $d$ as just obtained. At a fixed transcendental
$t_0$, the fibre of the incidence condition in $\PP^N$ is
nonempty. We show it contains a section over the algebraic closure
$k$ of $\Q(t_0)$ in $\C$. Start with any complex section in this
fibre, and spread its coefficients over a smooth connected variety
over $k$ with the original point over its generic point. The
ambient sixfold is constant. In the fixed fibre the weight
argument of Proposition~\ref{geo:specialize} gives finitely
many smooth projective sources mapping into its supporting
divisor, with images in cohomology containing $K'_{t_0}$ in
their sum. Enlarge the coefficient field of the spread by all
these finite data. After shrinking the base the sources are
smooth and projective and the maps factor through the universal
divisor, since this is an equation satisfied generically.
The cohomological images in the constant target are constant
by transport as in Lemma~\ref{geo:stable}. A point over $k$
therefore gives a section with the desired property.

Identify $\Q(t_0)$ with $\Q(t)$. Its chosen section is defined
over a finite extension. In a normal closure take the product
of all conjugates of this section using the monomial basis above.
This is a nonzero section over $\Q(t)$ in a possibly larger
bidegree $(d',d')$, since the geometric generic fibre is integral.
At the original embedding the product contains the chosen
divisor and hence is a support. Reduce in the basis in degree
$d'$, clear denominators and divide the coefficient tuple by
its greatest common divisor in $\Q[t]$. The resulting polynomial
has no identically vanishing fibre, by B\'ezout's identity in
$\Q[t]$. At every transcendental parameter it works by the
conjugation argument of Theorem~\ref{geo:computable}. The
closed condition on the pair of parameter and section then
extends the assertion to all smooth parameters. A single such
equation conversely gives a uniform degree bound. This proves
Theorem~\ref{VI:bound}.
\label{idx:en106}\end{proof}

\section{Limitations and open problems}
At every nonzero rational parameter the outstanding geometric question is \eqref{geo:test}. The bilinear identity for degree-zero cycles implies this support. A converse for this pencil has not been proved here. A geometric support might be found without constructing cycles satisfying the stronger identity. Proposition~\ref{geo:singular} excludes rational singularities and rules out configurations whose boundary fourfolds with top forms are all dominated by products. For isolated ordinary multiple points it requires failure of a specified jet evaluation map. Corollary~\ref{geo:both} also excludes all divisors linear in one factor regardless of their other degree. Corollaries~\ref{sup:finite} and~\ref{sup:tensor} exclude product families and equations of low coefficient rank. The propagation criterion in Theorem~\ref{sup:move} requires an initial solution and an additional corank calculation. Proposition~\ref{geo:singular} gives a cohomological nonvanishing test. We have no divisor satisfying that test at a nonzero rational parameter. Even full algebraicity of invariant tensors by itself would provide a projector but no bound on the support of its image.

The integral calculation in Proposition~\ref{VI:G} and the comparison in Lemma~\ref{VI:BT} have different roles. Without the Smith entries, the transfer alone would bound the exponent in Corollary~\ref{geo:finite} by $125\operatorname{lcm}_t e_t$. The argument for almost all primes does not give an effective threshold. No step asserts residual irreducibility at five. In particular neither finiteness nor vanishing at all primes follows from a finite table of good reductions.

\section{Code and reproducibility}
The computational supplement is identified in \cite{ZenodoCode}. The separate archive contains the source programs, input data and runnable instructions. The computations are given in the proofs. The procedure in Theorem~\ref{geo:computable} is a termination result. It has not been implemented and carries no practical complexity bound. To reproduce the lattice check, reduce $(1-u)^5$ modulo $u^5-1$, divide its four nonconstant coefficients by five and compute the displayed Pfaffian. To check the incidence rank, enumerate the $4^5$ tuples with entries in $\{1,2,3,4\}$ and retain the $204$ whose sum vanishes modulo five. Exactly four have no opposite pair. These finite checks have no bearing on the existence of a supporting divisor or the integral comparison maps.

The scripts \texttt{sup\_character\_table.py} and \texttt{sup\_defect.py} verify respectively the small character multiplicities and the ranks in Proposition~\ref{sup:planes} at $(3,3)$. The latter computes over $\Q$ and independently over $\F_{11}$, obtaining ranks $264$ and $24$ for restriction and the difference on the intersection.
\subsection*{Cubic jet calculation}
The supplementary file \texttt{slices.py} uses SymPy for the polynomial
certificate of Theorem~\ref{sup:cubictest}. The transcript
\texttt{slice.txt} gives the exact minors, a redundant third
minor, the monic greatest common divisor and the modular check.
The parameter named \texttt{w} in that script is $\lambda$ above.

Independently, \texttt{jet\_rank.py} evaluates
\eqref{sup:ternary} by permutation orbits with NumPy. A second calculation with CuPy tests
each ordered tuple using the ambient $35$ by $35$ multiplication
matrix and comparing every rank with the CPU array. The GPU
run used an NVIDIA GeForce RTX 3050 6GB Laptop GPU. For
$p=11,13,17,19,23,29,31$ we used all $A\in(\F_p^\times)^4$
and $s=1+\sum A_i$. The condition $s^5=3125\prod A_i$ discards
singular parameters, recorded by the sentinel zero. The tuples
are fifth-power data over the algebraic closure, without requiring
rational choices of fifth roots. The results are
\[
\begin{array}{c|rrrrr}
 &\text{discarded}&r_4=24&r_4=27&r_4=29&r_4=30\\ \hline
 \text{count}&69\,007&35&95&1\,450&1\,789\,573 .
\end{array}
\]
The total is $1\,860\,160$ ordered tuples. The rank-array
SHA-256 digests agree prime by prime in
\texttt{jet\_rank.cpu.json} and \texttt{jet\_rank.gpu.json}.
These finite characteristic tests check the two matrix
calculations. The assertion for every complex parameter follows
from the polynomial certificate.

\section*{Provenance statement}
The author thanks a colleague for discussions of supports, torsion and the Fermat fibre, for comments on the proofs and for correcting the reference for nilpotence. Claude was used in the collaborative exploration. OpenAI Codex assisted with the literature checks, mathematical arguments and preparation of this text. The author is responsible for the mathematical statements.

\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:#1}}

\end{document}